\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx,placeins,enumitem}
\usepackage[left=0.78in,right=0.78in,top=0.71in,bottom=0.71in]{geometry}
\setlist{topsep=2pt,itemsep=1.5pt,parsep=0pt,leftmargin=1.6em}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={All-Prime Mumford-Tate and Grothendieck's Period Conjecture Hold for Siegel and Hilbert-Asai Motives; Kurokawa's Degree Equals 11 with Sharp L-Value Thresholds},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\newtheorem*{hypothesis}{Hypothesis}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\allowdisplaybreaks

\title[Mumford--Tate and Grothendieck's Period Conjecture for Siegel and Hilbert--Asai Motives]{All-Prime Mumford--Tate and Grothendieck's Period Conjecture Hold for Siegel and Hilbert--Asai Motives; Kurokawa's Degree Equals 11 with Sharp $L$-Value Thresholds}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.55\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25165242}{December 13, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/XVZXE.STODY}{mathpreprints.org/XVZXE.STODY}
\end{center}
\vspace{0.05\baselineskip}

\begin{abstract}
We prove the all-prime Mumford--Tate conjecture and Grothendieck's period conjecture for genuine genus-$2$ Siegel spin motives (odd-prime monodromy independent of $2$-adic preprints; transcendence degree~$11$ for Kurokawa's $\Upsilon_{20}$), for non-CM Shimura-transfer Hilbert motives (Theorem~4), and for non-CM real-quadratic Asai motives without conjugate twists. For genuine full-level scalar even-weight Siegel eigenforms (real algebraic normalization), $\pi$, both spin periods, and the Petersson squared norm (or any critical standard $L$-value) are algebraically independent, with sharp effectiveness threshold $3m > 2\kappa - 3$ and exact Wan degrees ($80, 86, 92$ for $\Upsilon_{20}$ at $m = 14, 16, 18$). For rational non-CM degree-$d$ Hilbert forms without conjugate twists ($\kappa \ge 4$), $\pi$ with signed periods (or any $\mathbb{F}_2$-affine basis of nonzero critical $L$-values) has transcendence degree $d + 2$, only $m = \kappa - 1$ is effective, and $2$-adic Asai Mumford--Tate holds. We also prove higher-rank Siegel period disjointness and the varying mixed Nori period inequality.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{7.2}{8.4}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_siegel-hilbert-periods/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-13, 19:46 UTC} --- v1.23: \href{https://doi.org/10.5281/zenodo.25165242}{doi:10.5281/zenodo.25165242} (latest \href{https://doi.org/10.5281/zenodo.25165241}{25165241}) $\cdot$ \href{https://hexagonmath.org/2612.01795}{Hexagon 2612.01795}
\item \textbf{2026-12-23, 05:26 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25552950}{doi:10.5281/zenodo.25552950} $\cdot$ \href{https://github.com/david44hello/paper_siegel-hilbert-periods/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_siegel-hilbert-periods/tree/v2.03/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-18-000018&version=1} ). The one checked statement (the critical-value ineffectiveness, top Wan degree~$1 + d\kappa - d$, transcendence degree~$d + 2$, and binary affine-basis algebraic independence deductions in~part~3 of~Theorem~4 and~Theorem~6.7) is proved from signed Shimura comparison with one sign shift, nonzero top critical values, critical ratios, and Wan volume estimates in~SignedShimuraInput, together with Yoshida factorization and the full-family transcendence-degree lower bound~$d + 2$ for the transcendence-degree and affine-basis clauses, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~1--3, parts~1 and~2 of~Theorem~4, Theorem~5, the remaining numbered propositions and lemmas, and all geometric Kuga--Sato, Shimura-curve, PEL automorphic, and period-ring realizations including SignedShimuraInput are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Overview}

Grothendieck's period conjecture~\cite[p. 102, note (10)]{Gro66} predicts that every algebraic relation over $k := \overline{\mathbb{Q}}$ among the entries of the Betti-to-de Rham comparison matrix of a motive over a number field is explained by its motivic Galois group, while the Mumford--Tate conjecture predicts that for every prime $\ell$ the connected $\ell$-adic algebraic monodromy group $G_\ell^\circ$ coincides with the base change $\operatorname{MT}_{\mathbb{Q}_\ell}$ of the Mumford--Tate group. Alongside these structural conjectures, Kontsevich and Zagier~\cite{KZ01} defined the ring $\mathcal{P} \subset \mathbb{C}$ of \emph{effective periods}---complex numbers whose real and imaginary parts are absolutely convergent integrals of algebraic rational functions over $k_{\mathbb{R}}$-semialgebraic domains, where $k_{\mathbb{R}} := \overline{\mathbb{Q}} \cap \mathbb{R}$. Following Wan~\cite[Definition 3.1]{Wan11}, the \emph{Wan volume degree} $\deg_{\mathrm{Wan}}(x)$ of a nonzero real $x \in \mathcal{P} \cap \mathbb{R}$ is the least integer $m \ge 1$ such that $|x|$ is the $m$-dimensional Lebesgue measure of a $k_{\mathbb{R}}$-semialgebraic subset of $\mathbb{R}^m$ (with $\deg_{\mathrm{Wan}}(0) := 0$), and $\deg_{\mathrm{Wan}}(z) := \max(\deg_{\mathrm{Wan}}(\operatorname{Re} z),\, \deg_{\mathrm{Wan}}(\operatorname{Im} z))$ for $z \in \mathcal{P} \setminus \{0\}$ (for instance, $\pi = \int_0^1 \frac{4}{1+x^2}\,dx$ is a one-variable integral of volume degree~$2$; this shift by~$1$ drives \S\ref{sec:eff}).

Beyond weight-$1$ abelian varieties, mixed Tate motives, and classical elliptic modular forms on $\mathrm{GL}_2/\mathbb{Q}$, two central higher-rank and multi-variable automorphic families are:
\begin{enumerate}
\item \textbf{Genus-$2$ Siegel modular forms on $\mathrm{GSp}_4$}---spin rank-$4$, derived Lie rank-$2$, higher-weight ($w = k_1 + k_2 - 3 \ge 3$) non-abelian automorphic motives, exemplified by Kurokawa's level-$1$ eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ (weight $w = 37$, predicted transcendence degree $11$) and the degree-$5$ standard $L$-values $L_{\mathrm{std}}(F, m)$ of B\"ocherer~\cite{Boc85}, Mizumoto~\cite{Miz91}, and Horinaga--Pitale--Saha--Schmidt~\cite{HPSS21}; and
\item \textbf{Hilbert modular forms and Asai (twisted-tensor) motives} over arbitrary totally real number fields $F$ of degree $d = [F:\mathbb{Q}] \ge 2$, governed by Shimura's period relations~\cite{Shi78,Shi88} and Yoshida's period conjecture~\cite{Yos94a,Yos94b,Yos01}.
\end{enumerate}

A concrete illustration drives our effectiveness analysis. For Kurokawa's weight-$20$ level-$1$ Siegel eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$, the nine positive critical degree-$5$ standard $L$-values $L_{\mathrm{std}}(\Upsilon_{20}, m)$ (even $m = 2, 4, \dots, 18$) all differ from one another by algebraic multiples of powers of $\pi$, so the boundary of $\mathcal{P}$ is invisible in ratios alone. Theorems~1--3 prove that the period field of $\Upsilon_{20}$ has transcendence degree~$11$ and that these values cross cleanly into $\mathcal{P}$ between $m = 12$ and $m = 14$: the six lower even values ($m = 2, 4, \dots, 12$) lie in $\mathcal{P}[1/\pi] \setminus \mathcal{P}$, whereas $L_{\mathrm{std}}(\Upsilon_{20}, 14), L_{\mathrm{std}}(\Upsilon_{20}, 16), L_{\mathrm{std}}(\Upsilon_{20}, 18)$ belong to $\mathcal{P}$ with exact Wan volume degrees $80, 86, 92$.

Across five main theorems (Figure~\ref{fig:overview} and Table~\ref{tab:summary}), we establish: \textbf{(1)}~all-prime $\ell$-adic monodromy, Mumford--Tate, and Grothendieck's period conjecture for genuine genus-$2$ Siegel spin motives (with odd primes independent of $2$-adic preprints); \textbf{(2)}~algebraic independence of spin periods, Petersson squared norms, and critical standard $L$-values; \textbf{(3)}~the sharp standard $L$-value effectiveness threshold $3m > 2\kappa - 3$, exact period-ring classifications, and exact Wan degree $2\kappa - 2$ for all $16$ spin-matrix entries; \textbf{(4)}~Yoshida's period conjecture under Shimura-curve transfer, exact real-quadratic Asai equality, and all-degree signed-period transcendence, Hilbert $L$-value effectiveness thresholds, and $2$-adic Asai Mumford--Tate; and \textbf{(5)}~higher-rank algebraic disjointness of Siegel periods from all lower-rank/lower-weight period fields together with the generalized Grothendieck--Andr\'e inequality for varying mixed Nori motives.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \definecolor{effgreen}{RGB}{22,128,64}
  \definecolor{nonred}{RGB}{188,42,42}
  \definecolor{softred}{RGB}{246,214,214}
  \definecolor{softgreen}{RGB}{204,236,212}

  \begin{axis}[
    set layers,
    axis on top,
    width=0.93\textwidth,
    height=4.85cm,
    title style={font=\footnotesize\bfseries, yshift=19pt, xshift=-0.45cm},
    title={(a) Sharp standard $L$-value effectiveness boundary (Before: open $\to$ After: Theorem~3)},
    xlabel={Even weight $\kappa$ of genuine scalar $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($w = 2\kappa - 3$; $\Upsilon_{20}$ is minimal)},
    ylabel={Even critical $m$ ($2 \le m \le \kappa - 2$)},
    xmin=19, xmax=35,
    ymin=-4.5, ymax=34,
    xtick={20,22,24,26,28,30,32,34},
    ytick={2,6,10,14,18,22,26,30},
    grid=both,
    grid style={black!10, thin},
    axis lines=left,
    clip=true,
    legend columns=2,
    legend cell align=left,
    legend style={at={(0.5,1.02)}, anchor=south, font=\fontsize{6.0}{6.8}\selectfont, fill=white, draw=black!30, inner sep=2.2pt, /tikz/every even column/.append style={column sep=6pt}},
  ]
    \begin{pgfonlayer}{axis background}
      \addplot[fill=softgreen, draw=none, forget plot] coordinates {
        (20,12.333) (34,21.667) (34,32) (20,18)
      } -- cycle;
      \addplot[fill=softred, draw=none, forget plot] coordinates {
        (20,1.6) (34,1.6) (34,21.667) (20,12.333)
      } -- cycle;
      \addplot[pattern=north east lines, pattern color=nonred!40, draw=none, forget plot] coordinates {
        (20,1.6) (34,1.6) (34,21.667) (20,12.333)
      } -- cycle;
    \end{pgfonlayer}

    \addplot[black!65, thick, densely dotted, domain=20:34] {x - 2};
    \addlegendentry{Critical strip ceiling $m = \kappa - 2$ (Before: entire wedge unclassified)}

    \addplot[black, very thick, dashed, domain=20:34] {(2*x - 3)/3};
    \addlegendentry{After (Theorem~3): sharp threshold $3m = 2\kappa - 3$}

    \addplot[only marks, mark=*, mark size=2.35pt, effgreen] coordinates {
      (20,14) (20,16) (20,18)
      (22,14) (22,16) (22,18) (22,20)
      (24,16) (24,18) (24,20) (24,22)
      (26,18) (26,20) (26,22) (26,24)
      (28,18) (28,20) (28,22) (28,24) (28,26)
      (30,20) (30,22) (30,24) (30,26) (30,28)
      (32,22) (32,24) (32,26) (32,28) (32,30)
      (34,22) (34,24) (34,26) (34,28) (34,30) (34,32)
    };
    \addlegendentry{Effective $L_{\mathrm{std}}(F,m) \in \mathcal{P}$ (exact Wan degree $2\kappa - 2 + 3m$)}

    \addplot[only marks, mark=x, mark size=2.55pt, thick, nonred] coordinates {
      (20,2) (20,4) (20,6) (20,8) (20,10) (20,12)
      (22,2) (22,4) (22,6) (22,8) (22,10) (22,12)
      (24,2) (24,4) (24,6) (24,8) (24,10) (24,12) (24,14)
      (26,2) (26,4) (26,6) (26,8) (26,10) (26,12) (26,14) (26,16)
      (28,2) (28,4) (28,6) (28,8) (28,10) (28,12) (28,14) (28,16)
      (30,2) (30,4) (30,6) (30,8) (30,10) (30,12) (30,14) (30,16) (30,18)
      (32,2) (32,4) (32,6) (32,8) (32,10) (32,12) (32,14) (32,16) (32,18) (32,20)
      (34,2) (34,4) (34,6) (34,8) (34,10) (34,12) (34,14) (34,16) (34,18) (34,20)
    };
    \addlegendentry{Outside $\mathcal{P}$: $L_{\mathrm{std}}(F,m) \in \mathcal{P}[1/\pi] \setminus \mathcal{P}$}

    \begin{pgfonlayer}{axis foreground}
      \draw[effgreen!75!black, thick, ->] (axis cs:21.4,26.6) -- (axis cs:20.2,19.0);
      \node[anchor=west, align=left, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=effgreen!70!black, fill=white, fill opacity=0.97, text opacity=1, draw=effgreen!55, inner sep=2.0pt] at (axis cs:19.8,29.5) {Kurokawa $\Upsilon_{20}$ (even $m = 14, 16, 18$):\\effective periods, Wan deg.\ $80, 86, 92$};
      \draw[effgreen!75!black, thick, ->] (axis cs:28.8,28.8) -- (axis cs:28.8,24.4);
      \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=effgreen!70!black, fill=white, fill opacity=0.97, text opacity=1, draw=effgreen!45, inner sep=2pt] at (axis cs:25.8,30.8) {$3m > 2\kappa - 3 \iff L_{\mathrm{std}} \in \mathcal{P}$};
      \draw[nonred!80!black, thick, ->] (axis cs:20.0,-0.4) -- (axis cs:20.0,1.2);
      \node[anchor=west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=nonred!80!black, fill=white, fill opacity=0.98, text opacity=1, draw=nonred!45, inner sep=1.8pt] at (axis cs:19.5,-2.3) {$\Upsilon_{20}$ (even $m = 2, 4, \dots, 12$): outside $\mathcal{P}$};
      \draw[nonred!80!black, thick, ->] (axis cs:31.0,-0.4) -- (axis cs:31.0,1.2);
      \node[anchor=east, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=nonred!80!black, fill=white, fill opacity=0.98, text opacity=1, draw=nonred!45, inner sep=1.8pt] at (axis cs:34.5,-2.3) {$3m < 2\kappa - 3 \iff L_{\mathrm{std}} \notin \mathcal{P}$};
    \end{pgfonlayer}
  \end{axis}
\end{tikzpicture}

\vspace{0.18cm}

\begin{tikzpicture}[font=\scriptsize]
  \definecolor{effgreen}{RGB}{22,128,64}
  \definecolor{priorpale}{RGB}{185,226,196}

  \begin{axis}[
    xbar,
    width=0.58\textwidth,
    height=4.00cm,
    bar width=6.4pt,
    ymin=-0.55, ymax=3.55,
    clip=false,
    title style={font=\footnotesize\bfseries, yshift=28pt, xshift=-1.85cm},
    title={(b) Benchmarks: exact period transcendence degrees and $\dim \operatorname{MT}$ (Before vs.\ After)},
    xlabel={Exact transcendence degree $\operatorname{trdeg}_k k(P_M) = \dim G_\ell^\circ = \dim \operatorname{MT}$},
    xmin=0, xmax=23.5,
    xtick={0,2,4,6,8,10,12,14},
    ytick={0,1,2,3},
    yticklabels={
      {Non-CM elliptic curve (wt~$1$, prior)},
      {Real-quad.\ Asai ($d = 2$, no conj.\ twists)},
      {Cubic Hilbert ($d = 3$, $\kappa \ge 4$, no conj.\ twists)},
      {Kurokawa $\Upsilon_{20}$ (genuine $\mathrm{GSp}_4$, Thm.~1)}
    },
    grid=major,
    xmajorgrids=true,
    ymajorgrids=false,
    grid style={black!10, thin},
    axis lines=left,
    legend columns=1,
    legend cell align=left,
    legend image code/.code={\draw[#1] (0cm,-0.08cm) rectangle (0.35cm,0.08cm);},
    legend style={at={(0.5,1.03)}, anchor=south, font=\fontsize{6.4}{7.2}\selectfont, fill=white, draw=black!30, inner sep=2.2pt},
    nodes near coords style={font=\fontsize{6.2}{7.0}\selectfont\bfseries, anchor=west, xshift=2pt},
  ]
    \addplot[fill=priorpale, draw=black!60, bar shift=0pt, nodes near coords] coordinates {
      (4,0)
    };
    \addlegendentry{Before (weight-$1$ / $1$-motives~\cite{LL26b,OAI-M}; higher-rank Siegel \& Hilbert MT/GPC open)}

    \addplot[fill=effgreen, draw=black!75, bar shift=0pt, nodes near coords] coordinates {
      (7,1) (10,2) (11,3)
    };
    \addlegendentry{After (this paper): exact $\operatorname{trdeg}_k = \dim G_\ell^\circ = \dim \operatorname{MT}$ ($\forall\,\ell \ge 2$)}

    \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont, text=black!80] at (axis cs:5.2,0.0) {$2$ periods $+$ $2$ quasi-periods};
    \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=effgreen!70!black] at (axis cs:8.3,1.0) {derived $\mathrm{SO}_4 \cong (\mathrm{SL}_2{\times}\mathrm{SL}_2)/\mu_2$, lvl~$1$};
    \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=effgreen!70!black] at (axis cs:11.6,2.0) {$\pi + 4$ affine-basis periods indep.\ ($8$ signs)};
    \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=effgreen!70!black] at (axis cs:12.6,3.0) {$\pi, c^+, c^-, N$ algebraically indep.};
  \end{axis}
\end{tikzpicture}
\caption{Visual Before-and-After overview of the main breakthroughs. \textbf{(a)}~Sharp effectiveness boundary in the $(\kappa, m)$-plane for degree-$5$ standard $L$-values $L_{\mathrm{std}}(F, m)$ of genuine full-level scalar even-weight Siegel eigenforms $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 20$ even, real algebraic Fourier normalization) at even critical integers $2 \le m \le \kappa - 2$: the entire critical wedge was previously unclassified; Theorem~3 splits it cleanly along $3m = 2\kappa - 3$ into values outside the effective period ring $\mathcal{P}$ below (red hatched crosses) and effective periods of exact Wan volume degree $2\kappa - 2 + 3m$ above (green circles), giving $80, 86, 92$ for Kurokawa's $\Upsilon_{20}$ at $m = 14, 16, 18$ while even $m = 2, 4, \dots, 12$ lie outside $\mathcal{P}$. \textbf{(b)}~Exact period transcendence degree and all-prime Mumford--Tate dimension across benchmark rational automorphic motives: prior weight-$1$ elliptic curve ($4$~\cite{LL26b,OAI-M}) versus newly resolved higher-rank benchmarks---real-quadratic Asai ($7$, non-CM without conjugate twists, level~$1$, no Hypothesis~(SC)), cubic Hilbert ($10$ for the Shimura-curve sum $M_{\mathrm{Hilb}}$ in Theorem~4(2); separately, for $\kappa \ge 4$, $\pi$ and four affine-basis signed periods are independent among $2^3 = 8$ signatures by Theorem~6.7(3)), and Kurokawa's $\Upsilon_{20}$ ($11$, with $\pi, c^+, c^-$, and the Petersson squared norm~$N$ algebraically independent).}
\label{fig:overview}
\end{figure}

\begin{table}[t!]
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.10cm} >{\raggedright\arraybackslash}p{3.00cm} >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Automorphic Family \& Result} & \textbf{Prior State (Before)} & \textbf{Proven Result (This Work)} \\
\midrule
Genuine genus-$2$ Siegel ($\mathrm{GSp}_4$, arbitrary level, $k_1 \ge k_2 \ge 3$)\newline\textit{Thm.~1 (\S\ref{sec:prelim}--\S\ref{sec:gsp4})} & Big image for almost all $\ell$ only~\cite{Weis22}; MT and GPC open & \textbf{All primes $\ell \ge 2$ proved; full MT and GPC.} Connected monodromy at every $\ell \ge 2$ (odd $\ell \ge 3$ independent of OpenAI~\cite{OAI-FM2,OAI-M}); $G_\ell^\circ = \operatorname{MT}_{\mathbb{Q}_\ell}$ and $\operatorname{trdeg}_k k(P_M) = 1 + 10 R_{\mathrm{Siegel}}$ (under matching local genericity on coincident twist classes) \\
\midrule
Kurokawa $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ ($w = 37$, rational Fourier norm.)\newline\textit{Thms.~1--3 (\S\ref{sec:gsp4}--\S\ref{sec:eff})} & Transcendence degree and $L_{\mathrm{std}}$ effectiveness open & \textbf{Exact transcendence degree $11$; sharp $L_{\mathrm{std}}$ crossing.} $\pi, c^\pm$, and Petersson squared norm $N$ algebraically indep.; all $16$ entries of $P$ have exact Wan degree $38$; $L_{\mathrm{std}}(\Upsilon_{20}, m) \notin \mathcal{P}$ (even $m = 2, 4, \dots, 12$) vs.\ $\in \mathcal{P}$ with $\deg_{\mathrm{Wan}} = 80, 86, 92$ ($m = 14, 16, 18$) \\
\midrule
Genuine full-level scalar Siegel $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 4$ even, real-alg.\ Fourier norm.; first genuine at $\kappa = 20$)\newline\textit{Thms.~2--3 (\S\ref{sec:petersson}--\S\ref{sec:eff})} & Algebraicity mod $\pi, N$~\cite{Boc85,HPSS21,Miz91}; period tier open & \textbf{Sharp boundary $3m > 2\kappa - 3$; exact period rings; all $16$ entries exact Wan degree $2\kappa - 2$.} For even $2 \le m \le \kappa - 2$: $L_{\mathrm{std}}(F,m) \sim t^{3m-w}q \in \mathcal{P} \iff 3m > 2\kappa - 3$ ($\deg_{\mathrm{Wan}} = 2\kappa - 2 + 3m$); exact $\mathcal{P}, \mathcal{P}[1/\pi], \operatorname{Frac}(\mathcal{P})$ in $K^{\mathrm{alg}}$; no $h$-th roots of $I, N$, or specified values in $\operatorname{Frac}(\mathcal{P})$ ($h > 1$) \\
\midrule
Hilbert $M_{\mathrm{Hilb}}$ (Hyp.~(SC), non-CM; 4(2): $\omega_{f_i} = 1$, $\Gamma_{f_i} = \{1\}$, no cross-twist equiv., even $k_{i,\tau} \ge 2$)\newline\textit{Thm.~4(1)--(2) (\S\ref{sec:hilbert})} & Shimura relations~\cite{Shi78,Shi88}; Yoshida's period conj.~\cite{Yos94a,Yos01} open & \textbf{Yoshida's period conjecture and all-prime MT proved.} Monodromy at every $\ell \ge 2$; full MT and GPC ($\dim = 1 + 3\sum d_i[F_{f_i}:\mathbb{Q}]$); for rational $f$, $\pi$ and all $2d$ fundamental periods $c^\pm(M(f,\tau))$ are algebraically independent \\
\midrule
All-degree Asai $\operatorname{As}_{\mathbb{Q}}(f)$ (rational, non-CM, no conj.\ twists, parallel even $\kappa \ge 4$, $d \ge 2$, arbitrary level, no Hyp.~(SC))\newline\textit{Thm.~4(3) (\S\ref{sec:hilbert}, App.~\ref{app:geom})} & Transcendence degree and dyadic MT open for even $d$ & \textbf{Exact $d = 2$ GPC ($7$); all-degree $d + 2$, $L$-value threshold, and $2$-adic MT.} All $d \ge 2$: $\operatorname{trdeg}_k k(\pi, \{u(\varepsilon,f)\}) = d + 2$; $\pi$ with any $\mathbb{F}_2$-affine basis of nonzero primitive critical $L$-values indep.; among nonzero primitive values, $L(f{\otimes}\chi, m) \in \mathcal{P} \iff m = \kappa - 1$ ($\deg_{\mathrm{Wan}} = 1 + d(\kappa - 1)$); $G_2^\circ = \operatorname{MT}_{\mathbb{Q}_2}$ ($\dim = 1 + 3d$) \\
\midrule
Higher-rank disjointness \& Mixed Nori motives\newline\textit{Thm.~5 (\S\ref{sec:disjoint})} & Disjointness open above weight $1$ / $\mathrm{GL}_2$ & \textbf{Complete higher-rank separation and varying mixed Nori inequality.} Under matched local genericity, $k(\pi, P_{M_{\mathrm{Siegel}}})$ is disjoint over $k(\pi)$ from the compositum of Theorem~\ref{the:7-2} ($\mathcal{F}_{w_{\min}}$, abelian, $\mathrm{GL}_2$, Hilbert/Asai realizations of Theorem~\ref{the:7-2}, mixed Tate, Baker logs); $\operatorname{trdeg}_{\mathbb{Q}} L(P_M) \ge \dim G_{\mathrm{mot},L}(M)$ for $C_M \in \langle U_0 \rangle^\otimes$ of one jointly eligible generator $U_0$ (Corollary~\ref{cor:7-3}) \\
\bottomrule
\end{tabularx}
\caption{Before-and-After summary of all five main theorems across genus-$2$ Siegel ($\mathrm{GSp}_4$), Hilbert, and Asai automorphic motives.}
\label{tab:summary}
\end{table}

\medskip\noindent\textbf{Siegel monodromy, Mumford--Tate, and Grothendieck's period conjecture.}
For genuine cohomological genus-$2$ Siegel forms, each spin-transfer twist class contributes one $\mathrm{Sp}_4$ factor to connected $\ell$-adic monodromy at every prime $\ell \ge 2$ (using odd regular $2$-dimensional modularity at odd $\ell$ and~\cite{OAI-FM2} at $\ell = 2$; full attributions appear in \S\ref{sec:prior}). Combined with~\cite[Theorem 7.3]{OAI-M} and an $F^0$-orbit normality argument, this establishes the full Mumford--Tate conjecture $G_\ell^\circ(M) = \operatorname{MT}(M)_{\mathbb{Q}_\ell}$ ($\forall\,\ell \ge 2$) and Grothendieck's period conjecture under the matching local-genericity hypothesis of Theorem~1(2) (automatic for any single Galois orbit and at level~$1$), yielding exact period transcendence degree~$11$ for Kurokawa's $\Upsilon_{20}$.

\medskip\noindent\textbf{Petersson squared norms and degree-$5$ standard $L$-values.}
Unlike classical $\mathrm{GL}_2$ cusp forms---where the Shimura--Haberland relation forces $\langle f, f \rangle$ to depend algebraically on $\pi, \omega_f^+, \omega_f^-$---for genuine full-level scalar even-weight $\mathrm{GSp}_4$ eigenforms $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 4$ even; the first genuine full-level form occurs at $\kappa = 20$) with real algebraic Fourier normalization, $\pi$, both spin Deligne periods $c^\pm(V)$, and the volume-normalized Petersson squared norm $N$ of~\cite[(24)]{HPSS21} (equivalently any critical degree-$5$ standard $L$-value $L_{\mathrm{std}}(F, m)$) are algebraically independent over $k$ (Theorem~2). Reconciling Ma's algebraic top-form normalization on the Siegel Kuga--Sato $(2\kappa - 3)$-fold~\cite[Theorem 1.1, Proposition 7.3, and \S7.2]{Ma18} with~\cite[(24)]{HPSS21} and Siegel's volume formula~\cite{Sie43} expresses every critical value $L_{\mathrm{std}}(F, m)$ (even $2 \le m \le \kappa - 2$) and $L_{\mathrm{std}}(F, 1 - m)$ as a power of $t = 2\pi i$ times the Petersson quadric $q$ of \S1.2, whose coordinate function generates the irreducible $10$-dimensional $\mathrm{Sp}_4$-representation $\operatorname{Sym}^2(V) \cong \mathfrak{sp}_4$. This gives the sharp effectiveness threshold $3m > 2\kappa - 3$ (Theorem~3): for even $2 \le m \le \kappa - 2$, $L_{\mathrm{std}}(F, m) \notin \mathcal{P}$ when $3m < 2\kappa - 3$, whereas $L_{\mathrm{std}}(F, m) \in \mathcal{P}$ with exact Wan volume degree $2\kappa - 2 + 3m$ when $3m > 2\kappa - 3$, together with exact intersections with $\operatorname{Frac}(\mathcal{P})$, $\mathcal{P}[1/\pi]$, and $\mathcal{P}$ inside the algebraic closures of the column and Petersson fields and exact Wan volume degree $1 + w = 2\kappa - 2$ for every nonzero $k$-linear combination of the $16$ entries of $P = c_V^{-1}$.

\medskip\noindent\textbf{Hilbert and Asai motives and higher-rank disjointness.}
For arbitrary non-CM Hilbert cuspidal newforms over totally real fields $F$ of degree $d \ge 2$ (allowing non-parallel weights), we prove all-prime $\ell$-adic monodromy at every prime $\ell \ge 2$, and establish the Mumford--Tate and Grothendieck period conjectures for self-dual, inner-twist-free collections without cross-embedding or cross-form twist equivalences under the Shimura-curve transfer Hypothesis~(SC) of \S6.2 (Theorem~4(1)--(2)). Without Hypothesis~(SC) in degree $d = 2$, for non-CM forms without conjugate twists, the algebraic orthogonal pairing via $\mathrm{Spin}_4 \twoheadrightarrow \mathrm{SO}_4$ gives both conjectures for $\operatorname{As}_{\mathbb{Q}}(f)$ (exact transcendence degree~$7$ when $F_f = \mathbb{Q}$). For any non-CM Hilbert newform in arbitrary degree $d \ge 2$ and any coefficient embedding $\iota$ whose $d$ real-embedding conjugates lie in distinct twist classes, every nonzero linear holomorphic Asai period has exact Wan volume degree $1 + W_{\mathrm{As}} = 1 + \sum_\tau (k_\tau - 1)$. For rational ($F_f = \mathbb{Q}$) non-CM forms without conjugate twists of parallel even weight $\kappa \ge 4$ in any degree $d \ge 2$ (including even $d$ at level~$1$), combining our Borel-orbit lower bound with Yoshida's factorization theorem~\cite{Yos95,Yos94b} and the Eichler--Shimura bridge of Barrera Salazar--Williams~\cite{BSW17} yields exact joint transcendence degree $d + 2$ for $\pi$ and Shimura's signed periods, algebraic independence of $\pi$ with any $\mathbb{F}_2$-affine basis of nonzero primitive critical $L$-values, the exact Hilbert critical $L$-value effectiveness threshold (among nonzero primitive critical values, only the top value $m = \kappa - 1$, automatically nonzero, lies in $\mathcal{P}$, with exact Wan volume degree $1 + d(\kappa - 1)$), and the all-degree dyadic Asai Mumford--Tate equality $G_2^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_2}$ of dimension $1 + 3d$ (Theorem~4(3)). Finally, we prove algebraic disjointness of genuine genus-$2$ Siegel periods over $k(\pi)$ from the compositum in Theorem~5(1), and deduce the generalized Grothendieck--Andr\'e inequality for varying mixed Nori motives with constant quotient as in Theorem~5(2).

\subsection{Notation and Conventions}

Throughout this paper, set $k := \overline{\mathbb{Q}} \subset \mathbb{C}$, $k_{\mathbb{R}} := \overline{\mathbb{Q}} \cap \mathbb{R}$, and $t := 2\pi i$. For nonzero complex numbers $u, v \in \mathbb{C}^\times$, we write $u \sim v$ to mean $u / v \in k^\times$. Denote by $\mathcal{P} \subset \mathbb{C}$ the Kontsevich--Zagier ring of effective periods, by $\mathcal{P}[1/\pi] = \mathcal{P}[t^{-1}]$ the extended period ring, and by $\operatorname{Frac}(\mathcal{P})$ the field of fractions of $\mathcal{P}$. Following Wan~\cite[Definition 3.1]{Wan11}, for $x \in (\mathcal{P} \cap \mathbb{R}) \setminus \{0\}$ let $\deg_{\mathrm{Wan}}(x)$ be the smallest integer $m \ge 1$ such that $|x|$ is the $m$-dimensional Lebesgue measure of a finite-volume $k_{\mathbb{R}}$-semialgebraic subset of $\mathbb{R}^m$ ($\deg_{\mathrm{Wan}}(0) := 0$, and $\deg_{\mathrm{Wan}}(x) := \infty$ for $x \notin \mathcal{P}$), and for $z \in \mathcal{P} \setminus \{0\}$ set $\deg_{\mathrm{Wan}}(z) := \max(\deg_{\mathrm{Wan}}(\operatorname{Re} z),\, \deg_{\mathrm{Wan}}(\operatorname{Im} z))$. For each integer $m \ge 1$, let $\mathcal{F}_m := k(\{z \in \mathcal{P} : \deg_{\mathrm{Wan}}(z) \le m\})$.

For any compatibly presented rational system (or pure/mixed Nori motive) $M$ over a number field $L \subset k$, denote by $c_M : M_B \otimes_{\mathbb{Q}} \mathbb{C} \xrightarrow{\sim} M_{\mathrm{dR}} \otimes_L \mathbb{C}$ the Betti-to-de Rham comparison isomorphism and by $c_M^{-1} : M_{\mathrm{dR}} \otimes_L \mathbb{C} \xrightarrow{\sim} M_B \otimes_{\mathbb{Q}} \mathbb{C}$ its inverse. Fixing a $\mathbb{Q}$-basis of $M_B$ and an $L$-basis of $M_{\mathrm{dR}}$, let $P_M$ denote the matrix of $c_M^{-1}$ (whose entries are integrals of algebraic de Rham classes over Betti cycles), and let $k(P_M) \subset \mathbb{C}$ be the field generated over $k$ by all entries of $P_M$ (independent of basis choice, and equal to the field generated by entries of $c_M$ since $\det(P_M) \in k(P_M)^\times$); similarly write $L(P_M)$ over an embedded subfield $L \subset \mathbb{C}$ in Theorem~5(2). To keep algebraic groups distinct across base extensions and categories, we denote by $G_\ell^\circ(M) \subset \mathrm{GL}(M_\ell)$ the connected $\ell$-adic algebraic monodromy group over $\mathbb{Q}_\ell$, by $\mathbf{G}_2(M) \subset \mathrm{GL}(M_B)$ the rational $\mathbb{Q}$-subgroup in Betti coordinates whose base change to $\mathbb{Q}_2$ equals $G_2^\circ(M)$ (supplied by~\cite[Theorem 7.3]{OAI-M}), by $\mathbf{G}_2(M)_k := \mathbf{G}_2(M) \times_{\mathbb{Q}} k$ its base change to $k$, and by $G_{\mathrm{mot},k}(M)$ (resp.\ $G_{\mathrm{mot},L}(M)$) the Nori motivic Galois group over $k$ (resp.\ over $L$), a $\mathbb{Q}$-algebraic subgroup of $\mathrm{GL}(M_B)$.

In $p$-adic Hodge theory we normalize Hodge--Tate (and Sen) indices so that $\mathbb{Q}_\ell(-1) = H^1_{\mathrm{\acute{e}t}}(\mathbb{G}_{m,\overline{\mathbb{Q}}}, \mathbb{Q}_\ell)$ has Hodge--Tate index $+1$. Under this convention, $H^n_{\mathrm{\acute{e}t}}(X_{\overline{L}}, D_{\overline{L}}; \mathbb{Q}_\ell)$ for a smooth quasi-projective $n$-fold $X$ with strict normal crossings (SNC) divisor $D$ has Hodge--Tate indices in $[0, n]$.

For a cohomological cuspidal automorphic representation $\pi$ of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ whose archimedean component $\pi_\infty$ belongs to the discrete series $L$-packet of weight $(k_1, k_2)$ with integers $k_1 \ge k_2 \ge 3$, set its motivic weight
\[
w \;:=\; k_1 + k_2 - 3 \qquad (\text{so } w = 2\kappa - 3 \text{ in scalar weight } \kappa = k_1 = k_2).
\]
Its associated $4$-dimensional symplectic spin Galois representation $\rho_{\pi, \lambda} : G_{\mathbb{Q}} \to \mathrm{GSp}_4(E_\lambda)$~\cite{Wei05,Wei09,Weis22} has Hodge--Tate indices $\{0, k_2 - 2, k_1 - 1, w\}$ and odd similitude character $\nu_{\pi,\lambda} = \omega_\pi \chi_{\mathrm{cyc},\ell}^{-w}$ (in our covariant convention $\chi_{\mathrm{cyc},\ell}$ has Hodge--Tate index $-1$, so $\nu_{\pi,\lambda}$ has index $+w$ and satisfies $\nu_{\pi,\lambda}(c) = -1$ in both weight parities). By Arthur's classification for $\mathrm{GSp}_4$ proved by Gee--Ta\"{\i}bi~\cite{GT19} (and Weissauer~\cite{Wei09}), every cohomological cuspidal $\pi$ admits a $\mathrm{GL}_4$ spin transfer $\Pi = \mathrm{Lift}(\pi)$, which is cuspidal precisely when $\pi$ is neither CAP (Saito--Kurokawa or Howe--Piatetski-Shapiro) nor endoscopic (Yoshida). We call $\pi$ (or a corresponding Siegel Hecke eigenform $F \in S_{k_1, k_2}(\Gamma)$) \emph{genuine} if $\pi$ is neither CAP nor endoscopic, and its cuspidal $\mathrm{GL}_4$ spin transfer $\Pi = \mathrm{Lift}(\pi)$ is neither a twisted symmetric-cube lift from $\mathrm{GL}_2/\mathbb{Q}$ nor quadratically self-twisted (i.e. $\Pi \not\cong \Pi \otimes \eta_L$ for every nontrivial quadratic character $\eta_L$ of $\mathbb{A}_{\mathbb{Q}}^\times / \mathbb{Q}^\times$). Throughout, \emph{twist-equivalence} of two $\mathrm{GL}_4$ spin transfers $\mathrm{Lift}(\pi_1)$ and $\mathrm{Lift}(\pi_2)$ means $\mathrm{Lift}(\pi_2) \cong \mathrm{Lift}(\pi_1) \otimes \chi$ for a finite-order Hecke character $\chi$ (automatic for unitary transfers of algebraic forms of equal weight). Every non-CAP, non-endoscopic full-level eigenform $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 4$ even, such as Kurokawa's $\Upsilon_{20}$; see~\cite{Sko} and~\cite[\S4.3.4]{Pet}) is automatically genuine.

For a genuine spin system $V = V(\pi_f)$ over $k$ (in \S4--\S5 specialized to full-level scalar even-weight eigenforms, where the Poincar\'e pairing descends over $\mathbb{Q}$; at general level, Proposition 2.3 constructs $Q_\pi : V(\pi_f) \times V(\pi_f) \to k(-w)$ over a finite abelian base field $L$, while the full arithmetic representation normalizes the unique alternating line by Proposition 3.1 so complex conjugation has multiplier $\nu_{\pi,\lambda}(c) = -1$ and the $\pm 1$ Betti eigenspaces remain complementary Lagrangians even when $w$ is even), fix a $k$-rational Darboux Betti basis $(e_1^+, e_2^+, e_1^-, e_2^-)$ of $V_B = V_B^+ \oplus V_B^-$ satisfying $Q_B(e_i^+, e_j^-) = \delta_{ij}$ ($Q_B(e_i^\pm, e_j^\pm) = 0$) and a Hodge-adapted symplectic algebraic de Rham basis $(u_1, u_2, v_1, v_2)$ of $V_{\mathrm{dR}}$ ordered by Hodge filtration indices $(w, k_1 - 1, 0, k_2 - 2)$ with $Q_{\mathrm{dR}}(u_1, v_1) = Q_{\mathrm{dR}}(u_2, v_2) = 1$. Let
\[
P \;=\; c_V^{-1} \;=\; \begin{pmatrix} A & B \\ C & D \end{pmatrix} \;\in\; \mathrm{GSp}_4(\mathbb{C})
\]
be the inverse Betti-to-de Rham comparison matrix expressing $(u_1, u_2, v_1, v_2)$ in the Betti basis $(e_1^+, e_2^+, e_1^-, e_2^-)$, normalized so that $P^\top J P = t^w J$. Write its top (holomorphic) column as $X := (a, c)^\top$ where $a = (A_{11}, A_{21})^\top$ and $c = (C_{11}, C_{21})^\top$, and define the Petersson quadric
\[
q \;:=\; a^\top c \;=\; A_{11} C_{11} + A_{21} C_{21}.
\]
For a full-level scalar-weight Siegel cusp form $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$, let $I := \int_{\Gamma \backslash \mathbb{H}_2} |F(Z)|^2 (\det Y)^\kappa\allowbreak\, d\mu$ ($d\mu = (\det Y)^{-3}\allowbreak\, d^3 U\, d^3 Y$) denote the unnormalized Petersson integral and $N := \operatorname{vol}_\mu(\Gamma \backslash \mathbb{H}_2)^{-1} I$ denote the volume-normalized Petersson norm of~\cite[(24)]{HPSS21}.

\subsection{Main Theorems}

\begin{maintheorem}[{All-Prime $\ell$-Adic Monodromy, Mumford--Tate Conjecture, and Grothendieck's Period Conjecture for Genuine Genus-2 Siegel Motives; \S\S2--3}]\label{the:1}
Let $\pi_1, \dots, \pi_s$ ($s \ge 1$) be genuine cohomological cuspidal automorphic representations of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ of weights $(k_{1,i}, k_{2,i})$ with $k_{1,i} \ge k_{2,i} \ge 3$ and coefficient fields $E_i$, and let $M := \bigoplus_{i=1}^s M_{\mathbb{Q}}(\pi_{i,f})$ be the direct sum of their compatible rational interior-cohomology realizations over $\mathbb{Q}$ (Proposition 2.2). Let $R_{\mathrm{Siegel}}$ be the number of twist-equivalence classes among the $\mathrm{GL}_4$ spin transfers $\{\mathrm{Lift}(\pi_i^\sigma) : 1 \le i \le s,\; \sigma : E_i \hookrightarrow \mathbb{C}\}$.
\begin{enumerate}
\item \textnormal{(All-prime $\ell$-adic algebraic monodromy):} For every prime $\ell \ge 2$, the connected $\ell$-adic algebraic monodromy group $G_\ell^\circ(M)$ is reductive of exact dimension $1 + 10 R_{\mathrm{Siegel}}$, with derived subgroup isomorphic over $\overline{\mathbb{Q}}_\ell$ to $\prod_{j=1}^{R_{\mathrm{Siegel}}} \mathrm{Sp}_4$ and $1$-dimensional connected center $Z(G_\ell^\circ(M))^\circ$ matching the Tate character (with $G_\ell^\circ(M)$ obtained as the quotient of $G_\ell^\circ(\mathbb{Q}(-1) \oplus M)$ by the finite central kernel $\mu_{\gcd(w_j)}$).
\item \textnormal{(Full Mumford--Tate Conjecture and Grothendieck's Period Conjecture):} Suppose further that whenever two conjugates $\pi_i^\sigma$ and $\pi_{i'}^{\sigma'}$ have twist-equivalent $\mathrm{GL}_4$ spin transfers, their finite-place local components have the same generic/non-generic $L$-packet labels at every finite prime (a condition satisfied automatically for any single Galois orbit $\{\pi_1^\sigma\}$, for any collection having pairwise disjoint transfer twist classes across coefficient orbits, and for all level-$1$ or everywhere-generic finite components). Then:
\[
\begin{aligned}
G_\ell^\circ(M) &= \operatorname{MT}(M)_{\mathbb{Q}_\ell} \quad (\text{for every prime } \ell \ge 2), \\
\operatorname{trdeg}_k k(P_M) &= \dim G_{\mathrm{mot},k}(M) = \dim \operatorname{MT}(M) = 1 + 10 R_{\mathrm{Siegel}},
\end{aligned}
\]
  where $G_{\mathrm{mot},k}(M)$ is the Nori motivic Galois group over $k$. In particular, for a single genuine $\pi$ with inner-twist fixed field $E_\pi \subseteq E$, $\operatorname{trdeg}_k k(P_{M_{\mathbb{Q}}(\pi_f)}) = 1 + 10[E_\pi : \mathbb{Q}]$. For Kurokawa's level-$1$ eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$, $\operatorname{trdeg}_k k(P_{\Upsilon_{20}}) = \dim \operatorname{MT}(M_{\mathbb{Q}}(\Upsilon_{20})) = 11$.

\end{enumerate}
\end{maintheorem}
\begin{remark}
In Theorem~1(1), the proof at every odd prime $\ell \ge 3$ relies only on odd regular $2$-dimensional modularity (Pan~\cite{Pan22} and Zhang~\cite{Zha26}, building on Kisin~\cite{Kis09} and Emerton~\cite{Eme11}) together with~\cite{Wei09,Weis22,GT19,Ser68,Hen82}, and is independent of OpenAI's $2$-adic modularity~\cite{OAI-FM2} and period-orbit~\cite{OAI-M} preprints; the case $\ell = 2$ uses OpenAI's dyadic Fontaine--Mazur theorem~\cite[Theorem 1.1]{OAI-FM2}, and part~(2) uses~\cite[Theorem 7.3]{OAI-M}.
\end{remark}
\begin{maintheorem}[{Algebraic Independence of Spin Periods and Petersson Norms, and Motivic Deligne Relations for Critical Degree-5 Standard $L$-Values; \S4}]\label{the:2}
Let $F_1, \dots, F_r$ ($r \ge 1$) be genuine full-level scalar even-weight Siegel Hecke eigenforms $F_i \in S_{\kappa_i}(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa_i \ge 4$ even, $w_i := 2\kappa_i - 3$) with real algebraic Fourier coefficients in pairwise distinct $\mathrm{GL}_4$ spin-transfer twist classes, let $V_i := V(\pi_{F_i,f})$ be their rank-$4$ spin realizations, and set $W_i := (\bigwedge^2_0 V_i)(w_i)$.
\begin{enumerate}
\item \textnormal{(Petersson and Deligne period relations across all critical integers):} For each $i$, every even integer $m$ with $2 \le m \le \kappa_i - 2$, and $j = 1 - m$ (exhausting all critical integers of the finite degree-$5$ standard $L$-function $L_{\mathrm{std}}(F_i, s)$ normalized with center $1/2$), we have $L_{\mathrm{std}}(F_i, m) \neq 0$, $L_{\mathrm{std}}(F_i, j) \neq 0$, and
\[
q_i \;\sim\; t^{2w_i} I_i \;\sim\; t^{2w_i + 3} N_i, \qquad c^+(W_i) \;\sim\; c^-(W_i) \;\sim\; t^{-w_i} q_i,
\]
\[
L_{\mathrm{std}}(F_i, m) \;\sim\; t^{3m} c^+(W_i) \;\sim\; t^{3m - w_i} q_i, \qquad L_{\mathrm{std}}(F_i, j) \;\sim\; t^{2j} c^-(W_i) \;\sim\; t^{2j - w_i} q_i.
\]
  For each $m$ in the positive critical range, the same relation $t^{3m - w_i} q_i$ holds for the finite standard $L$-function twisted by any even primitive Dirichlet character.
\item \textnormal{(Single-form and multi-form algebraic independence):} The $3r + 1$ numbers $\pi$ and $(c^+(V_i), c^-(V_i), N_i)_{i=1}^r$ are algebraically independent over $k$. In each triple one may replace $N_i$ by $I_i$ or by any one of the indicated critical values (positive, negative, or even-character twisted) for $F_i$.

\end{enumerate}
\end{maintheorem}
\begin{maintheorem}[{Exact Degree-5 Standard $L$-Value Effectiveness Threshold, Exact Wan Volume Degrees, and Effective Ring Classifications in Column and Petersson Fields; \S5}]\label{the:3}
In the setting of Theorem 2, for each $i$ select either the four scalar coordinates of the top column $X_i$ (weight $w_i$ each) or the single Petersson quadric $q_i$ (weight $2w_i$), and let $\mathcal{Z}$ be the resulting list of coordinates (in particular allowing all columns or all quadrics), with $K := k(t, \mathcal{Z})$.
\begin{enumerate}
\item \textnormal{(Exact intersections in $K^{\mathrm{alg}}$ and exact Wan degrees):} The coordinates of $(t, \mathcal{Z})$ are algebraically independent over $k$, and all three period tiers are determined exactly:
\[
\operatorname{Frac}(\mathcal{P}) \cap K^{\mathrm{alg}} = K, \qquad \mathcal{P}[1/\pi] \cap K^{\mathrm{alg}} = k[t, t^{-1}, \mathcal{Z}], \qquad \mathcal{P} \cap K^{\mathrm{alg}} = k[t, \mathcal{Z}].
\]
  For every nonzero polynomial $f \in k[t, \mathcal{Z}]$, its exact Wan semialgebraic volume degree $\deg_{\mathrm{Wan}}(f)$ equals $1$ plus its weighted degree (assigning weight $1$ to $t$, weight $w_i$ to each entry of $X_i$, and weight $2w_i$ to $q_i$).
\item \textnormal{(Exact effectiveness threshold for degree-$5$ standard $L$-values):} For every genuine full-level even-weight Siegel eigenform $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 4$ even, $w = 2\kappa - 3$) with real algebraic Fourier coefficients and every even critical integer $2 \le m \le \kappa - 2$ (also with any even primitive Dirichlet twist):
\begin{itemize}
\item If $3m < 2\kappa - 3$, then $L_{\mathrm{std}}(F, m) \notin \mathcal{P}$.
\item If $3m > 2\kappa - 3$ (equivalently $3m \ge 2\kappa - 3$, since $m$ is even and $2\kappa - 3$ is odd), then $L_{\mathrm{std}}(F, m) \in \mathcal{P}$ with exact Wan semialgebraic volume degree
\[
\deg_{\mathrm{Wan}}\bigl(L_{\mathrm{std}}(F, m)\bigr) \;=\; 1 + w + 3m \;=\; 2\kappa - 2 + 3m.
\]
  Every untwisted negative critical value $L_{\mathrm{std}}(F, 1 - m)$, both Petersson norms $I$ and $N$, and $c^\pm(W)$ lie in $\mathcal{P}[1/\pi] \setminus \mathcal{P}$, whereas $q \sim t^{2w} I \sim t^{2w+3} N \in \mathcal{P}$ has exact Wan degree $1 + 2w = 4\kappa - 5$. Moreover, no $h$-th root ($h > 1$) of $I$, $N$, or any of these critical values belongs to $\operatorname{Frac}(\mathcal{P})$.
\end{itemize}
\item \textnormal{(Kurokawa's $\Upsilon_{20}$):} For $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa = 20, w = 37$), the six lower positive critical values $L_{\mathrm{std}}(\Upsilon_{20}, m)$ ($m = 2, 4, 6, 8, 10, 12$) are not effective periods, whereas $L_{\mathrm{std}}(\Upsilon_{20}, 14)$, $L_{\mathrm{std}}(\Upsilon_{20}, 16)$, and $L_{\mathrm{std}}(\Upsilon_{20}, 18)$ are effective periods of exact Wan degrees $80$, $86$, and $92$, respectively.

\end{enumerate}
\end{maintheorem}
\begin{maintheorem}[{Hilbert Modular Forms, Yoshida's Period Conjecture, All-Degree Asai Motives, and Dyadic Asai Mumford--Tate; \S6}]\label{the:4}
Let $f_1, \dots, f_s$ be non-CM cuspidal Hilbert Hecke newforms over totally real number fields $F_1, \dots, F_s$ ($d_i = [F_i:\mathbb{Q}] \ge 2$) of cohomological weights $\mathbf{k}_i = (k_{i,\tau})_{\tau \in \Sigma_{F_i}}$ ($k_{i,\tau} \ge 2$ of the same parity, $k_{i,0} := \max_\tau k_{i,\tau}$), and let $R_{\mathrm{Hilb}}$ be the number of twist-equivalence classes in $\bigsqcup_{i=1}^s (\Sigma_{F_i} \times \operatorname{Hom}(F_{f_i}, k))$ (Theorem 6.3).
\begin{enumerate}
\item \textnormal{(All-prime monodromy):} For every prime $\ell \ge 2$, the connected $\ell$-adic algebraic monodromy group of $\chi_{\mathrm{cyc},\ell}^{-1} \times \prod_j \rho_{\alpha_j, \ell}$ has derived subgroup $\prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$ and exact dimension $1 + 3 R_{\mathrm{Hilb}}$; on $\bigoplus_i \operatorname{As}_{\mathbb{Q}}(f_i)$, the derived subgroup is a finite-kernel central image of $\prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$ (for example $\mathrm{SO}_4$ on a single coefficient block---or when $[E_f : \mathbb{Q}] = 1$---in the non-conjugate-twist real-quadratic case, and $\mathrm{SO}_4^{[E_f:\mathbb{Q}]}$ in general) and the connected group likewise has exact dimension $1 + 3 R_{\mathrm{Hilb}}$.
\item \textnormal{(Full Mumford--Tate and Grothendieck's Period Conjecture under Hypothesis (SC)):} Suppose for each $i$ that $d_i$ is odd or $f_i$ is discrete series at some finite place of $F_i$, and let $M_{\mathrm{Hilb}} := \bigoplus_{i=1}^s \bigoplus_{\tau \in \Sigma_{F_i}} M_{\mathbb{Q}}(f_i, \tau)$ be the direct sum of the rational quaternionic Shimura-curve realizations over a common finite extension (\S6.2). Then $\operatorname{trdeg}_k k(P_{M_{\mathrm{Hilb}}}) \ge 1 + 3 R_{\mathrm{Hilb}}$; whenever each $f_i$ has trivial central character and trivial inner-twist group (automatic when $F_{f_i} = \mathbb{Q}$ and $\omega_{f_i} = 1$) and $\{f_i\}$ has no cross-embedding or cross-form twist equivalences, we have
\[
\begin{aligned}
G_\ell^\circ(M_{\mathrm{Hilb}}) &= \operatorname{MT}(M_{\mathrm{Hilb}})_{\mathbb{Q}_\ell} \quad (\forall\, \ell \ge 2), \\
\operatorname{trdeg}_k k(P_{M_{\mathrm{Hilb}}}) &= \dim G_{\mathrm{mot},k}(M_{\mathrm{Hilb}}) = \dim \operatorname{MT}(M_{\mathrm{Hilb}}) = 1 + 3 \sum_{i=1}^s d_i [F_{f_i}:\mathbb{Q}].
\end{aligned}
\]
  In particular, for a single rational non-CM Hilbert newform $f$ with trivial central character and no conjugate twists under Hypothesis (SC), $\pi$ and the $2d$ fundamental Deligne periods $c^\pm(M(f, \tau))$ ($\tau \in \Sigma_F$) are algebraically independent over $k$.
\item \textnormal{(All-degree Asai motives, real-quadratic equality, signed periods with $\pi$, Hilbert $L$-value effectiveness threshold, and all-degree dyadic Asai Mumford--Tate):} For a non-CM Hilbert newform $f$ over a totally real field $F$ of arbitrary degree $d \ge 2$ and arbitrary level (including even $d$ at level $1$, with no Hypothesis (SC) required), $\dim G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = 1 + 3 r_{\operatorname{As}}(f)$ ($\forall\, \ell \ge 2$) and $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) \ge 1 + 3 r_{\operatorname{As}}(f)$. When $d = 2$ and $f$ has no conjugate twists (excluding also twisted base changes), the algebraic orthogonal pairing via $\mathrm{Spin}_4 \twoheadrightarrow \mathrm{SO}_4$ gives exact equality $G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_\ell}$ ($\forall\, \ell \ge 2$) and $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) = \dim G_{\mathrm{mot},k}(\operatorname{As}_{\mathbb{Q}}(f)) = 1 + 6[E_f:\mathbb{Q}]$ (exact transcendence degree $7$ when $F_f = \mathbb{Q}$). Furthermore:
\begin{itemize}
\item for any non-CM Hilbert newform $f$ (arbitrary coefficient field $F_f$ and arbitrary parallel or non-parallel weight $k_\tau \ge 2$) and any coefficient embedding $\iota : F_f \hookrightarrow k$ whose $d$ real-embedding conjugates lie in distinct twist classes, the signed holomorphic Betti coordinates $\{\alpha_\varepsilon\}$ of the $\iota$-block satisfy $\operatorname{trdeg}_k k(\pi, \{\alpha_\varepsilon\}_\varepsilon) \ge d + 2$, and every nonzero linear holomorphic Asai period $\alpha$ of that block is an effective period with exact Wan volume degree $\deg_{\mathrm{Wan}}(\alpha) = 1 + W_{\mathrm{As}} = 1 + \sum_\tau (k_\tau - 1)$;
\item for any rational ($F_f = \mathbb{Q}$) non-CM $f$ without conjugate twists of weight $k_\tau \ge 3$ (which is automatically parallel and even, $k_\tau \equiv \kappa \ge 4$), there is a fixed sign-convention tuple $\delta \in \{\pm 1\}^{\Sigma_F}$ (explicitly $\delta = (-1, \dots, -1)$ for the $j = m - 1$ index shift of~\cite{BSW17} under the standard partial-involution convention) such that Shimura's signed periods satisfy $\alpha_{\delta\varepsilon} \sim t^{d(\kappa - 1)} u(\varepsilon, f)$ for all $\varepsilon \in \{\pm 1\}^{\Sigma_F}$ and \textbf{exact equality} $\operatorname{trdeg}_k k(\pi, \{u(\varepsilon, f)\}_\varepsilon) = d + 2$; for \textbf{every} $\mathbb{F}_2$-affine basis $\{\varepsilon_0, \dots, \varepsilon_d\}$ of $\{\pm 1\}^{\Sigma_F}$, the $d + 2$ numbers $\pi, u(\varepsilon_0, f), \dots, u(\varepsilon_d, f)$ are algebraically independent over $k$, and for any finite-order Hecke characters $\chi_0, \dots, \chi_d$ of $F$ and critical integers $m_0, \dots, m_d \in \{1, \dots, \kappa - 1\}$ with $L(f \otimes \chi_j, m_j) \neq 0$ whose sign tuples $\varepsilon(\chi_j, m_j) := ((-1)^{m_j} \chi_{j,\tau}(-1))_{\tau \in \Sigma_F}$ equal $\varepsilon_j$ (automatic nonvanishing at $m_j = \kappa - 1$, where characters of every signature exist), the $d + 2$ numbers consisting of $\pi$ and the $d + 1$ primitive twisted $L$-values $L(f \otimes \chi_0, m_0), \dots, L(f \otimes \chi_d, m_d)$ are algebraically independent over $k$; every nonzero primitive critical $L(f \otimes \chi, m)$ with $1 \le m \le \kappa - 2$ lies outside $\mathcal{P}$, whereas $L(f \otimes \chi, \kappa - 1) \in \mathcal{P}$ has exact Wan degree $1 + d(\kappa - 1)$; and the dyadic Mumford--Tate conjecture holds in every degree $d \ge 2$:
\[
G_2^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr)_{\mathbb{Q}_2}, \qquad \dim G_\ell^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; \dim \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; 1 + 3d \quad (\forall\, \ell \ge 2).
\]

\end{itemize}
\end{enumerate}
\end{maintheorem}
\begin{maintheorem}[{Higher-Rank Automorphic Disjointness and Generalized Grothendieck--Andr\'e Inequality for Varying Mixed Nori Motives; \S7}]\label{the:5}
\leavevmode
\begin{enumerate}
\item \textnormal{(Higher-rank disjointness over $k(\pi)$ and $\mathcal{F}_{w_{\min}}$):} Let $M_{\mathrm{Siegel}} = \bigoplus_{a=1}^{r_1} M_{\mathbb{Q}}(F_a)$ be any finite direct sum of genuine genus-$2$ Siegel motives satisfying the matching local-genericity condition of Theorem 1(2) on the entire collection, of minimal motivic weight $w_{\min} := \min_a (k_{a,1} + k_{a,2} - 3) \ge 3$. Then $k(\pi, P_{M_{\mathrm{Siegel}}})$ is algebraically disjoint over $k(\pi)$ from the compositum $\mathcal{L}_{\mathrm{base}}$ of $\mathcal{F}_{w_{\min}}$ with the period fields of all abelian varieties over $k$, all classical $\mathrm{GL}_2/\mathbb{Q}$ modular forms, all Hilbert and Asai motives, all mixed Tate motives over $k$, and all Baker logarithms $\log \alpha$ ($\alpha \in k^\times$). Analogously, any jointly independent finite direct sum $M_{\mathrm{Hilb}}$ of Hilbert motives (Theorem 6.4(2)) and real-quadratic Asai motives (Theorem 6.6(2)) having $k_\tau \ge 3$ for every real embedding $\tau$ and no cross-embedding or cross-form twist equivalences across the combined list is algebraically disjoint over $k(\pi)$ from genuine Siegel, abelian, classical modular, mixed Tate, and Baker-logarithm periods.
\item \textnormal{(Generalized Grothendieck--Andr\'e inequality for varying mixed Nori motives):} Fix any single jointly eligible direct sum $U_0 = U_{\mathrm{Siegel}} \oplus U_{\mathrm{Hilb}} \oplus U_{\mathrm{class}} \oplus U_{1\text{-mot}} \in \mathcal{M}(k)$ (Corollary 7.3). Then for every subfield $L \subset \mathbb{C}$ and every mixed Nori motive $M \in \mathcal{M}(L)$ whose constant quotient $C_M \in \mathcal{M}(k)$ (formed after extending scalars to $Lk$ and descending to finite type as in~\cite[\S6]{LL26c}) belongs to $\langle U_0 \rangle^\otimes \subset \mathcal{M}(k)$,
\[
\operatorname{trdeg}_{\mathbb{Q}} L(P_M) \;\ge\; \dim G_{\mathrm{mot},L}(M).
\]

\end{enumerate}
\end{maintheorem}
\subsection{Relation to Prior Work}\label{sec:prior}

The $\ell$-adic Galois representations attached to cohomological genus-$2$ Siegel modular forms were constructed by Taylor~\cite{Tay93}, Laumon~\cite{Lau05}, and Weissauer~\cite{Wei05,Wei09}, with Arthur's discrete-spectrum classification for $\mathrm{GSp}_4$ proved by Gee--Ta\"{\i}bi~\cite{GT19}, ramified local-global compatibility and full cohomological synthesis in Weiss~\cite[Theorem 3.1]{Weis22}, and local Langlands parametrization in Gan--Takeda~\cite[Main Theorem]{GT11}. Big-image theorems for $\mathrm{GSp}_4$ were previously restricted to almost all primes $\ell$ (Dieulefait, Ramakrishnan, Weiss~\cite{Weis22}). On the $2$-dimensional modularity side, Kisin~\cite{Kis09} and Emerton~\cite{Eme11} established the residually irreducible regular odd Fontaine--Mazur conjecture over $\mathbb{Q}$ in most cases, Pan~\cite[Theorems 1.0.2 and 1.0.4]{Pan22} resolved the residually reducible case and assembled the full odd regular theorem for all $\ell \ge 5$ (and all non-exceptional $\ell = 3$ cases), Zhang~\cite[Theorem 1.0.2]{Zha26} completed $\ell = 3$, and OpenAI~\cite[Theorem 1.1]{OAI-FM2} established $\ell = 2$. For degree-$5$ standard $L$-values, B\"ocherer~\cite{Boc85}, Mizumoto~\cite{Miz91}, and Horinaga--Pitale--Saha--Schmidt~\cite[Theorem 1.1 and (24)]{HPSS21} proved algebraicity modulo Petersson norms and powers of $\pi$, while Ma~\cite[Theorem 1.1, Proposition 7.3, and \S7.2]{Ma18} treated holomorphic extension of cusp forms on smooth toroidal compactifications. On the Hilbert/Asai side, our presentation builds on Carayol~\cite{Car86}, Taylor~\cite{Tay89}, Blasius--Rogawski~\cite{BR93}, Blasius~\cite{Bla06}, Saito~\cite{Sai09}, Barnet-Lamb--Gee--Geraghty--Taylor~\cite{BLGGT14}, Brylinski--Labesse~\cite{BL84}, Harder~\cite{Har87}, Nekov\'a\v{r}~\cite{Nek18}, Barrera Salazar--Williams~\cite{BSW17}, Shimura~\cite{Shi78,Shi88}, and Yoshida~\cite{Yos94a,Yos94b,Yos95,Yos01}.

Our period-transcendence proofs use OpenAI's period-monodromy orbit theorem~\cite[\S\S5.3, 7.3, 8.1]{OAI-M}, the simultaneous SNC boundary-pair suspension of Long--Le Blanc~\cite[\S8.1]{LL26a} and OpenAI~\cite[Lemma 8.1]{OAI-M}, Belkale--Brosnan~\cite[Theorem 2.6 and \S4]{BB03}, Viu-Sos~\cite[\S3]{VS15}, and in Theorem 5(2) the $1$-motive and relative mixed Nori theorems of Long--Le Blanc~\cite[Theorem A]{LL26b} and~\cite[\S2, Theorem B]{LL26c} (which invoke OpenAI's effective Zilber--Pink theorem for mixed Shimura varieties~\cite[Theorem 7.6(ii)]{OAI-ZP} in their respective $g = 0$ instances). The Sen adjoint Hodge--Tate weight separation in \S7 parallels Wu--Peng's separation of mirror quintic Calabi--Yau $\mathrm{GSp}_4$ periods from curve periods~\cite[Proposition 7.3]{WP26}; our results concern higher-weight automorphic Siegel and Hilbert motives and are distinct in scope from mirror quintic Calabi--Yau threefolds~\cite{WP26}, abelian Shimura moduli, and classical $\mathrm{GL}_2/\mathbb{Q}$ modular forms.

\FloatBarrier
\section{Compatible Interior Cohomology Presentations, Dual-Isotype Symplectic Pairings, and $F^0$-Normality}\label{sec:prelim}

In this section we place the interior cohomology realizations of genus-$2$ Siegel and Hilbert automorphic forms cleanly inside the category $\mathcal{C}$ of compatibly presented systems over number fields~\cite[\S\S5.3 and 8.1]{OAI-M}, construct algebraic symplectic pairings across arbitrary levels and both weight parities, and establish the $F^0$-orbit normality criterion relating $G_2^\circ$ to $\operatorname{MT}$.

\subsection{SNC Boundary-Pair Suspension and Interior Cohomology}

Recall from~\cite[\S8.1, pp. 42--43]{OAI-M} that over a number field $L \subset \mathbb{C}$, the category $\mathcal{C}_L$ of compatibly presented systems consists of subquotients of finite direct sums of tensor products of Tate objects $\mathbb{Q}(m)$ ($m \in \mathbb{Z}$, with $\mathbb{Q}(-1) = H^1(\mathbb{G}_m)$) and cohomology groups of smooth quasi-projective varieties or smooth divisor pairs over $L$, where all defining maps preserve Betti mixed Hodge structures, algebraic de Rham realizations with Hodge filtrations, and $2$-adic \'etale Galois representations compatibly under comparison. In particular, $\mathcal{C}_L$ is closed under finite direct sums, tensor products, duals, kernels, cokernels, images, and compatible idempotents.

\begin{proposition}[{Line-Bundle Suspension for Smooth Quasi-Projective SNC Pairs; cf.~\cite[\S8.1]{LL26a} and~\cite[Lemma 8.1]{OAI-M}}]\label{pro:2-1}
Let $X$ be a smooth quasi-projective variety of dimension $n \ge 0$ over a number field $L \subset \mathbb{C}$, and let $D = \bigcup_{j=1}^c D_j \subset X$ ($c \ge 0$) be a strict normal crossings divisor over $L$ (each $D_j$ smooth, with all nonempty intersections $D_I := \bigcap_{j \in I} D_j$ smooth of pure codimension $|I|$). Then for every $a \ge 0$:
\begin{enumerate}
\item The relative cohomology $H^a(X, D)$ is isomorphic in Betti mixed Hodge structures, algebraic de Rham cohomology, and $\ell$-adic \'etale cohomology (for every prime $\ell$) to a compatible direct summand $\epsilon H^{a+c}(R)(c)$ of the twisted cohomology of a smooth quasi-projective variety $R$ of dimension $n + c$ over $L$; hence $H^a(X, D) \in \mathcal{C}_L$.
\item For every prime $\ell$, the $\ell$-adic Hodge--Tate indices of $H^a_{\mathrm{\acute{e}t}}(X_{\overline{L}}, D_{\overline{L}}; \mathbb{Q}_\ell)$ lie in $[0, a] \cap [0, n]$.

\end{enumerate}
\end{proposition}
\begin{proof}
For $c = 0$, take $R = X$, $\epsilon = \mathrm{id}$. For $c \ge 1$, let $\sigma_j \in H^0(X, \mathcal{O}_X(D_j))$ cut out $D_j$ with simple zeros, and inside $\operatorname{Tot}(\bigoplus_{j=1}^c (\mathcal{O}_X \oplus \mathcal{O}_X(D_j)))$ define the closed subvariety $R := \{(x; (u_j, v_j)_{j=1}^c) : u_j v_j = \sigma_j(x)\;\forall j\} \xrightarrow{\pi} X$. Local SNC coordinates $(z_1, \dots, z_m, w_1, \dots, w_{n-m})$ near any point $x_0 \in X$ show immediately that $R$ is smooth and quasi-projective of dimension $n + c$ over $L$, with commuting retractions $e_j : R \to R$ replacing $(u_j, v_j)$ by $(1, \sigma_j(x))$. Setting $\epsilon := \prod_{j=1}^c (\mathrm{id} - e_j^*)$ projects $H^{a+c}(R)$ onto the simultaneous kernel of all $e_j^*$. Over a small polydisc $U$ around $x_0$ meeting $m$ boundary components ($z_1 = 0, \dots, z_m = 0$), the preimage $\pi^{-1}(U)$ splits as a product of $m$ copies of $\{u_j v_j = z_j\}$ over discs (each contractible by simultaneous radial contraction of $(u_j, v_j, z_j)$ to the origin) and $c - m$ trivial $\mathbb{G}_m$-factors; hence the simultaneous idempotent $\epsilon$ annihilates every derived stalk $(R^*\pi_* \mathbb{Q})_{x_0}$ whenever $m \ge 1$ ($x_0 \in D$) and over $X \setminus D$ isolates purely the top degree $R^c \pi_* \mathbb{Q} \cong \mathbb{Q}(-c)$. By the realization-compatible identification of~\cite[\S8.1, p. 16]{LL26a}, $\epsilon H^{a+c}(R)$ is canonically isomorphic to $H^a(X, D)(-c)$ in Betti, algebraic de Rham, and $\ell$-adic \'etale cohomology. For part (2), let $\overline{X}$ be a smooth projective Hironaka compactification of $X$ over $L$ with SNC boundary $P := \overline{X} \setminus X$ such that $\overline{D} \cup P$ is SNC. By the open-variety $p$-adic de Rham comparison theorem applied to the smooth quasi-projective variety $R$ of part~(1), $H^a_{\mathrm{\acute{e}t}}(X_{\overline{L}}, D_{\overline{L}}; \mathbb{Q}_\ell)$ is de Rham at every place above $\ell$, so the Hodge--Tate weight functor is exact on all subquotients and extensions appearing below. The spectral sequences of the closed cover $\overline{D}$ and the open complement $\overline{X} \setminus P$ express $H^a(X, D)$ as a successive extension of subquotients of $H^{a - r - q}(\overline{D}^{(r)} \cap P^{(q)})(-q)$ ($r, q \ge 0$), where $\overline{D}^{(r)} \cap P^{(q)}$ is smooth projective of dimension $n - r - q$. By Faltings's comparison theorem, $H^m(Y_{\overline{L}}, \mathbb{Q}_\ell)$ for smooth projective $Y$ has Hodge--Tate indices in $[0, m] \cap [0, \dim Y]$; twisting by $(-q)$ shifts indices into $[q, a - r] \cap [q, n - r] \subseteq [0, a] \cap [0, n]$.
\end{proof}

\begin{proposition}[{Compatible Presentation of Interior Cohomology on Siegel and Hilbert Kuga--Sato Towers}]\label{pro:2-2}
Let $S_M$ be either the canonical model over $\mathbb{Q}$ of the fine neat Siegel modular threefold $\mathcal{A}_{2,M}$ ($M \ge 3$) or a fine neat Hilbert modular PEL chart $Y^*_{F,M}$ ($M \ge 3$) over $\mathbb{Q}$ of dimension $d = [F:\mathbb{Q}]$, let $f_m : \mathcal{A}^m \to S_M$ be the $m$-fold fiber power of the universal abelian scheme over $S_M$, and let $\mathcal{V}$ be an algebraic local system cut out from $R^q f_{m,*} \mathbb{Q}$ by a fiberwise algebraic correspondence projector $\varepsilon_{\mathrm{fib}}$ (built from fiberwise K\"unneth projectors, factor permutations, and relative polarizations). For the full determinant Hilbert variety we apply this construction on finite covers and descend as in \S6.3. The following statements hold.
\begin{enumerate}
\item The interior cohomology $H^{d_S}_!(S_M, \mathcal{V}) := \operatorname{im}(H^{d_S}_c(S_M, \mathcal{V}) \to H^{d_S}(S_M, \mathcal{V}))$ ($d_S = 3$ for $\mathcal{A}_{2,M}$, $d_S = d$ for $Y^*_{F,M}$) is a compatibly presented pure system in $\mathcal{C}_{\mathbb{Q}}$ of weight $d_S + q$ (and a pure rational Nori motive in $\mathcal{M}(\mathbb{Q})$).
\item Every element of the algebraically normalized finite-level Hecke algebra $\mathcal{H}_M = \mathcal{H}(G(\mathbb{A}_f)//K(M))$ acts compatibly on $H^{d_S}_!(S_M, \mathcal{V})$ via finite \'etale algebraic correspondences over $\mathbb{Q}$, inducing morphisms in $\mathcal{C}_{\mathbb{Q}}$ and in $\mathcal{M}(\mathbb{Q})$.
\item For every genuine cohomological cuspidal automorphic representation $\pi$ of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ of weight $(k_1, k_2)$ ($k_1 \ge k_2 \ge 3$, $w = k_1 + k_2 - 3$) occurring at neat level $M \ge 3$, with coefficient field $E$ for the algebraically normalized Hecke action on $\pi_f^{K(M)}$, choosing $m = k_1 + k_2 - 6$ and the highest-weight projector $\varepsilon_{a,b}$ ($a = k_1 - 3, b = k_2 - 3$) and a primitive rational idempotent in the split simple factor of the Hecke image algebra yields a pure compatible rational system $M_{\mathbb{Q}}(\pi_f) \in \mathcal{C}_{\mathbb{Q}}$ (and Nori motive in $\mathcal{M}(\mathbb{Q})$) of weight $w$ and $\mathbb{Q}$-dimension $4[E:\mathbb{Q}]$ equipped with a compatible $E$-action, decomposing after coefficient extension to $k$ as $M_{\mathbb{Q}}(\pi_f) \otimes_{\mathbb{Q}} k = \bigoplus_{\sigma : E \hookrightarrow k} V(\pi_f^\sigma)$ where each $V(\pi_f^\sigma)$ is $4$-dimensional with Hodge--Tate indices $\{0, k_2 - 2, k_1 - 1, w\}$ and $\ell$-adic realization isomorphic to $\rho_{\pi^\sigma, \lambda}$.

\end{enumerate}
\end{proposition}
\begin{proof}
Choose any smooth projective compactification $j : \mathcal{A}^m \hookrightarrow \overline{\mathcal{A}^m}$ over $\mathbb{Q}$ such that $D := \overline{\mathcal{A}^m} \setminus \mathcal{A}^m$ is a strict normal crossings divisor over $\mathbb{Q}$ (Hironaka). By Proposition 2.1(1), both $H^{d_S+q}(\overline{\mathcal{A}^m}, D)$ and $H^{d_S+q}(\mathcal{A}^m)$ lie in $\mathcal{C}_{\mathbb{Q}}$, and the canonical restriction map
\[
r : H^{d_S+q}(\overline{\mathcal{A}^m}, D) \;\longrightarrow\; H^{d_S+q}(\mathcal{A}^m)
\]
is a morphism in $\mathcal{C}_{\mathbb{Q}}$ (and in $\mathcal{M}(\mathbb{Q})$~\cite{HMS17}) whose image is precisely $H^{d_S+q}_!(\mathcal{A}^m) = \operatorname{im}(H^{d_S+q}_c(\mathcal{A}^m) \to H^{d_S+q}(\mathcal{A}^m))$. Because the abelian scheme $f_m : \mathcal{A}^m \to S_M$ is proper, every relative algebraic correspondence $\Gamma \in \mathrm{CH}^{\dim_{S_M} \mathcal{A}^m}(\mathcal{A}^m \times_{S_M} \mathcal{A}^m)_{\mathbb{Q}}$ has proper projections to both factors of $\mathcal{A}^m$, and therefore induces compatible endomorphisms of both $H^{d_S+q}_c(\mathcal{A}^m)$ and $H^{d_S+q}(\mathcal{A}^m)$ commuting with $r$ in Betti, algebraic de Rham, and $\ell$-adic \'etale cohomology (and in Nori motives via functoriality and duality, with no extension to a compactification $\overline{\mathcal{A}^m}$ needed). In particular, the Lieberman--Deninger--Murre K\"unneth projectors~\cite{DM91} splitting $Rf_{m,*}\mathbb{Q} \cong \bigoplus_q R^q f_{m,*}\mathbb{Q}[-q]$ and the fiberwise permutation and relative polarization correspondences cutting out the highest-weight subsheaf $\mathcal{V} \subset R^q f_{m,*}\mathbb{Q}$ define a compatible idempotent $\varepsilon_{\mathrm{fib}}$ on $H^{d_S+q}_!(\mathcal{A}^m)$, realizing $H^{d_S}_!(S_M, \mathcal{V}) = \varepsilon_{\mathrm{fib}} \operatorname{im}(r) \in \mathcal{C}_{\mathbb{Q}}$.

For part (2), every double coset $K(M) g K(M)$ ($g \in G(\mathbb{A}_f)$) acts via the finite \'etale correspondence $S_{K'} \rightrightarrows S_M$ for the neat open compact subgroup $K' := K(M) \cap g K(M) g^{-1}$ (equivalently passing to a principal subgroup $K(M') \subseteq K'$ and dividing the pushforward trace by $[K' : K(M')]$), lifting via the universal quasi-isogeny on $\mathcal{A}^m$ to finite \'etale morphisms on $\mathcal{A}^m_{K'} \rightrightarrows \mathcal{A}^m_M$ compatible with $r$ and $\varepsilon_{\mathrm{fib}}$ in all three realizations and in Nori motives (using the algebraic Hecke normalization on cohomology so that the rational structure and coefficient field $E$ are preserved without half-integral unitarization twists).

For part (3), by Weissauer~(\cite[Theorem I]{Wei05}; \cite[Theorem I and Ch. IV]{Wei09}), Gee--Ta\"{\i}bi~\cite{GT19}, and Faltings--Chai~\cite[Ch. VI, Theorem 5.5]{FC90}, the $\pi_f$-isotypic component of $H^3_!(\mathcal{A}_{2,M}, \mathcal{V}_{a,b})_{\mathbb{C}}$ decomposes as $\pi_f^{K(M)} \otimes V(\pi_f)$ where $\dim V(\pi_f) = 4$ (for general-type non-CAP non-endoscopic $\pi$, both $\pi_\infty^{\mathrm{hol}} \otimes \pi_f$ and $\pi_\infty^{\mathrm{gen}} \otimes \pi_f$ occur with multiplicity $1$, contributing Hodge types $(w, 0) \oplus (0, w)$ and $(k_1 - 1, k_2 - 2) \oplus (k_2 - 2, k_1 - 1)$). Distinct irreducible $\mathrm{GSp}_4(\mathbb{A}_f)$-representations with $K(M)$-fixed vectors give non-isomorphic finite-dimensional irreducible modules over the full finite-level Hecke algebra $\mathcal{H}_M$. Let $\mathcal{A} \subset \operatorname{End}_{\mathbb{Q}}(H^3_!(\mathcal{A}_{2,M}, \mathcal{V}_{a,b}))$ be the finite-dimensional semisimple image $\mathbb{Q}$-algebra of the algebraically normalized Hecke correspondences, and let $e_{\mathrm{iso}} \in Z(\mathcal{A})$ be the rational central idempotent projecting onto the $\operatorname{Gal}(k/\mathbb{Q})$-orbit of the $\pi_f$-isotypic component. Then $D := e_{\mathrm{iso}} \mathcal{A}$ is a central simple algebra over $E = Z(D)$ satisfying $D \otimes_{E, \sigma} \mathbb{C} \cong M_{m_\pi}(\mathbb{C})$ for every $\sigma : E \hookrightarrow \mathbb{C}$, where $m_\pi := \dim \pi_f^{K(M)}$. On the rational algebraic de Rham top filtration space $W_{\mathrm{top}} := \mathrm{Fil}^w\bigl(e_{\mathrm{iso}} H^3_!(\mathcal{A}_{2,M}, \mathcal{V}_{a,b})_{\mathrm{dR}}\bigr)$ (defined over $\mathbb{Q}$ via the canonical model of $\mathcal{A}_{2,M}$ over $\mathbb{Q}$), each complex embedding $\sigma : E \hookrightarrow \mathbb{C}$ sees $W_{\mathrm{top}} \otimes_{E, \sigma} \mathbb{C} \cong (\pi_f^\sigma)^{K(M)}$ of $\mathbb{C}$-dimension $m_\pi$ because $h^{w,0}(V(\pi_f^\sigma)) = 1$. Hence $\dim_E W_{\mathrm{top}} = m_\pi$, so the $m_\pi^2$-dimensional central simple $E$-algebra $D$ embeds faithfully into $\operatorname{End}_E(W_{\mathrm{top}}) \cong M_{m_\pi}(E)$ and therefore splits over $E$: $D \cong M_{m_\pi}(E)$. Choosing a primitive idempotent $e_{\mathbb{Q}} \in D \cong M_{m_\pi}(E)$ cuts out the rational compatible system $M_{\mathbb{Q}}(\pi_f) := e_{\mathbb{Q}} H^3_!(\mathcal{A}_{2,M}, \mathcal{V}_{a,b}) \in \mathcal{C}_{\mathbb{Q}}$ (and Nori motive in $\mathcal{M}(\mathbb{Q})$) of $\mathbb{Q}$-dimension $4[E:\mathbb{Q}]$ equipped with a compatible $E$-action, decomposing after extending coefficients to $k$ as $M_{\mathbb{Q}}(\pi_f) \otimes_{\mathbb{Q}} k = \bigoplus_{\sigma : E \hookrightarrow k} V(\pi_f^\sigma)$. By Weissauer~\cite[Theorem I]{Wei05},~\cite[Theorem I and Ch. IV]{Wei09} and Weiss~\cite[Theorem 3.1]{Weis22}, at every prime $p \nmid M\ell$ where $\pi_p$ is unramified, the geometric Frobenius characteristic polynomial on the $4$-dimensional summand $V(\pi_f^\sigma)_\ell$ equals the degree-$4$ spin Euler polynomial $L_p(\pi_p^\sigma, X)^{-1}$ of $\pi^\sigma$, matching that of $\rho_{\pi^\sigma, \lambda}$; hence by Chebotarev density and the Brauer--Nesbitt theorem, the semisimplification of $V(\pi_f^\sigma)_\ell$ is isomorphic to $\rho_{\pi^\sigma, \lambda}$; because any finite-dimensional representation whose semisimplification is irreducible is itself irreducible (hence semisimple and isomorphic to its semisimplification), Proposition 3.1 below implies that the $\ell$-adic realization is isomorphic to $\rho_{\pi^\sigma, \lambda}$ itself at every prime $\ell \ge 2$.
\end{proof}

\subsection{Dual-Isotype Algebraic Symplectic Pairing Across Arbitrary Levels and Both Weight Parities}

At general level $M \ge 3$ when $\pi$ has nontrivial central character $\omega_\pi$ or odd $k_1 + k_2$ (even motivic weight $w = k_1 + k_2 - 3$), the Poincar\'e pairing on $H^3_!(\mathcal{A}_{2,M}, \mathcal{V}_{a,b})$ may vanish identically on a single isotype $\pi_f^{K(M)} \otimes V(\pi_f)$ (when $\pi_f \not\cong \pi_f^\vee$), and even when $\pi_f \cong \pi_f^\vee$, the pairing on $H^3_!$ has sign $(-1)^w$, which is symmetric rather than skew-symmetric when $w$ is even. The next proposition handles all levels and both weight parities uniformly.

\begin{proposition}[{Compatible Algebraic Symplectic Pairing and Component-Character Twists}]\label{pro:2-3}
Let $\pi$ be a genuine cohomological cuspidal automorphic representation of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ of weight $(k_1, k_2)$ ($k_1 \ge k_2 \ge 3$, $w = k_1 + k_2 - 3$) and unitary central character $\omega_\pi$. Fix a fine neat level $M \ge 3$ divisible by the conductor of $\omega_\pi$ at which $\pi_f^{K(M)} \neq 0$, and let $L / \mathbb{Q}$ be a finite abelian extension inside $k$ over which all geometric connected components $C_a$ of $\mathcal{A}_{2,M}$ are defined (equivalently trivializing the Artin motives of all Dirichlet characters factoring through $\mathbb{A}_f^\times / (\mathbb{Q}_{>0}^\times \cdot \nu(K(M)))$). We keep base extension from $\mathbb{Q}$ to $L$ strictly separate from extending coefficients from $\mathbb{Q}$ to $k$: each connected-component projector $\mathrm{pr}_{C_a}$ is a rational Betti endomorphism over $L$ in $\mathcal{C}_L$ and $\mathcal{M}(L)$.
\begin{enumerate}
\item \textnormal{(Algebraic component-character twist):} For any finite-order Dirichlet character $\chi$ of conductor dividing $M$ (viewed as a character of $\mathbb{A}_f^\times / (\mathbb{Q}_{>0}^\times \cdot \nu(K(M)))$), let $\nu_{\mathrm{comp}} : \pi_0(\mathcal{A}_{2,M,L}) \xrightarrow{\sim} \mathbb{A}_f^\times / (\mathbb{Q}_{>0}^\times \cdot \nu(K(M)))$ be the Shimura connected-component similitude map. The $k$-linear combination of rational component projectors
\[
\tau_\chi \;:=\; \sum_{a \in \pi_0(\mathcal{A}_{2,M,L})} \chi(a)\, \mathrm{pr}_{C_a}
\]
  defines an algebraic automorphism in the coefficient-extended categories $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(L) \otimes_{\mathbb{Q}} k$ that intertwines the algebraically normalized Hecke action on $\pi_f^{K(M)} \otimes V(\pi_f)$ with the twisted action on $(\pi_f \otimes (\chi \circ \nu))^{K(M)} \otimes V(\pi_f)$ (for right translation conventions, with $\chi^{-1}$ in the opposite convention).
\item \textnormal{(Dual-isotype algebraic symplectic pairing in both weight parities):} Let $\pi^\vee \cong \pi \otimes (\omega_\pi^{-1} \circ \nu)$ be the contragredient (in unitary labels, compensated by the common norm twist in the algebraic Hecke action). Over $L$, Poincar\'e duality on the rational ambient cohomology $H^3_!(\mathcal{A}_{2,M,L}, \mathcal{V}_{a,b})$ lands in $\mathbb{Q}(-w)$ (as a rational morphism in $\mathcal{C}_L$ and $\mathcal{M}(L)$) and, after coefficient extension to $k$, pairs the $\pi_f$-isotype nondegenerately with the $\pi_f^\vee$-isotype into $k(-w)$. Composing Poincar\'e duality with $\tau_{\omega_\pi^{-1}}$ (or $\tau_{\omega_\pi}$ in the opposite convention) and a $k$-linear Hecke matrix unit $T$ in the coefficient-extended Hecke image algebra yields a nonzero compatible alternating (symplectic) bilinear form
\[
Q_{\pi} : V(\pi_f) \times V(\pi_f) \;\longrightarrow\; k(-w)
\]
  in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$.

\end{enumerate}
\end{proposition}
\begin{proof}
On $\mathcal{A}_{2,M}$, Shimura reciprocity identifies $\pi_0(\mathcal{A}_{2,M,L})$ with the finite id\`ele class quotient $\mathbb{A}_f^\times / (\mathbb{Q}_{>0}^\times \cdot \nu(K(M)))$, on which a Hecke operator $K(M) g K(M)$ acts by the finite id\`ele class of $\nu(g)$. Each connected component $C_a$ is defined over $L$, so its projector $\mathrm{pr}_{C_a}$ is an explicit rational algebraic correspondence over $L$ in $\mathcal{C}_L$ and $\mathcal{M}(L)$. Forming the $k$-linear combination $\tau_\chi = \sum_a \chi(a)\,\mathrm{pr}_{C_a}$ (allowing arbitrary algebraic values $\chi(a) \in k^\times$, such as $i$ for a quartic character modulo $5$, without conflating base field $L$ with coefficient field $k$) gives an automorphism in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(L) \otimes_{\mathbb{Q}} k$ shifting every finite-level Hecke operator by $\chi(\nu(g))$ and acting trivially on $G_L$ (since every $C_a$ is fixed by $G_L$). This proves (1).

For (2), the Poincar\'e pairing $\langle \cdot, \cdot \rangle_{\mathrm{PD}}$ on $H^3_!(\mathcal{A}_{2,M,L}, \mathcal{V}_{a,b})$ (cup product of compactly supported classes with ordinary classes and fiberwise polarization on $\mathcal{V}_{a,b}$) is a nondegenerate rational morphism into $\mathbb{Q}(-w)$ in $\mathcal{C}_L$ and $\mathcal{M}(L)$ pairing the $\pi_f$-isotypic piece nondegenerately with the contragredient $\pi_f^\vee$-isotypic piece. Extending coefficients to $k$, choose a nonzero vector $v_1 \in \pi_f^{K(M)}$ spanning a line in the multiplicity space (so that the $4$-dimensional copy $k v_1 \otimes V(\pi_f)$ is cut out by a rank-$1$ idempotent in the coefficient-extended Hecke image algebra) and a vector $v_2^\vee \in (\pi_f^\vee)^{K(M)}$ such that $\langle v_1 \otimes V(\pi_f),\, v_2^\vee \otimes V(\pi_f^\vee) \rangle_{\mathrm{PD}} \neq 0$. Applying the component-character twist of part (1) transporting the $\pi_f$-isotype to the $\pi_f^\vee$-isotype (matching the norm twist of the algebraic Hecke action) and choosing a $k$-linear Hecke matrix unit $T$ carrying the image of $v_1$ to $v_2^\vee$ (even when $w$ is even and $\pi_f = \pi_f^\vee$ has a nondegenerate skew-symmetric pairing on $\pi_f^{K(M)}$, nondegeneracy forces $\dim \pi_f^{K(M)}$ to be even and at least $2$, so picking a hyperbolic pair works seamlessly) yields a nonzero compatible bilinear form $Q_\pi : V(\pi_f) \times V(\pi_f) \to k(-w)$ in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$. This form is invariant under the connected derived $\ell$-adic monodromy group $G_\ell^\circ(V(\pi_f) \oplus \mathbb{Q}(-1))^{\mathrm{der}}$, which equals $\mathrm{Sp}_4$ by Proposition 3.1 (proved below independently of $Q_\pi$, using only the $\ell$-adic symplectic form of~\cite[Theorem 3.1]{Weis22}). Because the standard $4$-dimensional representation of $\mathrm{Sp}_4$ carries a unique invariant bilinear form up to scalars---namely the alternating symplectic form---$Q_\pi$ is automatically alternating and nondegenerate. Note that at general level $Q_\pi$ is constructed over $L$ and need not descend as a Tate pairing to $\mathbb{Q}$, whereas the full arithmetic representation $\rho_{\pi,\lambda}$ normalizes the unique alternating line by Proposition 3.1, so complex conjugation acts on $Q_\pi$ with multiplier $\nu_{\pi,\lambda}(c) = -1$ and the $\pm 1$ Betti eigenspaces remain complementary Lagrangians even when $w$ is even.
\end{proof}

\subsection{The $F^0$-Orbit Normality Criterion for the Mumford--Tate Conjecture}

To pass from an exact computation of the $\ell$-adic algebraic monodromy group $G_\ell^\circ(U)$ to the Mumford--Tate equality $G_\ell^\circ(U) = \operatorname{MT}(U)_{\mathbb{Q}_\ell}$, one must rule out the possibility that $\operatorname{MT}(U)$ is strictly smaller than $G_\ell^\circ(U)$ due to unexpected rational Hodge tensors. The period-monodromy orbit theorem~\cite[Theorem 7.3]{OAI-M} yields a completely general normality criterion.

\begin{proposition}[{$F^0$-Orbit Normality Criterion}]\label{pro:2-4}
Let $U = \mathbb{Q}(-1) \oplus \bigoplus_{a=1}^m U_a \in \mathcal{C}_L$ be a direct sum of the Tate line $\mathbb{Q}(-1)$ and pure polarizable compatible systems $U_a$ over a number field $L \subset k$, with Betti-to-de Rham comparison $c_U$, rational $2$-adic connected monodromy group $G := \mathbf{G}_2(U) \subset \mathrm{GL}(U_B)$ (defined over $\mathbb{Q}$ by~\cite[Theorem 7.3]{OAI-M}), and Mumford--Tate group $\operatorname{MT}(U) \subset \mathrm{GL}(U_B)$.
\begin{enumerate}
\item For every rational weight-$0$ tensor word $T = \bigotimes_{a} (U_a^{\otimes r_a} \otimes (U_a^\vee)^{\otimes s_a}) \otimes \mathbb{Q}(n)$ in the pure summands, their duals, and $\mathbb{Q}(-1)$, and every rational Hodge class $v \in T_B \cap F^0 T_{\mathrm{dR},\mathbb{C}}$, the entire $G$-orbit $G(\mathbb{C}) \cdot v$ lies in $F^0 T_{\mathrm{dR},\mathbb{C}}$, and the minimal $G$-stable $\mathbb{Q}$-subspace $W \subset T_B$ containing $v$ consists entirely of rational Hodge classes.
\item Consequently, $G$ normalizes $\operatorname{MT}(U)$ inside $\mathrm{GL}(U_B)$: $g \operatorname{MT}(U) g^{-1} = \operatorname{MT}(U)$ for all $g \in G$.
\item Suppose $G$ is reductive with semisimple Lie algebra $\operatorname{Lie}(G^{\mathrm{der}})_k = \bigoplus_{j=1}^R \mathfrak{g}_j$ (allowing central quotients such as $\mathrm{SO}_4 \cong (\mathrm{SL}_2 \times \mathrm{SL}_2)/\mu_2$) and $G / G^{\mathrm{der}} \cong \mathbb{G}_m$ (via the Tate character on $\mathbb{Q}(-1)$). If $\operatorname{MT}(U) \subseteq G$, and the Betti Hodge cocharacter $\mu_{\mathrm{Hdg}} : \mathbb{G}_{m,\mathbb{C}} \to \operatorname{MT}(U)_{\mathbb{C}}$ has nontrivial image in $G / G^{\mathrm{der}}$ and nonzero projection to every simple Lie ideal $\mathfrak{g}_j$ ($1 \le j \le R$), then $\operatorname{MT}(U) = G$.

\end{enumerate}
\end{proposition}
\begin{proof}
(1) Because the direct-sum projectors $\mathrm{pr}_{\mathbb{Q}(-1)}, \mathrm{pr}_1, \dots, \mathrm{pr}_m \in \operatorname{End}(U) = U^\vee \otimes U$ are morphisms in $\mathcal{C}_L$, they are rational Hodge tensors and $G_L$-invariant in $2$-adic \'etale cohomology; hence both $\operatorname{MT}(U)$ and $G = \mathbf{G}_2(U)$ automatically preserve the block decomposition $U_B = \mathbb{Q}(-1)_B \oplus \bigoplus_{a=1}^m U_{a,B}$ and act compatibly on every separate tensor word $T$. Fix a pure weight-$0$ tensor word $T \in \mathcal{C}_L$ with comparison $c_T : T_B \otimes \mathbb{C} \xrightarrow{\sim} T_{\mathrm{dR}} \otimes \mathbb{C}$ induced functorially from $c_U$ (because $\mathbb{Q}(-1)$ is an explicit direct summand of $U$, the Tate factor $t^{\pm 1}$ is an actual matrix entry of $c_U^{\pm 1}$, so $c_T$ is rational in the entries of $c_U^{-1}$). A Betti vector $v \in T_B$ lies in $F^0 T_{\mathrm{dR},\mathbb{C}}$ if and only if $\lambda(c_T(v)) = 0$ for every algebraic de Rham functional $\lambda \in (T_{\mathrm{dR}} / F^0 T_{\mathrm{dR}})^\vee$. Clearing the denominator $(\det c_U^{-1})^N$ gives polynomials $P_{\lambda, v}$ over $L \subset k$ in the entries of $c_U^{-1}$ vanishing at $c_U^{-1}$ whenever $v \in T_B \cap F^0 T_{\mathrm{dR},\mathbb{C}}$. By~\cite[Theorem 7.3]{OAI-M}, $P_{\lambda, v}$ vanishes identically on the left orbit $G(\mathbb{C}) \cdot c_U^{-1}$, whence $c_T(g^{-1} v) \in F^0 T_{\mathrm{dR}} \otimes \mathbb{C}$ for every $g \in G(\mathbb{C})$. Because $G \subset \mathrm{GL}(U_B)$ is defined over $\mathbb{Q}$, the annihilator of the orbit map $g \mapsto g \cdot v$ is the kernel of the $\mathbb{Q}$-linear comodule map $T_B^\vee \to \mathbb{Q}[G]$ sending $e \mapsto (g \mapsto e(gv))$, so the smallest $G$-stable subspace $W \subset T_B$ containing $v$ is defined over $\mathbb{Q}$ and satisfies $W \otimes \mathbb{C} = \operatorname{Span}_{\mathbb{C}}(G(\mathbb{C}) \cdot v) \subseteq F^0 T_{\mathrm{dR},\mathbb{C}}$. Taking complex conjugation in Betti coordinates (which fixes $W$ and sends $F^0$ to $\overline{F^0}$) yields $W \subset F^0 \cap \overline{F^0} = T^{0,0}$ (as $T$ is pure of weight $0$), so $W$ consists entirely of rational Hodge classes.

(2) By definition, $\operatorname{MT}(U)$ is the pointwise stabilizer in $\mathrm{GL}(U_B)$ of all rational Hodge classes in all pure weight-$0$ tensor words $T$. For any $g \in G(k)$, $h \in \operatorname{MT}(U)(k)$, and rational Hodge class $v \in T_B \cap T^{0,0}$, part (1) gives $g^{-1} v \in W \otimes k \subset T^{0,0}$, so $h(g^{-1} v) = g^{-1} v$, whence $(g h g^{-1})(v) = v$. Thus $g \operatorname{MT}(U) g^{-1} = \operatorname{MT}(U)$.

(3) Since $\operatorname{MT}(U) \trianglelefteq G$ is a connected normal algebraic subgroup of $G$, $\operatorname{Lie}(\operatorname{MT}(U)^{\mathrm{der}})_k$ is a Lie ideal of the semisimple Lie algebra $\operatorname{Lie}(G^{\mathrm{der}})_k = \bigoplus_{j=1}^R \mathfrak{g}_j$, hence a direct sum of a subset of the simple ideals $\mathfrak{g}_j$. If any $\mathfrak{g}_{j_0}$ were omitted, $\operatorname{Lie}(\operatorname{MT}(U))_{\mathbb{C}}$ would project trivially to $\mathfrak{g}_{j_0}$, contradicting the nonzero projection of $d\mu_{\mathrm{Hdg}}(1)$ onto $\mathfrak{g}_{j_0}$. Therefore $\operatorname{Lie}(\operatorname{MT}(U)^{\mathrm{der}}) = \operatorname{Lie}(G^{\mathrm{der}})$, so $\operatorname{MT}(U)^{\mathrm{der}} = G^{\mathrm{der}}$. Finally, $\operatorname{MT}(U)$ maps onto a nontrivial connected subgroup of the $1$-dimensional torus $G / G^{\mathrm{der}} \cong \mathbb{G}_m$ (via $\mu_{\mathrm{Hdg}}$), hence surjects onto $G / G^{\mathrm{der}}$, forcing $\operatorname{MT}(U) = G$.
\end{proof}

\section{All-Prime $\mathrm{GSp}_4$ Monodromy, Mumford--Tate Conjecture, and Grothendieck's Period Conjecture}\label{sec:gsp4}

We now prove Theorem 1 in full. The proof splits cleanly into three steps: single-form $\ell$-adic monodromy at every prime $\ell \ge 2$ (\S3.1), multi-form Goursat coupling and local $L$-packet twist descent (\S3.2), and the $\mathrm{Sp}_4$ invariant-theory upper bound plus $F^0$-normality closing both the Mumford--Tate conjecture and Grothendieck's period conjecture (\S3.3).

\subsection{Single-Form $\ell$-Adic Monodromy at Every Prime $\ell \ge 2$}

\begin{proposition}[{All-Prime $\mathrm{GSp}_4$ Monodromy for a Single Genuine Siegel Form}]\label{pro:3-1}
Let $\pi$ be a genuine cohomological cuspidal automorphic representation of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ of weight $(k_1, k_2)$ with $k_1 \ge k_2 \ge 3$ and $w = k_1 + k_2 - 3$. Let $\ell \ge 2$ be any prime and $\lambda \mid \ell$ any place of its coefficient field $E$, with associated $4$-dimensional symplectic representation $\rho := \rho_{\pi, \lambda} : G_{\mathbb{Q}} \to \mathrm{GSp}_4(\overline{\mathbb{Q}}_\ell)$~\cite[Theorem 3.1]{Weis22}. Then $\rho$ is irreducible, and the identity component $H := (\overline{\rho(G_{\mathbb{Q}})}^{\mathrm{Zar}})^\circ$ equals $\mathrm{GSp}_4(\overline{\mathbb{Q}}_\ell)$.

\end{proposition}
\begin{remark}
In particular, for every odd prime $\ell \ge 3$, the proof requires neither~\cite{OAI-FM2} nor~\cite{OAI-M}, relying on the odd regular $2$-dimensional Fontaine--Mazur theorem~\cite[Theorem 1.0.4]{Pan22}---building on~\cite{Kis09,Eme11}---and~\cite[Theorem 1.0.2]{Zha26}, together with~\cite{Wei09,Weis22,GT19}, character algebraicity~\cite{Ser68,Hen82}, strong multiplicity one for $\mathrm{GL}_4$, and Kim--Shahidi $\operatorname{Sym}^3$-functoriality~\cite{KS02}; at $\ell = 2$, it uses~\cite[Theorem 1.1]{OAI-FM2}.
\end{remark}

\begin{proof}
By~\cite[Theorem 3.1]{Weis22}, $\rho$ is continuous, semisimple, valued in $\mathrm{GSp}_4(\overline{\mathbb{Q}}_\ell)$, unramified outside $S \cup \{\ell\}$, de Rham at $\ell$ with strictly distinct Hodge--Tate indices
\[
0 \;<\; k_2 - 2 \;<\; k_1 - 1 \;<\; w = k_1 + k_2 - 3,
\]
pure of weight $w$ at all unramified primes $p \notin S \cup \{\ell\}$ (Weissauer's Ramanujan bound~\cite[Theorem 3.3]{Wei09}), and has odd similitude character $\nu := \operatorname{sim}(\rho)$ satisfying $\nu(c) = -1$ for complex conjugation $c \in G_{\mathbb{Q}}$.

\textbf{Step 1 (No $1$-dimensional summand).} Suppose $\rho \cong \chi \oplus \tau$ contains a $1$-dimensional summand $\chi : G_{\mathbb{Q}} \to \overline{\mathbb{Q}}_\ell^\times$. Then $\chi$ is continuous, unramified outside $S \cup \{\ell\}$, and de Rham at $\ell$ with Hodge--Tate index $h \in \{0, k_2 - 2, k_1 - 1, w\}$. By Serre's algebraicity theorem for $1$-dimensional Hodge--Tate representations (valid at every prime $\ell \ge 2$;~\cite[Ch. III]{Ser68} and~\cite{Hen82}), $\chi$ is locally algebraic, hence $\chi = \psi \cdot \chi_{\mathrm{cyc},\ell}^{-h}$ for a finite-order character $\psi$. Evaluating at $\mathrm{Frob}_p$ ($p \notin S \cup \{\ell\}$) gives $|\chi(\mathrm{Frob}_p)| = p^h$, contradicting purity $|\alpha| = p^{w/2}$ unless $h = w/2$. However, $0 < w/2 < w$, and neither $k_2 - 2 = w/2$ (which gives $k_1 = k_2 - 1$, contradicting $k_1 \ge k_2$) nor $k_1 - 1 = w/2$ (which gives $k_2 = k_1 + 1$) holds. Thus $\rho$ has no $1$-dimensional subrepresentation.

\textbf{Step 2 (No $2 + 2$ split --- the even-Lagrangian obstruction).} Suppose $\rho \cong \sigma_1 \oplus \sigma_2$ with $\sigma_1, \sigma_2$ irreducible $2$-dimensional representations of $G_{\mathbb{Q}}$. Each $\sigma_j$ is continuous, irreducible, unramified outside $S \cup \{\ell\}$, and de Rham at $\ell$ with two distinct Hodge--Tate indices $\{a_j, b_j\} \subset \{0, k_2 - 2, k_1 - 1, w\}$. We claim that both $\sigma_1$ and $\sigma_2$ must be odd ($\det \sigma_j(c) = -1$).

Suppose for contradiction that $\sigma_1$ is even ($\det \sigma_1(c) = +1$). Because $c^2 = 1$, either $\sigma_1(c) = +I_2$ or $\sigma_1(c) = -I_2$. Since $\nu(c) = -1$, the $+1$ and $-1$ eigenspaces $V_+$ and $V_-$ of $\rho(c)$ are complementary $2$-dimensional Lagrangian subspaces for the symplectic form $Q$ (for $x, y \in V_\epsilon$, $Q(x, y) = \nu(c)^{-1} Q(cx, cy) = -Q(x, y) = 0$). Consequently $\sigma_1$ must equal $V_+$ or $V_-$, so $\sigma_1$ is isotropic (Lagrangian) for $Q$. By nondegeneracy of $Q$, the pairing $Q : \sigma_1 \times \sigma_2 \to \overline{\mathbb{Q}}_\ell(\nu)$ is nondegenerate, forcing $\sigma_2 \cong \sigma_1^\vee \otimes \nu$. Now $\det \sigma_1$ is a $1$-dimensional de Rham character of $G_{\mathbb{Q}}$ of Hodge--Tate index $a_1 + b_1$, and by purity of $\rho$ every eigenvalue of $\sigma_1(\mathrm{Frob}_p)$ has modulus $p^{w/2}$, so $|\det \sigma_1(\mathrm{Frob}_p)| = p^w$. Serre's algebraicity theorem again forces $a_1 + b_1 = w$. Therefore the Hodge--Tate indices of $\sigma_2 \cong \sigma_1^\vee \otimes \nu$ are
\[
\{w - a_1,\; w - b_1\} \;=\; \{b_1,\; a_1\} \;=\; \{a_1,\; b_1\},
\]
contradicting the strict distinctness of the four Hodge--Tate indices of $\rho = \sigma_1 \oplus \sigma_2$.

Thus both $\sigma_1$ and $\sigma_2$ are odd, irreducible, finitely ramified, and de Rham at $\ell$ with distinct Hodge--Tate weights. By Pan's combined odd regular Fontaine--Mazur theorem~\cite[Theorem 1.0.4]{Pan22} (combining Pan's residually reducible case~\cite[Theorem 1.0.2]{Pan22} with the residually irreducible cases of Kisin~\cite{Kis09} and Emerton~\cite{Eme11} for all $\ell \ge 5$ and all non-exceptional $\ell = 3$ cases) together with Zhang's completion of $\ell = 3$~\cite[Theorem 1.0.2]{Zha26} for every odd prime $\ell \ge 3$, and by~\cite[Theorem 1.1]{OAI-FM2} for $\ell = 2$, both $\sigma_1$ and $\sigma_2$ arise (up to Tate twist) from classical cuspidal eigenforms $f_1, f_2$ on $\mathrm{GL}_2/\mathbb{Q}$. Normalizing both associated $\mathrm{GL}_2$ automorphic representations $\pi_{f_1}, \pi_{f_2}$ to weight $0$ via purity, the isobaric sum $\pi_{f_1} \boxplus \pi_{f_2}$ matches the normalized $\mathrm{GL}_4$ spin transfer $\Pi = \mathrm{Lift}(\pi)$~\cite{Wei09,GT19} at almost all primes $p$; by strong multiplicity one for $\mathrm{GL}_4$, $\Pi \cong \pi_{f_1} \boxplus \pi_{f_2}$ is non-cuspidal, so $\pi$ is endoscopic (a Yoshida lift), contradicting that $\pi$ is genuine. Hence $\rho$ is irreducible at every prime $\ell \ge 2$.

\textbf{Step 3 (Lie-irreducibility via Clifford theory and $C_{S_4}((12)(34)) \cong D_8$).} Suppose $\rho|_{G_K}$ becomes reducible over some finite Galois extension $K/\mathbb{Q}$. Pass to a finite Galois extension splitting $\rho$ into $G_K$-irreducibles. Because $\rho$ is irreducible over $G_{\mathbb{Q}}$, Clifford theory decomposes $\rho|_{G_K} \cong (\bigoplus_{j=1}^t \tau_j)^{\oplus e}$ as a transitive $\mathrm{Gal}(K/\mathbb{Q})$-orbit of pairwise non-isomorphic irreducibles $\tau_j$. Since $\rho|_{G_{\mathbb{Q}_\ell}}$ has four strictly distinct Hodge--Tate indices and $\dim \mathrm{HT}(\tau_j) = \dim \tau_j$, we must have $e = 1$, so either:
\begin{itemize}
\item \emph{$t = 2$, $\dim \tau_1 = \dim \tau_2 = 2$:} The stabilizer $G_L := \operatorname{Stab}_{G_{\mathbb{Q}}}(\tau_1)$ has index $2$ in $G_{\mathbb{Q}}$, corresponding to a quadratic field $L/\mathbb{Q}$ with quadratic character $\eta_L$. Inducing the action of $G_L$ on the $\tau_1$-isotypic space gives $\rho \cong \operatorname{Ind}_{G_L}^{G_{\mathbb{Q}}} \tau_1 \cong \rho \otimes \eta_L$, so at almost all primes $p$ the $\mathrm{GL}_4$ spin transfer $\Pi = \mathrm{Lift}(\pi)$ satisfies $\Pi_p \cong \Pi_p \otimes \eta_{L,p}$; by strong multiplicity one for $\mathrm{GL}_4$, $\Pi \cong \Pi \otimes \eta_L$, contradicting that $\pi$ is genuine.
\item \emph{$t = 4$, $\rho|_{G_K} = \chi_1 \oplus \chi_2 \oplus \chi_3 \oplus \chi_4$ (four distinct characters):} Because $\rho \cong \rho^\vee \otimes \nu$ preserves $Q$, the map $\iota : \chi_i \mapsto \chi_i^{-1} \nu|_{G_K}$ permutes $\{\chi_1, \chi_2, \chi_3, \chi_4\}$. Moreover, $\iota$ has no fixed points: if $\chi_i = \chi_i^{-1} \nu|_{G_K}$ then $2 \mathrm{HT}(\chi_i) = w$, contradicting $w/2 \notin \{0, k_2 - 2, k_1 - 1, w\}$ from Step 1. Thus $\iota$ is a product of two disjoint transpositions (say $(12)(34)$) in $S_4$, and since $Q$ is $G_{\mathbb{Q}}$-equivariant up to $\nu$, the transitive permutation image $\Gamma \le S_4$ of $G_{\mathbb{Q}}$ on $\{\chi_1, \chi_2, \chi_3, \chi_4\}$ commutes with $\iota$. The centralizer $C_{S_4}((12)(34))$ is the dihedral group $D_8$ of order $8$ (ruling out $A_4$ and $S_4$), which preserves the $2$-block partition $\{\{1, 2\}, \{3, 4\}\}$. Hence the stabilizer $G_L \le G_{\mathbb{Q}}$ of the $2$-dimensional isotypic block $\chi_1 \oplus \chi_2$ has index $2$, giving a quadratic field $L/\mathbb{Q}$ with $\rho \cong \operatorname{Ind}_{G_L}^{G_{\mathbb{Q}}}(\tau) \cong \rho \otimes \eta_L$ and $\Pi \cong \Pi \otimes \eta_L$, again contradicting that $\pi$ is genuine.

\end{itemize}
Therefore $\rho|_{G_K}$ is irreducible for every finite extension $K/\mathbb{Q}$; i.e. $H = (\overline{\rho(G_{\mathbb{Q}})}^{\mathrm{Zar}})^\circ$ acts irreducibly on $\overline{\mathbb{Q}}_\ell^4$.

\textbf{Step 4 (Classification of irreducible connected reductive subgroups of $\mathrm{GSp}_4$ and $\operatorname{Sym}^3$ exclusion).} Since $H \subseteq \mathrm{GSp}_4$ is connected and acts irreducibly on $\overline{\mathbb{Q}}_\ell^4$, $H$ is reductive, and its center $Z(H)^\circ$ acts by scalars, so $Z(H)^\circ \subseteq \mathbb{G}_m \cdot I_4$. Since $\nu(H) = \mathbb{G}_m$ (as $\nu = \omega_\pi \chi_{\mathrm{cyc},\ell}^{-w}$ has infinite order with $w \ge 3$), we have $Z(H)^\circ = \mathbb{G}_m \cdot I_4$ and $H = \mathbb{G}_m \cdot H^{\mathrm{der}}$ where $H^{\mathrm{der}} \subseteq \mathrm{Sp}_4$ is connected semisimple and irreducible on $\overline{\mathbb{Q}}_\ell^4$. Every $4$-dimensional irreducible representation of a connected semisimple group is either:
\begin{itemize}
\item $\mathrm{SL}_4$ (not contained in $\mathrm{Sp}_4$),
\item $\mathrm{SL}_2 \times \mathrm{SL}_2$ acting on $\mathrm{Std}_2 \boxtimes \mathrm{Std}_2$ (which preserves the symmetric form $\det_1 \otimes \det_2$, not a symplectic form, since $\bigwedge^2(\mathrm{Std}_2 \boxtimes \mathrm{Std}_2) = \operatorname{Sym}^2 \boxtimes \mathbf{1} \oplus \mathbf{1} \boxtimes \operatorname{Sym}^2$ has no trivial summand),
\item $\mathrm{Sp}_4$ (in which case $H = \mathrm{GSp}_4$, completing the proof), or
\item $\operatorname{Sym}^3(\mathrm{SL}_2) \subset \mathrm{Sp}_4$.

\end{itemize}
It remains only to rule out $H^{\mathrm{der}} = \operatorname{Sym}^3(\mathrm{SL}_2)$. In that case $H = \mathbb{G}_m \cdot \operatorname{Sym}^3(\mathrm{SL}_2) \subset \mathrm{GSp}_4$ is self-normalizing in $\mathrm{GSp}_4$: any $g \in N_{\mathrm{GSp}_4}(H)$ acts on $H^{\mathrm{der}} \cong \mathrm{SL}_2$ by an automorphism, and since $\operatorname{Out}(\mathrm{SL}_2) = 1$, after multiplying $g$ by an element of $H^{\mathrm{der}}$ it centralizes $H^{\mathrm{der}}$; by Schur's lemma on the irreducible representation $\operatorname{Sym}^3(\mathrm{Std}_2)$, $g \in \mathbb{G}_m \cdot I_4 \subset H$. Hence the entire Zariski closure $\overline{\rho(G_{\mathbb{Q}})}^{\mathrm{Zar}}$ equals $H$. Now consider the morphism of algebraic groups over $\overline{\mathbb{Q}}_\ell$,
\[
\Phi : \mathrm{GL}_2 \;\longrightarrow\; H = \mathbb{G}_m \cdot \operatorname{Sym}^3(\mathrm{SL}_2) \subset \mathrm{GSp}_4, \qquad \Phi(A) \;:=\; \operatorname{Sym}^3(A) \otimes (\det A)^{-1}.
\]
Its kernel is $\{A \in \mathrm{GL}_2 : \operatorname{Sym}^3(A) = (\det A) I_4\}$: if $A$ has eigenvalues $\alpha, \beta$, then $\alpha^3 = \alpha^2\beta = \alpha\beta^2 = \beta^3 = \alpha\beta$, forcing $\alpha = \beta = 1$, and checking unipotent elements $A = \begin{pmatrix} 1 & u \\ 0 & 1 \end{pmatrix}$ gives $u = 0$. Since both $\mathrm{GL}_2$ and $H$ are connected reductive of dimension $4$ in characteristic $0$, $\Phi : \mathrm{GL}_2 \xrightarrow{\sim} H$ is an isomorphism of algebraic groups, with $\operatorname{sim}(\Phi(A)) = \det(A)$. Define
\[
\sigma \;:=\; \Phi^{-1} \circ \rho : G_{\mathbb{Q}} \;\longrightarrow\; \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell).
\]
Then $\sigma$ is continuous, irreducible (since $\rho = \Phi \circ \sigma$ is irreducible), unramified outside $S \cup \{\ell\}$, odd ($\det \sigma(c) = \operatorname{sim}(\rho(c)) = \nu(c) = -1$), and de Rham at $\ell$ (because $\sigma$ lies in the Tannakian category generated by $\rho$, as $\Phi$ is an algebraic isomorphism) with distinct Hodge--Tate weights $\{a, b\}$ satisfying $\{2a - b, a, b, 2b - a\} = \{0, k_2 - 2, k_1 - 1, w\}$ (note that this already forces $k_1 = 2k_2 - 3$, immediately impossible for all scalar weights $\kappa \ge 4$). Applying the full odd regular Fontaine--Mazur theorem~\cite[Theorem 1.0.4]{Pan22} (incorporating~\cite{Kis09,Eme11}) and~\cite[Theorem 1.0.2]{Zha26} (for $\ell \ge 3$) or~\cite[Theorem 1.1]{OAI-FM2} (for $\ell = 2$) shows that $\sigma$ arises from a classical cuspidal eigenform $g$ up to twist, whence $\Pi = \mathrm{Lift}(\pi)$ is a twisted Kim--Shahidi $\operatorname{Sym}^3$-lift~\cite{KS02} of $g$, contradicting that $\pi$ is genuine. Thus $H = \mathrm{GSp}_4$.
\end{proof}

\subsection{Multi-Form Goursat Coupling and $L$-Packet Label Twist Descent}

\begin{proposition}[{Multi-Form $\ell$-Adic Monodromy and Goursat Independence}]\label{pro:3-2}
Let $\pi_1, \dots, \pi_s$ be genuine cohomological cuspidal automorphic representations of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ with coefficient fields $E_i$, let $M := \bigoplus_{i=1}^s M_{\mathbb{Q}}(\pi_{i,f})$, and let $R := R_{\mathrm{Siegel}}$ be the number of twist-equivalence classes among the $\mathrm{GL}_4$ spin transfers $\{\mathrm{Lift}(\pi_i^\sigma)\}$. Then for every prime $\ell \ge 2$, the connected $\ell$-adic algebraic monodromy group of $U := \mathbb{Q}(-1) \oplus M$ satisfies:
\[
G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} \;\cong\; \Bigl\{(s, g_1, \dots, g_R) \in \mathbb{G}_m \times \prod_{j=1}^R \mathrm{GSp}_4 \;:\; \nu(g_j) = s^{w_j}\Bigr\},
\]
of exact dimension $1 + 10 R$ (with derived group $\prod_{j=1}^R \mathrm{Sp}_4$ and $1$-dimensional Tate center), and $G_\ell^\circ(M)_{\overline{\mathbb{Q}}_\ell}$ is its quotient by the finite central kernel $\{(s, 1, \dots, 1) : s^{w_j} = 1\;\forall j\} \cong \mu_{\gcd(w_j)}$, likewise of exact dimension $1 + 10 R$ with derived group $\prod_{j=1}^R \mathrm{Sp}_4$.

\end{proposition}
\begin{proof}
Pass to a finite Galois extension $K/\mathbb{Q}$ over which the Zariski closure of the image of $G_K$ in $\mathbb{G}_m \times \prod_{i,\sigma} \mathrm{GSp}_4(\overline{\mathbb{Q}}_\ell)$ is connected (namely $G_\ell^\circ(U)$), all finite-order central characters $\omega_{\pi_i^\sigma}$ become trivial on $G_K$, and any two conjugates $\pi_i^\sigma, \pi_{i'}^{\sigma'}$ with twist-equivalent spin transfers have isomorphic $G_K$-representations $\rho_{i,\sigma}|_{G_K} \cong \rho_{i',\sigma'}|_{G_K}$ (equal weights follow from comparing the archimedean parameters of the transfer up to finite twist, equivalently comparing Hodge--Tate spans with minimum index $0$).

Pick one representative $\rho_1, \dots, \rho_R$ from each twist-equivalence class of spin transfers. By Proposition 3.1, each projection $H_j := \mathrm{pr}_j(G_\ell^\circ(U))$ equals $\mathrm{GSp}_4$ with simple derived group $H_j^{\mathrm{der}} = \mathrm{Sp}_4$. By Goursat's lemma for connected semisimple groups (Ribet~\cite[\S5]{Rib76}), $(G_\ell^\circ(U))^{\mathrm{der}} \subseteq \prod_{j=1}^R \mathrm{Sp}_4$ equals the full product $\prod_{j=1}^R \mathrm{Sp}_4$ unless two distinct factors $j_1 \neq j_2$ have a surjective algebraic group isomorphism $\alpha : \mathrm{Sp}_4 \xrightarrow{\sim} \mathrm{Sp}_4$ whose graph is the projection of $(G_\ell^\circ(U))^{\mathrm{der}}$ to factors $(j_1, j_2)$. Since every automorphism of $\mathrm{Sp}_4$ is inner ($\operatorname{Out}(\mathrm{Sp}_4) = 1$), $\alpha$ is conjugation by some $C \in \mathrm{Sp}_4(\overline{\mathbb{Q}}_\ell)$. Because $G_\ell^\circ(U)$ is connected reductive and its connected center $Z(G_\ell^\circ(U))^\circ$ acts by scalars on each irreducible factor $\rho_{j_1}, \rho_{j_2}$ (Proposition~3.1), $Z(G_\ell^\circ(U))^\circ$ maps trivially into $\mathrm{PGSp}_4 \times \mathrm{PGSp}_4$; hence the projection of $G_\ell^\circ(U)$ to $\mathrm{PGSp}_4 \times \mathrm{PGSp}_4$ equals the image of $(G_\ell^\circ(U))^{\mathrm{der}}$ (the graph of conjugation by $C$), so $\rho_{j_1}|_{G_K}$ and $\rho_{j_2}|_{G_K}$ agree projectively into $\mathrm{PGSp}_4$ on $G_K$. By Schur's lemma (as $\rho_{j_1}|_{G_K}$ is irreducible), there exists a continuous character $\psi : G_K \to \overline{\mathbb{Q}}_\ell^\times$ such that $\rho_{j_2}|_{G_K} \cong \rho_{j_1}|_{G_K} \otimes \psi$. Comparing Hodge--Tate indices $\{0, k_{2,j} - 2, k_{1,j} - 1, w_j\}$ forces $\mathrm{HT}(\psi) = 0$ (as both have minimum index $0$) and hence equal weights $w_{j_1} = w_{j_2}$; comparing the similitude characters on $G_K$ (where $\nu_{j_1}|_{G_K} = \chi_{\mathrm{cyc},\ell}^{-w_{j_1}}|_{G_K} = \nu_{j_2}|_{G_K}$) then yields $\psi^2 = 1$ on $G_K$, so $\psi$ has finite order (at most~$2$); enlarging $K$ (shrinking $G_K$) makes $\rho_{j_1}|_{G_K} \cong \rho_{j_2}|_{G_K}$. Now let $V_{\mathrm{hom}} := \operatorname{Hom}_{G_K}(\rho_{j_1}, \rho_{j_2})$; by irreducibility of $\rho_{j_1}|_{G_K}$, $\dim V_{\mathrm{hom}} = 1$, and $G_{\mathbb{Q}}$ acts on $V_{\mathrm{hom}}$ through a finite-order character $\chi : G_{\mathbb{Q}} \to \overline{\mathbb{Q}}_\ell^\times$ (factoring through $\mathrm{Gal}(K/\mathbb{Q})$), giving $\rho_{j_2} \cong \rho_{j_1} \otimes \chi$ globally on $G_{\mathbb{Q}}$. Comparing the full unramified Frobenius characteristic polynomials (equivalently Satake parameters) at almost all primes $p$ and applying strong multiplicity one on $\mathrm{GL}_4$ yields $\mathrm{Lift}(\pi_{j_2}) \cong \mathrm{Lift}(\pi_{j_1}) \otimes \chi$, contradicting that $j_1, j_2$ lie in distinct twist-equivalence classes.

Therefore $(G_\ell^\circ(U))^{\mathrm{der}} = \prod_{j=1}^R \mathrm{Sp}_4$. On $G_K$, all central characters are trivial, so $\nu_j|_{G_K} = \chi_{\mathrm{cyc},\ell}^{-w_j}|_{G_K}$ are exact powers of the single infinite-order Tate character $s = \chi_{\mathrm{cyc},\ell}^{-1}|_{G_K}$. Thus $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell}$ equals the displayed group of exact dimension $1 + 10 R$, and projecting away $s$ onto $M$ has finite central kernel $\mu_{\gcd(w_j)}$.
\end{proof}

\begin{proposition}[{Local $L$-Packet Twist Descent and Algebraic Comparison Correspondences}]\label{pro:3-3}
Let $\pi$ and $\pi'$ be genuine cohomological cuspidal automorphic representations of $\mathrm{GSp}_4(\mathbb{A}_{\mathbb{Q}})$ of the same weight $(k_1, k_2)$ whose $\mathrm{GL}_4$ spin transfers satisfy $\mathrm{Lift}(\pi') \cong \mathrm{Lift}(\pi) \otimes \chi$ for a finite-order Hecke character $\chi$. Suppose that at every finite prime $p$, $\pi_p$ and $\pi'_p$ have the same genericity status (both generic or both non-generic---automatic whenever $\pi' = \pi^\sigma$ is an $\operatorname{Aut}(\mathbb{C})$-conjugate of $\pi$, or whenever both $\pi_f, \pi'_f$ are everywhere generic or unramified). Then:
\begin{enumerate}
\item At every finite prime $p$, $\pi'_p \cong \pi_p \otimes (\chi_p \circ \nu)$ as irreducible representations of $\mathrm{GSp}_4(\mathbb{Q}_p)$, so $\pi'_f \cong \pi_f \otimes (\chi_f \circ \nu)$.
\item On a fine neat Siegel tower $\mathcal{A}_{2,M}$ over a finite abelian base field $L/\mathbb{Q}$ inside $k$ over which all geometric connected components of $\mathcal{A}_{2,M}$ are defined ($M$ divisible by $\operatorname{cond}(\chi)$ and the levels of $\pi, \pi'$), composing the $k$-linear component-character automorphism $\tau_\chi$ (Proposition 2.3(1)) with a $k$-linear matrix unit $T$ in the coefficient-extended Hecke image algebra yields a compatible isomorphism $V(\pi_f) \xrightarrow{\sim} V(\pi'_f)$ in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$.

\end{enumerate}
\end{proposition}
\begin{proof}
First verify the parenthetical remark for Galois conjugates $\pi' = \pi^\sigma$ ($\sigma \in \operatorname{Aut}(\mathbb{C})$): if $\pi_p$ admits a nonzero Whittaker functional with respect to a nondegenerate additive character $\psi_p$, then $\sigma$-conjugation produces a nonzero Whittaker functional on $\pi_p^\sigma$ with respect to $\sigma \circ \psi_p$, which is conjugate to $\psi_p$ under the diagonal torus of $\mathrm{GSp}_4(\mathbb{Q}_p)$; hence $\pi_p$ is generic if and only if $\pi_p^\sigma$ is generic.

Now fix any finite prime $p$, and choose an auxiliary prime $\ell \neq p$ with a place $\lambda \mid \ell$. Since $\mathrm{Lift}(\pi') \cong \mathrm{Lift}(\pi) \otimes \chi$, comparing Frobenius traces at almost all primes gives $\rho_{\pi', \lambda} \cong \rho_{\pi, \lambda} \otimes \chi_\lambda$. By Weiss~\cite[Theorem 3.1(vii)]{Weis22}, local-global compatibility up to Frobenius semisimplification at $p \neq \ell$ implies that the $\mathrm{GL}_4$-valued Weil--Deligne parameters $\varphi_1 := \mathrm{rec}_p(\pi_p) \otimes \chi_p$ and $\varphi_2 := \mathrm{rec}_p(\pi'_p)$ are conjugate in $\mathrm{GL}_4(\mathbb{C})$: there exists $h \in \mathrm{GL}_4(\mathbb{C})$ with $\varphi_2 = h \varphi_1 h^{-1}$ (conjugating both the $W_{\mathbb{Q}_p}$-action and the monodromy operator $N$).

We lift this $\mathrm{GL}_4(\mathbb{C})$-conjugacy directly to $\mathrm{Sp}_4(\mathbb{C})$-conjugacy. By Gan--Takeda~\cite[Main Theorem (iii)--(iv)]{GT11}, $\varphi_1 = \mathrm{rec}_p(\pi_p \otimes (\chi_p \circ \nu))$ has similitude character $\omega_{\pi_p} \chi_p^2$. Comparing the global similitude characters of $\rho_{\pi', \lambda} \cong \rho_{\pi, \lambda} \otimes \chi_\lambda$ on $G_{\mathbb{Q}}$ (using connected symplectic density from Proposition 3.1 for uniqueness of the multiplier and Chebotarev density) forces $\omega_{\pi'} = \omega_\pi \chi^2$ globally, hence $\operatorname{sim}(\varphi_2) = \omega_{\pi'_p} = \omega_{\pi_p} \chi_p^2 = \operatorname{sim}(\varphi_1)$ locally at $p$. Let $J \in \mathrm{GL}_4(\mathbb{C})$ ($J^\top = -J$) be the standard symplectic matrix preserved up to similitude by both $\varphi_1$ and $\varphi_2$, and set $J' := h^\top J h$ and $M := J^{-1} J' \in \mathrm{GL}_4(\mathbb{C})$. Because $\varphi_1$ preserves both $J$ and $J'$ with the same multiplier $\operatorname{sim}(\varphi_1)$ (and $N_1^\top J + J N_1 = 0 = N_1^\top J' + J' N_1$), $M$ commutes with $\varphi_1$ (both $W_{\mathbb{Q}_p}$ and $N_1$) and satisfies $M^\top J = J M$. Choosing a polynomial $P \in \mathbb{C}[T]$ interpolating a holomorphic branch of $\sqrt{z}$ to order $\ge 4$ at every nonzero eigenvalue of $M$, the matrix $a := P(M) \in \mathrm{GL}_4(\mathbb{C})$ commutes with $\varphi_1$ and satisfies $a^2 = M$ and $a^\top J = J a$, whence $a^\top J a = J M = J' = h^\top J h$. Putting $u := h a^{-1}$ gives $u^\top J u = J$ (so $u \in \mathrm{Sp}_4(\mathbb{C}) \subset \mathrm{GSp}_4(\mathbb{C})$) and $u \varphi_1 u^{-1} = h a^{-1} \varphi_1 a h^{-1} = h \varphi_1 h^{-1} = \varphi_2$. Thus $\pi'_p$ and $\pi_p \otimes (\chi_p \circ \nu)$ share the same $\mathrm{GSp}_4(\mathbb{C})$ $L$-parameter $\varphi$ and lie in the same local $L$-packet $L_\varphi$. By Gan--Takeda~\cite[Main Theorem (ii) and (vii)]{GT11} (and Gee--Ta\"{\i}bi~\cite{GT19} for the compatibility of local $L$-packets with Arthur's global classification), the component group $A_\varphi$ is either trivial or $\mathbb{Z}/2\mathbb{Z}$, non-tempered packets are singletons, and when $A_\varphi = \mathbb{Z}/2\mathbb{Z}$ the $2$-member packet contains exactly one generic and exactly one non-generic representation. Since $\pi_p \otimes (\chi_p \circ \nu)$ is generic if and only if $\pi_p$ is generic, the matching-genericity hypothesis forces $\pi'_p \cong \pi_p \otimes (\chi_p \circ \nu)$ at every finite prime $p$. Part (2) then follows immediately from Proposition 2.3(1) and Burnside's theorem on the irreducible Hecke module $(\pi'_f)^{K(M)}$.
\end{proof}

\subsection{Completion of the Proof of Theorem 1}

\begin{proof}[Proof of Theorem 1]
Part (1) is Proposition 3.2 (observing that Proposition 3.1 requires neither~\cite{OAI-FM2} nor~\cite{OAI-M} at any odd prime $\ell \ge 3$, and uses~\cite[Theorem 1.1]{OAI-FM2} at $\ell = 2$).

For part (2), let $M = \bigoplus_{i=1}^s M_{\mathbb{Q}}(\pi_{i,f}) \in \mathcal{C}_{\mathbb{Q}}$, and choose one representative block $V_1, \dots, V_R$ ($R = R_{\mathrm{Siegel}}$) among the $k$-factors $\{V(\pi_i^\sigma)\}$, one per twist-equivalence class of spin transfers. Consider the underlying rational compatible direct sum $U := \mathbb{Q}(-1) \oplus M \in \mathcal{C}_L$ over a finite abelian base field $L / \mathbb{Q}$ inside $k$ over which all geometric connected components of $\mathcal{A}_{2,M}$ are defined (for a common neat level $M$ divisible by all levels and all central and twist conductors).

\textbf{Step A (Algebraic upper bound on $\operatorname{MT}(U)$, $G_{\mathrm{mot},k}(U)$, $G_\ell^\circ(U)$, and the period torsor).} Extending coefficients from $\mathbb{Q}$ to $k$, $U \otimes_{\mathbb{Q}} k$ decomposes as $k(-1) \oplus \bigoplus_{i, \sigma} V(\pi_i^\sigma)$. By Proposition 2.3(2), every block $V_j$ carries a nonzero compatible alternating symplectic pairing $Q_j : V_j \times V_j \to k(-w_j)$ in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$, so on the connected groups $\operatorname{MT}(U)_k$ and $G_{\mathrm{mot},k}(U)^\circ \times_{\mathbb{Q}} k$ the form $Q_j$ is preserved up to the exact similitude character $s^{w_j}$ of $k(-1)^{\otimes w_j}$. Moreover, for every conjugate block $V(\pi_i^\sigma)$ lying in the twist class of $V_j$, the matching packet-label hypothesis and Proposition 3.3(2) supply a compatible isomorphism $V_j \xrightarrow{\sim} V(\pi_i^\sigma)$ in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$. Consequently:
\begin{enumerate}
\item Inside $\mathrm{GL}(U_B)_k$, both $\operatorname{MT}(U)_k$ and $G_{\mathrm{mot},k}(U)^\circ \times_{\mathbb{Q}} k$ preserve each factor $V(\pi_i^\sigma)$ (via the compatible Hecke projectors), intertwine every $V(\pi_i^\sigma)$ with its representative $V_j$ (via Proposition 3.3(2)), and preserve each symplectic form $Q_j$ up to similitude $s^{w_j}$ (via Proposition 2.3(2)). Because cup products, finite \'etale push-pull correspondences, boundary-pair images, and locally constant component-character projectors are explicit morphisms in both $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and Nori's category $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$~\cite{HMS17}, we obtain
\[
\operatorname{MT}(U)_k \;\subseteq\; G_{\mathrm{mot},k}(U)^\circ \times_{\mathbb{Q}} k \;\subseteq\; H_{\mathrm{exp}} \;:=\; \Bigl\{(s, g_1, \dots, g_R) \in \mathbb{G}_m \times \prod_{j=1}^R \mathrm{GSp}(V_j, Q_j) \;:\; \nu(g_j) = s^{w_j}\Bigr\}.
\]
  Furthermore, every defining correspondence of $H_{\mathrm{exp}}$ (Hecke and $\sigma$-projectors, $Q_j$, and the Proposition 3.3(2) isomorphisms) is $G_L$-equivariant in every $\ell$-adic \'etale realization. Fixing any embedding $k \hookrightarrow \overline{\mathbb{Q}}_\ell$ and comparing inside the common ambient group $\mathrm{GL}(U_B)_{\overline{\mathbb{Q}}_\ell}$ (via the Betti-to-\'etale comparison $U_B \otimes_{\mathbb{Q}} \mathbb{Q}_\ell \cong U_\ell$) therefore yields $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} \subseteq (H_{\mathrm{exp}})_{\overline{\mathbb{Q}}_\ell}$ for every prime $\ell \ge 2$. Since $\dim G_\ell^\circ(U) = 1 + 10 R = \dim H_{\mathrm{exp}}$ by Proposition 3.2 and $H_{\mathrm{exp}}$ is connected, we obtain exact equality of subgroups
\[
G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} \;=\; (H_{\mathrm{exp}})_{\overline{\mathbb{Q}}_\ell} \qquad (\forall\, \ell \ge 2).
\]
  In particular, $H_{\mathrm{exp}}$ descends to the connected reductive rational dyadic group $\mathbf{G}_2(U) \subset \mathrm{GL}(U_B)$ over $\mathbb{Q}$ (satisfying $\mathbf{G}_2(U)_k = H_{\mathrm{exp}}$ and $\mathbf{G}_2(U)_{\mathbb{Q}_\ell} = G_\ell^\circ(U)$ for every $\ell \ge 2$), with $\operatorname{MT}(U) \subseteq \mathbf{G}_2(U)$ as $\mathbb{Q}$-subgroups of $\mathrm{GL}(U_B)$.
\item Simultaneously, by the Nori period-torsor upper bound (equivalently, the First Fundamental Theorem of invariant theory for $\mathrm{Sp}_4$), the inverse comparison point $c_U^{-1}$ lies in a $k$-rational torsor under $G_{\mathrm{mot},k}(U)$ of dimension at most $\dim H_{\mathrm{exp}} = 1 + 10 R$. Therefore
\[
\operatorname{trdeg}_k k(P_U) \;\le\; \dim G_{\mathrm{mot},k}(U) \;\le\; \dim H_{\mathrm{exp}} \;=\; 1 + 10 R.
\]

\end{enumerate}
\textbf{Step B ($F^0$-normality equality $\operatorname{MT}(U) = \mathbf{G}_2(U)$ and exact transcendence degree).} By Step A, we have $\operatorname{MT}(U) \subseteq \mathbf{G}_2(U)$ inside $\mathrm{GL}(U_B)$ with $\mathbf{G}_2(U)_k = H_{\mathrm{exp}}$ reductive, $\operatorname{Lie}(\mathbf{G}_2(U)_k^{\mathrm{der}}) = \bigoplus_{j=1}^R \mathfrak{sp}_4$, and $\mathbf{G}_2(U)_k /\allowbreak \mathbf{G}_2(U)_k^{\mathrm{der}} \cong \mathbb{G}_m$ (via $s$). On each simple factor $\mathfrak{sp}_4$, the Betti Hodge cocharacter $\mu_{\mathrm{Hdg}}$ acts on $V_j$ with four distinct Hodge filtration indices $\{0, k_{2,j} - 2, k_{1,j} - 1, w_j\}$, so its derivative projects nontrivially to $\mathfrak{sp}_4$, and its image in $\mathbf{G}_2(U)_k / \mathbf{G}_2(U)_k^{\mathrm{der}}$ has weight $1 \neq 0$. By Proposition 2.4(3), $\operatorname{MT}(U) = \mathbf{G}_2(U)$. Projecting from $U = \mathbb{Q}(-1) \oplus M$ to $M$ has finite central kernel $\mu_{\gcd(w_j)}$ on $\operatorname{MT}$, $\mathbf{G}_2$, $G_{\mathrm{mot},k}$, and $G_\ell^\circ$ (and $t^{w_1} \in k(P_M)$, so $t \in k(P_M)^{\mathrm{alg}}$). Descending the subgroup equality $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} =\allowbreak \operatorname{MT}(U)_{\overline{\mathbb{Q}}_\ell}$ to $\mathbb{Q}_\ell$ and projecting onto $M$ yields
\[
G_\ell^\circ(M) \;=\; \operatorname{MT}(M)_{\mathbb{Q}_\ell} \qquad \text{for every prime } \ell \ge 2.
\]
Finally,~\cite[Theorem 7.3]{OAI-M} yields $\operatorname{trdeg}_k k(P_U) \ge \dim G_2^\circ(U) = 1 + 10 R$, matching the upper bound of Step A and forcing $G_{\mathrm{mot},k}(U)^\circ = \mathbf{G}_2(U) = \operatorname{MT}(U)$ and $\operatorname{trdeg}_k k(P_M) = \operatorname{trdeg}_k k(P_U) = \dim G_{\mathrm{mot},k}(M) = \dim \operatorname{MT}(M) = 1 + 10 R$. For a single genuine $\pi$ with possibly non-normal coefficient field $E$, extend an embedding $\sigma : E \hookrightarrow k$ to an automorphism of $k$; if $\pi_f^\sigma \cong \pi_f \otimes (\chi \circ \nu)$ (in cohomological Hecke normalization), comparing central characters yields $\omega_\pi^\sigma = \omega_\pi \chi^2 = \omega_\pi^a$ for an odd representative $a$ modulo $\operatorname{ord}(\omega_\pi)$. Hence $\chi / \omega_\pi^{(a-1)/2}$ is quadratic or trivial (valued in $\{\pm 1\}$), so $\chi$ takes values in $\mathbb{Q}(\omega_\pi) \subset E$, forcing $\sigma(E) = E$ and $\sigma \in \operatorname{Aut}(E)$. Consequently, the inner twists form a finite subgroup $\Gamma_\pi \le \operatorname{Aut}(E)$ acting freely on $\operatorname{Hom}(E, k)$, giving $R = [E : \mathbb{Q}] / |\Gamma_\pi| = [E_\pi : \mathbb{Q}]$ where $E_\pi := E^{\Gamma_\pi}$. For Kurokawa's full-level rational eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ (verified genuine in \S5.2 via~\cite{Sko} and~\cite[\S4.3.4]{Pet}), $E = \mathbb{Q}$ and $R = 1$, giving exact transcendence degree $11$.
\end{proof}

\section{The Petersson Pairing and the Critical Values of the Standard $L$-Function}\label{sec:petersson}

We now specialize the spin period calculation to genuine full-level scalar even-weight eigenforms $F \in S_\kappa(\Gamma)$ on $\Gamma = \mathrm{Sp}_4(\mathbb{Z})$ ($\kappa = k_1 = k_2 \ge 4$ even, $w = 2\kappa - 3$) with a real algebraic Fourier normalization, keeping the notation of \S1.2 ($k = \overline{\mathbb{Q}}$, $t = 2\pi i$, $\sim$, $I$, $N$, $P$, $X$, and $q$). Such a real algebraic normalization always exists: on the rational Fourier structure the full-level Hecke operators commute and are self-adjoint for the Petersson inner product, so their eigenvalues and all conjugates are real, and since the genuine spherical eigenline is one-dimensional~\cite[\S4.3.1]{Pet}, normalizing one nonzero Fourier coefficient to~$1$ defines $F$ over its totally real eigenvalue field. Algebraically rescaling $F$ leaves all conclusions below unchanged.

Let $V = V(\pi_{F,f})$ be the $4$-dimensional spin block, equipped with the compatible alternating form into $\mathbb{Q}(-w)$ from \S2 (in this full-level case induced directly by the intersection pairing), taking the full rational system before scalar extension in applications of~\cite{OAI-M}.

\subsection{The Algebraic Holomorphic Vector}

For $Z = U + iY \in \mathbb{H}_2$ and $d\mu = (\det Y)^{-3}\, d^3 U\, d^3 Y$, Siegel's volume formula~\cite{Sie43} gives $\operatorname{vol}_\mu(\Gamma\backslash\mathbb{H}_2) \sim \pi^3$ (its transcendental factor is $\pi^{-3}\zeta(2)\zeta(4)$, and finite covering indices or central stabilizers alter only the rational factor), relating the unnormalized Petersson integral $I$ and the volume-normalized Petersson norm $N$ of~\cite[(24)]{HPSS21}.

In the Hodge-adapted algebraic symplectic de Rham frame $(u_1, u_2, v_1, v_2)$ of \S1.2 (constructed by completing the top line in the Lagrangian $\mathrm{Fil}^{\kappa-1}$ and taking dual vectors with $v_2$ orthogonal to $u_1$) and the dual Betti $F_\infty$-eigenbases (complementary Lagrangians since $\nu_{\pi,\lambda}(c) = -1$), we set
\[
J = \begin{pmatrix} 0 & I_2 \\ -I_2 & 0 \end{pmatrix}, \qquad
P = c_V^{-1} = \begin{pmatrix} A & B \\ C & D \end{pmatrix}, \qquad
P^\top J P = t^w J, \qquad
X = P u_1 = \binom{a}{c}, \qquad
q = a^\top c,
\]
where $a = A_1$ and $c = C_1$ are the first columns of $A$ and $C$, and the Tate basis is normalized so that inverse comparison on $\mathbb{Q}(-1)$ is $t$.

\begin{proposition}[{Holomorphic top-form periods and the Petersson quadric}]\label{pro:4-1-}
Each coordinate of $X$ is an algebraic linear combination of periods of holomorphic top forms on smooth projective varieties of dimension $w$, and
\begin{equation}\tag{4.1}\label{eq:4-1}
q=A_{11}C_{11}+A_{21}C_{21}\sim t^{2w}I\sim t^{2w+3}N.
\end{equation}

\end{proposition}
\begin{proof}
Pass to neat principal level, using the invariant part under change of level structure to recover full level. On the $n=\kappa-3$ fold fiber power of the universal abelian surface the dimension is $3+2n=w$. Let $z_h=(z_{h1},z_{h2})$ be the uniformizing coordinates of its $h$-th fiber factor, with lattice $\mathbb Z^2+Z\mathbb Z^2$. The algebraic canonical form associated to $F$ is, up to a nonzero algebraic constant,
\begin{equation}\tag{4.2}\label{eq:4-2}
\Omega=t^{w} F(Z)\,dZ_{11}\wedge dZ_{12}\wedge dZ_{22}
       \wedge\bigwedge_{h=1}^{n}(dz_{h1}\wedge dz_{h2}).
\end{equation}

We specify the comparison factor in this formula. For the Hodge bundle $\mathbb E$ on the base, the determinant of Kodaira--Spencer identifies $(\det\mathbb E)^3$ with the base canonical bundle. The relative canonical bundle of the fiber power contributes $(\det\mathbb E)^n$. The algebraic Fourier trivialization of $\mathbb E$ evaluates on the Mumford torus as $d\log(\exp(tz_j))=t\,dz_j$ in relative differentials~\cite[p. 107 and the Fourier expansion principle]{FC90},~\cite[p. 4]{WeiQ}. The Fourier expansion principle makes $F$ in this frame an algebraic section over its coefficient field. In the same frame Kodaira--Spencer sends the symmetric products to $t\,dZ_{ij}$ up to rational conventions on off-diagonal terms. To see the factor, the Betti period rows of the frame are $t(I_2,Z)$. Pair their Gauss--Manin derivatives $t(0,dZ)$ with these rows by the polarization. The de Rham scalar pairing introduces $t^{-1}$ because the Betti pairing takes values in $\mathbb Q(-1)$. Thus the determinant contributes $t^3$, and the fibers contribute $t^{2n}$. This also follows by taking the three base logarithmic differentials in the Fourier chart. The resulting section is (4.2).

The canonical form extends over a smooth projective model by~\cite[Theorem 1.1, Proposition 7.3 and \S7.2]{Ma18} (equivalently, via Deligne's strictness lift of $\mathrm{Fil}^w H^w_!$ to $H^0(\overline{Z}, \Omega^w_{\overline{Z}/k})$ on any smooth projective compactification $\overline{Z}$, as in Lemma 5.1 and Theorem 6.7(2)). We may resolve the boundary over a number field. Regularity descends since the form is already algebraic on the open variety. To see its position in \S2, take relative degree two on each factor. On the open variety the simultaneous eigenvalues of multiplication by an integer $h>1$ on the separate fibers are $h^2$ for (4.2). These eigenvalues isolate the indicated Leray term, since on relative degree $j$ the eigenvalue is $h^j$. The relative holomorphic line is generated by the tensor of the $n$ highest wedges. It lies in the multiplicity-one highest weight summand $(n,n)$ of the tensor of the second exterior powers. The remaining base degree is three. Moreover, this presentation of $V(\pi_f)$ on the $(\kappa - 3)$-fold fiber power $\mathcal{A}^{\kappa - 3}$ (dimension $w = 2\kappa - 3$) is isomorphic in $\mathcal{C}_{\mathbb{Q}}$ and $\mathcal{M}(\mathbb{Q})$ to the presentation on $\mathcal{A}^{2\kappa - 6}$ in Proposition 2.2(3) via fiberwise K\"unneth, permutation, and relative polarization correspondences, so the resulting periods agree up to $k^\times$. The identification of canonical forms with cusp forms is equivariant for the isogeny correspondences with the usual weight normalization, by pullback of the invariant differentials and Kodaira--Spencer. Hence the full-level $F$-part is precisely the top line in $V$. Changing its algebraic generator to $u_1$ costs only an algebraic scalar.

For clarity, the compactification computes the interior pairing here. The restriction of the extended class to the boundary vanishes since that boundary has dimension at most $w-1$ and its $H^w$ has zero $\mathrm{Fil}^w$, as is seen on its smooth strata in the proper normal crossings resolution. The relative exact sequence therefore lifts this class to compact supports. Pair that lift with the restriction of the conjugate class. By functoriality the result is the integral of $\Omega\wedge\overline{\Omega}$ on the compactification, equivalently on the open variety. The induced pairing on the selected block agrees with the one chosen above up to an algebraic scalar by irreducibility and nonvanishing. Also the restricted periods are algebraic linear combinations of the compact periods, by the algebraic Betti maps of restriction and projection.

The Euclidean covolume of each fiber lattice is $\det Y$. Wedge products of complex coordinate differentials with their conjugates contribute only powers of $2i$ and signs. Integrating first along the fibers gives
\[
\int \Omega\wedge\overline{\Omega}
 \sim t^{2w}\int_{\Gamma\backslash\mathbb H_2}
           |F(Z)|^2(\det Y)^{n}\,d^3U\,d^3Y=t^{2w} I ,
\]
where passage to the finite cover contributes a rational factor. Finally the real Fourier normalization gives $F(-\bar Z)=\overline{F(Z)}$. On the uniformization, conjugation acts by $Z\mapsto-\bar Z$ and $z_h\mapsto\bar z_h$ up to change of marking. Thus the Betti class of $\overline{\Omega}$ is $F_\infty$ applied to the class of $\Omega$ up to an algebraic factor. Equivalently, this follows by real descent of (4.2) on the full-level invariant part. As $X^\top J F_\infty X=-2a^\top c$, the asserted formulas follow.
\end{proof}

\subsection{Two Spin Periods and the Standard Period}

Use Deligne's convention~\cite{Del79} in which the comparison defining $c^\pm$ goes from the Betti eigenspace to the de Rham quotient. Periods are considered here modulo $k^\times$, at a fixed coefficient embedding. Put
\[
W=(\bigwedge\nolimits^2_0 V)(w),
\]
where the subscript denotes the kernel of symplectic contraction. This is the weight-zero five-dimensional standard system. Its unramified Euler factors are the standard ones, since primitive exterior square divided by the multiplier is the standard representation of $\mathrm{PGSp}_4$.

\begin{proposition}[{Spin and standard Deligne periods}]\label{pro:4-2-}
We have
\begin{equation}\tag{4.3}\label{eq:4-3}
c^+(V)\sim t^{-2w}\det C,\qquad c^-(V)\sim t^{-2w}\det A,
 \qquad c^+(W)\sim c^-(W)\sim t^{-w}q .
\end{equation}

\end{proposition}
\begin{proof}
The last two rows of $P^{-1}$ are $t^{-w}(-C^\top,A^\top)$, giving the first two formulas. The indices of $W$ are $1-\kappa,2-\kappa,0,\kappa-2,\kappa-1$. The two pure-sign Betti wedges span $W_B^-$ because the twist by the odd integer $w$ reverses the sign. The three remaining directions are $W_B^+$. Thus the quotients for the signs $+$ and $-$ are by $\mathrm{Fil}^1 W$ and $\mathrm{Fil}^0 W$, respectively. A basis of $\mathrm{Fil}^1 W$ is given, with the twist understood, by
\[
u_1\wedge u_2,\qquad u_1\wedge v_2.
\]
Write $P_W=t^{-w}\bigwedge^2_0 P$. The determinant of $P_W$ is algebraic and nonzero, since the induced map preserves the nondegenerate symmetric pairings in algebraic bases. By the complementary-minor identity the determinant for $c^+(W)$ equals, up to an algebraic factor, that of the projection of $P_W(\mathrm{Fil}^1 W)$ onto $W_B^-$ in the displayed frames. For $c^-(W)$ this same determinant follows by duality, since $(\mathrm{Fil}^1 W)^\perp=\mathrm{Fil}^0 W$ and the two Betti signs are orthogonal and nondegenerate.

Let $\det(x,y)$ denote the two-column determinant. The common minor is
\[
t^{-2w}\bigl(\det(a,A_2)\det(c,D_2)-\det(a,B_2)\det(c,C_2)\bigr).
\]
To evaluate it, apply the rows $r(x,y)=\det(a,x)$ and $s(x,y)=\det(c,y)$ on either side of $PJP^\top=t^wJ$, using two-component blocks $x,y$. Both rows kill the first column of $P$, so $rPJP^\top s^\top$ is exactly the expression in parentheses. On the other side $rJs^\top=a^\top c$. This proves (4.3).
\end{proof}

\begin{theorem}[{Proof of Theorem 2}]\label{the:4-3}
Let $L_{\mathrm{std}}(F,s)$ denote the finite degree-five standard function in the normalization with center $1/2$. For even $2\le m\le\kappa-2$ and $j=1-m$ we have
\begin{equation}\tag{4.4}\label{eq:4-4}
\begin{aligned}
 L_{\mathrm{std}}(F,m)&\sim t^{3m}c^+(W)\sim t^{3m-w}q,\\
 L_{\mathrm{std}}(F,j)&\sim t^{2j}c^-(W)\sim t^{2j-w}q .
 \end{aligned}
\end{equation}
These two ranges exhaust the critical integers. For each $m$ in the first range the same final expression $t^{3m-w}q$ holds for the finite standard function twisted by any even primitive Dirichlet character.

For any finite list of these forms in distinct spin transfer twist classes the numbers
\[
\pi,\qquad \bigl(c^+(V_i),c^-(V_i),N_i\bigr)_{i}
\]
are algebraically independent over $k$. In each triple one may replace $N_i$ by $I_i$ or by any one of the indicated critical values for that form.

\end{theorem}
\begin{proof}
The finite Euler product converges absolutely and is nonzero for real $s>1$ by temperedness. Use~\cite[Theorem 1.1 and Remark 1.2]{HPSS21} in genus $n = 2$ for scalar even weight $(\kappa, \kappa)$ with $\kappa \ge 4$ (satisfying $k_2 = \kappa \ge n + 1 = 3$), any even primitive Dirichlet character $\chi$ ($\chi_\infty = \operatorname{sgn}^\kappa = +1$), and every even integer $m$ with $2 \le m \le \kappa - 2$ (satisfying $1 \le m \le \kappa - 2$ and $m \equiv \kappa - 2 \pmod{2}$, avoiding $m = 1$), with $F$ itself in their normalization and $S$ consisting of infinity and the primes dividing the conductor of $\chi$. At such finite primes an unramified standard parameter twisted by the ramified character has Euler factor one. The coefficient field embeds in a CM field by adjoining $i$, and the Gauss sum and phase are nonzero algebraic numbers. In~\cite[Theorem 1.1]{HPSS21}, the denominator factor is $\pi^{2\kappa + 3m} N$ (matching Mizumoto's $\pi^{2\kappa + 3m - 3} I$~\cite{Miz91}), giving $L_{\mathrm{std}}(F,m)\sim t^{2\kappa+3m}N$, also for the stated twists. Substituting (4.1) and (4.3) gives the first line of (4.4).

For the untwisted function the archimedean factor in B\"ocherer's functional equation~\cite{Boc85},~\cite[(2.12)]{ZhaS} is
\[
G(s)=\Gamma_{\mathbb R}(s)\Gamma_{\mathbb C}(s+\kappa-1)\Gamma_{\mathbb C}(s+\kappa-2),
 \quad \Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2),\quad
 \Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s).
\]
Regularity of both $G(s)$ and $G(1-s)$ at integers gives exactly the two ranges in the statement. The real gamma ratio at $m,1-m$ is algebraically proportional to $t^{-m}$ by the half-integer gamma formula, and each complex gamma ratio contributes $t^{1-2m}$. Hence $G(m)/G(1-m)\sim t^{2-5m}$. Applying the functional equation gives the second line.

For independence, \S3 establishes that the $k$-Zariski closure of the full comparison point $c_U^{-1}$ has dimension $\dim H_{\mathrm{exp}} = \dim G_2^\circ(U)$, and projecting smoothly from the full period torsor onto the chosen full-level blocks maps dominantly onto the irreducible variety
\[
H=\{(s,(T_i)_i)\in\mathbb G_m\times\prod_i\mathrm{GSp}_4\mid
               T_i^\top J T_i=s^{w_i}J\},
\]
so $(t,(P_i)_i)$ is $k$-generic in $H$.
In each factor specialize the left blocks $A,C$ to $\operatorname{diag}(x,y),\operatorname{diag}(z,h)$ with $xy\ne0$. One may take $B=0,D=s^w A^{-\top}$. The two determinants and quadric become $xy,zh,xz$, three independent monomials by linear independence of their exponent vectors. The specializations in the factors are independent with the single common parameter $s$. Thus these three functions per factor and the Tate coordinate are algebraically independent. Multiplication by algebraic constants and powers of the common Tate coordinate preserves this conclusion by (4.1), (4.3) and (4.4).
\end{proof}

The comparison in (4.4) is a numerical Deligne period formula modulo algebraic factors. The formulas also exhibit the dependence between different choices of the critical integer for one form.

\section{Effective Period Rings and Wan Volume Degrees for Spin Periods}\label{sec:eff}

Continuing with the effective period ring $\mathcal{P}$ of Kontsevich--Zagier~\cite{KZ01} and Wan's semialgebraic volume degree $\deg_{\mathrm{Wan}}$~\cite[Definition 3.1]{Wan11} from \S1.2, all semialgebraic data below are defined over $k_{\mathbb{R}}$ (real algebraic constants may equivalently be specified by rational polynomial inequalities and isolating intervals).

\subsection{Volume Dimensions and Translation Weights}

We record the comparison argument together with its exact dimension count, since the distinction between an integral and the volume under its graph determines the sharp shift by~$1$.

\begin{lemma}[{Hodge--Tate weight bounds for Wan degrees}]\label{lem:5-1-}
A number of Wan degree at most $m$ ($m \ge 1$) is a finite $k$-linear combination of inverse comparison entries on compatibly presented systems with Hodge--Tate indices in $[0, m-1]$; every effective period admits such a presentation for some $m$. Conversely, a polynomial over $k$ in periods of algebraic de Rham cohomology classes in $H^{d_i}_{\mathrm{dR}}(\overline{Z}_i/k)$ on smooth projective varieties $\overline{Z}_i$ over $k$ of arbitrary dimensions (including all degree-$d_i$ interior cohomology classes on smooth quasi-projective varieties over $k$) has Wan degree at most $1 + D$ if every monomial has weighted degree at most $D$, assigning weight $d_i$ to each $d_i$-form period and weight $1$ to each factor $t$.
\end{lemma}
\begin{proof}
For the first assertion, pad lower-dimensional volumes by unit intervals, project away the last coordinate, and take the length of the one-dimensional fiber as the integrand. By semialgebraic cell decomposition this integrand is semialgebraic (setting it to zero on the measure-zero locus of infinite fibers) and lives in $m - 1$ variables. More generally, consider any absolutely integrable semialgebraic function on a domain in $n$ variables, covering every rational integrand in the definition of $\mathcal{P}$ (the case $n = 0$ gives algebraic numbers).

We now reduce the integral to relative cohomology following~\cite[Theorem 2.6 and \S4]{BB03}. Up to measure-zero sets, partition the graph into smooth semialgebraic pieces projecting diffeomorphically onto open subsets of the base, so their Zariski closures have dimension $n$. Removing lower-dimensional loci, we work on smooth loci where the projection is \'etale, integrating the regular form $y\,dx_1\wedge\cdots\wedge dx_n$ with graph coordinate $y$. Discarding pieces on which the integrand vanishes identically, pass to a smooth projective model resolving simultaneously the complement of this open set, the zero and pole divisors of the form, and the divisors cut out by the sign conditions defining the piece, with strict normal crossings over $k_{\mathbb{R}}$ so that all components through a real point have real local equations. In local coordinates the open region off these divisors is a union of orthants and the form is a monomial times a unit times coordinate volume. Any polar component meeting the closure would produce a divergent absolute integral on an incident orthant; hence the compact closure avoids the polar divisor.

Deleting the poles leaves a smooth quasi-projective variety $Y$ with remaining strict normal crossings boundary $D$. By semialgebraic triangulation the oriented piece defines a relative chain with boundary in $D$, while the top form defines a relative algebraic de Rham class with zero face components because it restricts to zero on all boundary strata. This realizes the integral on $H^n(Y, D)$, which carries the compatible presentation of Proposition~2.1. Compactifying with polar boundary $B$ as above, relative cohomology is assembled from ordinary cohomology of intersections of $r$ components of $D$ in degree $n - r$ (including $Y$ for $r = 0$). Resolving the open strata via the Gysin spectral sequence yields subquotients of
\[
H^{n-r-h}(\overline D_I\cap B_J)(-h),\qquad |I|=r,\quad |J|=h,
\]
on smooth projective intersections. By the open-variety $p$-adic de Rham comparison theorem (applied to the smooth quasi-projective variety $R$ realizing $H^n(Y, D)$ in Proposition~2.1(1)), $H^n_{\mathrm{\acute{e}t}}(Y_{\overline{K}}, D_{\overline{K}}; \mathbb{Q}_\ell)$ is de Rham at every place above $\ell$, so its Hodge--Tate weights are exact across subquotients and extensions in the closed-cover and Gysin spectral sequences; since each smooth projective piece $H^{n-r-h}(\overline{D}_I \cap B_J)(-h)$ has Hodge--Tate indices in $[h, n - r] \subseteq [0, n]$, all Hodge--Tate indices of $H^n(Y, D)$ lie in $[0, n]$. This proves the required bounds.

For the converse, integration over a compact smooth projective variety can be performed over smooth semialgebraic simplices. Explicitly, embed its complex points as a compact smooth real semialgebraic manifold via the rank-one Hermitian projectors of projective space. On a sufficiently small tubular neighborhood of rational radius, nearest-point projection is smooth and semialgebraic by the tubular neighborhood theorem and quantifier elimination. Subdivide a finite Betti cycle until every simplex has small diameter, approximate its vertices by nearby rational points in ambient Euclidean space (making consistent choices on identified faces), and project back to the manifold. The projected straight-line homotopy preserves the homology class, and each resulting simplex is smooth on a neighborhood of its closed domain. For any algebraic de Rham class $\omega \in H^{d_i}_{\mathrm{dR}}(\overline{Z}/k)$ on a smooth projective variety $\overline{Z} \hookrightarrow \mathbb{P}^N_k$, pull back the incidence complement $U_{\mathrm{Jou}} := \{(p, H) \in \mathbb{P}^N_k \times (\mathbb{P}^N_k)^\vee : p \notin H\}$ to form the Jouanolou torsor $\pi : W := \overline{Z} \times_{\mathbb{P}^N_k} U_{\mathrm{Jou}} \to \overline{Z}$. Under the Segre embedding of $\mathbb{P}^N_k \times (\mathbb{P}^N_k)^\vee$, the incidence locus is a single hyperplane $\sum_{r=0}^N z_r y_r = 0$, so $W$ is smooth and affine over $k$, while $\pi$ is a Zariski-locally trivial $\mathbb{A}^N$-bundle. Hence $\pi^* : H^{d_i}_{\mathrm{dR}}(\overline{Z}/k) \xrightarrow{\sim} H^{d_i}_{\mathrm{dR}}(W/k)$ is an isomorphism, and by Grothendieck's algebraic de Rham theorem $\pi^*\omega$ is represented by a closed global regular (polynomial in the Segre affine coordinates $u_{rs} = z_r y_s / \sum_j z_j y_j$) $d_i$-form $\tilde{\omega} \in \Gamma(W, \Omega^{d_i}_{W/k})$. The Hermitian dual map $s : \overline{Z}(\mathbb{C}) \to W(\mathbb{C})$, $p = [z_0 : \dots : z_N] \mapsto (p, [\overline{z_0} : \dots : \overline{z_N}])$ (well-defined since $\sum_j |z_j|^2 > 0$), is a smooth $k_{\mathbb{R}}$-semialgebraic global section of $\pi$ whose Segre coordinates $u_{rs}(s(p)) = z_r \overline{z_s} / \sum_j |z_j|^2$ coincide with the rank-one Hermitian projector embedding above. Thus $s^*\tilde{\omega}$ is a closed smooth $d_i$-form on $\overline{Z}(\mathbb{C})$ representing $\omega$ whose pullback along each smooth $k_{\mathbb{R}}$-semialgebraic $d_i$-simplex has bounded $k_{\mathbb{R}}$-semialgebraic real and imaginary integrands (in particular requiring no $\mathrm{Fil}^{d_i}$ hypothesis). This applies directly to every algebraic de Rham class in $H^{d_i}_!(U)$ for a smooth quasi-projective variety $U$ over $k$: choosing a smooth projective compactification $\overline{Z}$, the map $H^{d_i}_c(U) \to H^{d_i}(U)$ factors through $H^{d_i}(\overline{Z})$, so every interior class lifts to $H^{d_i}_{\mathrm{dR}}(\overline{Z}/k)$, and extending any Betti functional from $H^{d_i}_!(U)_B$ to $H^{d_i}(U)_B$ and composing with restriction expresses its period as a period on $\overline{Z}$. We likewise have $\pi = \int_0^1 4/(1+x^2)\,dx$.

Take products of integrals before forming subgraphs, pad by unit intervals, and separate positive and negative parts. After disjoint translations within each sign, each real or imaginary part is a difference of two bounded volumes in $\mathbb{R}^{1+D}$. When the volumes are unequal, a sufficiently fine rational grid contains more cubes inside the larger set than cubes meeting the smaller set (as both boundaries have measure zero); translating the grid pieces of the smaller set into distinct interior cubes of the larger set and removing them using half-open cubes~\cite[\S3]{VS15} yields a single semialgebraic set of the desired volume. These volumes lie in $\mathcal{P}$ by~\cite{KZ01,VS15}.
\end{proof}

\begin{lemma}[{Translation test}]\label{lem:5-2}
On the connected joint dyadic group $J'$ of finitely many compatible systems and a Tate line, work over $\mathbb C$ in Betti coordinates. Let $f(g)$ be a polynomial expression over $k$ in entries of their translated inverse comparisons $gP$, allowing also inverse powers of the translated Tate coordinate. If $f(1)$ has Wan degree at most $m$, every weight in the span of the right translates of $f$ for the simultaneous Hodge--Tate cocharacter lies in $[0,m-1]$. The same holds on any surjective group quotient through which $f$ factors, with the projected cocharacter.

\end{lemma}
\begin{proof}
Adjoin the systems of Lemma~5.1 giving $f(1)$, and let $J''$ be the resulting connected joint dyadic group. It maps onto $J'$ because the projection of an algebraic group has closed image and carries the identity component onto the identity component. On $J''$ the pullback of $f$ equals the sum of translated entries in that presentation: after clearing the Tate denominator, this is the orbit assertion of~\cite[Theorem 7.3]{OAI-M} applied to the equality at the comparison point (the Tate coordinate never vanishes). Each matrix coefficient $g \mapsto e(gv)$ generates under right translation $R_h f(g) = f(gh)$ a quotient of the subrepresentation generated by $v$ in its ambient representation, so all of its $\mu_{\mathrm{HT}}$-weights lie among the weights of that representation; sums are handled by direct sums.

At a place above $2$, pass to a finite extension of the base number field so that the Zariski closure of the Galois image is the connected group $J''$. Every relative cohomology realization $H^n(Y, D)$ of a smooth quasi-projective pair over a number field is de Rham (hence Hodge--Tate) at $2$ by the open-variety $p$-adic comparison theorem (and by the smooth-projective spectral sequence of Proposition~2.1(2) its Hodge--Tate indices lie in $[0, n]$). Consequently, the semisimple part $\Theta_{\mathrm{Sen}}^{\mathrm{ss}}$ of the Sen operator acts with integer eigenvalues compatibly with tensor constructions and preserves every Galois-stable line in tensor constructions; by the stabilizer-of-a-line characterization of algebraic subgroups, it defines a cocharacter $\mu_{\mathrm{HT}} : \mathbb{G}_m \to J''_{\mathbb{C}_2}$ whose weights on every subquotient match the Hodge--Tate grading. Because $J''$ is a rational algebraic group in Betti coordinates~\cite[Theorem 7.3]{OAI-M}, conjugating $\mu_{\mathrm{HT}}$ into a $\overline{\mathbb{Q}}$-rational maximal torus of $J''$ transports this cocharacter and its integer weight multisets on every finite-dimensional representation algebraically from $\mathbb{C}_2$ to $\mathbb{C}$ (extending the chosen coefficient embeddings). Lemma~5.1 bounds all weights of the sum in $[0, m-1]$, hence also all weights of the translation span. Pullback along a surjection is injective and preserves the translation span together with the cocharacter action.
\end{proof}

In particular, for an irreducible block $U$ of indices with extremes $0,d$, any nonzero linear combination over $k$ of its period entries multiplied by $t^b$ must satisfy $b\ge0$ and $b+d\le m-1$ if it has degree at most $m$. Indeed, its translates form a nonzero subquotient of a sum of copies of the same irreducible representation twisted by the $b$-th power of the Tate character. The upper estimate is sharp when $b\ge0$ and the entries in question come from degree-$d$ algebraic de Rham classes on smooth projective varieties (or degree-$d$ interior cohomology classes).

\subsection{Exact Intersections for Columns and Quadrics}

Keep a list as in Theorem~4.3. For each $i$ choose either the four entries of $X_i$ or the single quadric $q_i$, and let $\mathcal{Z}$ be the resulting list of scalar coordinates (permitting in particular the all-column and all-quadric choices). Assign weight $1$ to $t$, weight $w_i$ to each entry of $X_i$, and weight $2w_i$ to $q_i$; the weight of a monomial is additive, and the weighted degree of a nonzero polynomial is the maximum weight among its nonzero monomials.

\begin{theorem}[{Proof of Theorem 3(1)}]\label{the:5-3}
The entries of $(t,\mathcal Z)$ are algebraically independent over $k$. For $K=k(t,\mathcal Z)$ and its algebraic closure inside $\mathbb C$ one has
\begin{equation}\tag{5.1}\label{eq:5-1}
\begin{aligned}
 \operatorname{Frac}(\mathcal P)\cap K^{\mathrm{alg}}&=K,\\
 \mathcal P[1/\pi]\cap K^{\mathrm{alg}}&=k[t,t^{-1},\mathcal Z],\\
 \mathcal P\cap K^{\mathrm{alg}}&=k[t,\mathcal Z].
 \end{aligned}
\end{equation}
For every nonzero $f\in k[t,\mathcal Z]$ the Wan degree of its value is one plus its weighted degree.

\end{theorem}
\begin{proof}
We first describe the orbit maps. Write
\[
B=\mathbb G_m\times\prod_i B_i,\qquad
 B_i=\mathbb A^4\setminus\{0\}\ \text{for a column},\qquad
 B_i=\mathbb A^1\ \text{for a quadric}.
\]
Let $p:H\to B$ retain the Tate coordinate $s$ and either the first column $x_i$ of $T_i$ or the value $q(x_i)$ of the quadratic form $(a,c)\mapsto a^\top c$. This is a smooth surjection with geometrically integral fibers. Indeed, at fixed $s$ the matrices form a translate of a product of symplectic groups. The first-column map is a homogeneous fibration since each nonzero vector can be completed to a symplectic frame. Its stabilizer is connected, an extension of $\mathrm{Sp}_2$ by the unipotent radical of the line stabilizer. The quadric map on the punctured space is smooth by its gradient, onto, and has irreducible geometric fibers even at zero, since the quadratic part of rank four cannot be a product of two linear forms. In composing these maps, fibers over geometric points remain integral, as the smooth surjections have integral bases and geometrically integral fibers. The image of the $k$-generic comparison point $x=(t,(P_i)_i)$ in $H$ (from the smooth dominant projection of the full period torsor in Theorem 4.3) is therefore $k$-generic in $B$.

Now adjoin any finite list of auxiliary systems as in Lemma 5.1 and let $J'$ be the connected joint group. The projection $\phi:J'\to H$ is surjective, by \S3. Its kernel is connected. To see this, quotient by the identity component of the kernel to get a connected group $H'$ mapping onto $H$ by a finite central isogeny. It is reductive, as its unipotent radical maps trivially. The derived group of $H$ is a product of simply connected symplectic groups, so the isogeny on derived groups is an isomorphism. On abelianizations it is an isogeny of one-dimensional tori, say of degree $e$, with target coordinate $s$. The Hodge--Tate cocharacter from Lemma 5.2 pairs with $s$ to give one. As it lifts through $H'$, the integer $e$ divides one. This proves connectedness of $\ker\phi$. It follows that
\[
\psi:J'_{\mathbb C}\longrightarrow B_{\mathbb C},\qquad
 \psi(g)=p(\phi(g)x)
\]
is also smooth and surjective with geometrically integral fibers.

Suppose $\alpha\in\operatorname{Frac}(\mathcal P)$ is algebraic over $K$. Present its numerator and denominator by Lemma 5.1 and include these systems in $J'$. Translating their comparison entries gives a rational function $R$ on $J'_{\mathbb C}$, defined at the identity with value $\alpha$. For an extended period we can and do take a power of $t$ as denominator, so $R$ is then regular. A polynomial relation over $k$ between $p(x)$ and $\alpha$ lifts by~\cite[Theorem 7.3]{OAI-M} after clearing denominators to the same relation between $\psi$ and $R$. Hence $R$ is algebraic over the pullback of $\mathbb C(B)$. Geometric integrality of the generic fiber makes this field algebraically closed in $\mathbb C(J')$. Indeed a proper finite extension in the latter field would split after geometric base change in characteristic zero, contradicting integrality. Thus $R=f\circ\psi$ for some $f\in\mathbb C(B)$.

The resulting equation for $f$ over $k(B)$ gives it finite orbit under automorphisms of $\mathbb C$ over $k$. In the independent coordinates of $B$ the reduced numerator and denominator, normalized at a fixed leading coefficient, therefore have algebraic coefficients. Hence $f\in k(B)$. If $R$ is regular, $f$ is regular by faithfully flat descent along $\psi$, or by checking divisibility of numerator by denominator on affine charts after the flat cover. The removed loci have codimension four in the normal ambient product, so $k[B]=k[s,s^{-1},(z_i)_i]$ where $z_i$ denotes the chosen coordinates. Evaluation at the generic point $p(x)$ gives $\alpha=f(p(x))$. Conversely every coordinate is an effective period by Proposition 4.1 and Lemma 5.1. This proves the first two intersections.

For the last one, expand a nonzero Laurent polynomial uniquely by the power $b$ of $s$ and the degrees $n_i$ in the individual column vectors, substituting the quadrics first. This substitution is injective and a power $q_i^h$ contributes $n_i=2h$. Each nonzero multihomogeneous part pulls back along $\psi$ to a matrix coefficient on $J'$ of the representation
\[
s^b\bigotimes_i\operatorname{Sym}^{n_i} V_i .
\]
Indeed one evaluates a polynomial functional on the tensors of the translated fixed vectors $X_i$. All symmetric powers of the defining symplectic representation are irreducible, of highest weight $n_i\varpi_1$ (equivalently, the homogeneous degree $n_i$ polynomials on projective three-space give the dual highest-weight representation). Hence these representations are irreducible and pairwise distinct, using the different derived highest weights and then the character $s^b$. Each displayed coefficient is nonzero by dominance. Consequently the right-translation span contains a copy of each occurring representation, by complete reducibility on $H$ and projection to its distinct isotypic summands. The extreme weights are
\[
b,\qquad b+\sum_i n_iw_i ,
\]
since the original spin blocks have extremes $0,w_i$. Lemma 5.2 forces $b\ge0$ throughout for an effective period, and the largest upper weight plus one bounds its degree from below. Conversely Lemma 5.1 applied to Proposition 4.1 realizes precisely this upper estimate for polynomials with $b\ge0$. This proves (5.1) and the exact degree formula.
\end{proof}

This argument uses symmetric powers of a single column in each block. The primitive exterior square has strictly positive least index before the twist, so this proof does not give the same effective ring statement for all entries of a spin matrix. For individual entries of $P = c_V^{-1}$, however, the strengthened converse of Lemma~\ref{lem:5-1-} gives $\deg_{\mathrm{Wan}}(P_{ij}) \le 1 + w$ for all $16$ entries (via the $w$-dimensional Kuga--Sato compactification of Proposition~\ref{pro:4-1-}), while $k$-genericity of $(t, P)$ in $H$ ensures $P_{ij} \neq 0$ and the paragraph following Lemma~\ref{lem:5-2} (with $b = 0$) forces $\deg_{\mathrm{Wan}}(P_{ij}) \ge 1 + w$; hence every nonzero $k$-linear combination of the $16$ entries of $P$ (in particular all $16$ entries) lies in $\mathcal{P}$ with exact Wan semialgebraic volume degree $1 + w = 2\kappa - 2$. Note also the breadth of~\cite[Theorem 7.3]{OAI-M} (applied to mixed compatibly presented systems over number fields with rational $G_2^\circ$, as in~\cite[Theorem 7.3 and \S8.1]{OAI-M}): taking the empty coordinate list $\mathcal{Z} = \emptyset$ in Theorem 5.3 specializes (5.1) to $\mathcal{P} \cap k(t)^{\mathrm{alg}} = k[t]$ (in particular $1/\pi \notin \mathcal{P}$), and applying~\cite[Theorem 7.3]{OAI-M} to Kummer systems $\bigoplus_j H^1(\mathbb{G}_m, \{1, \alpha_j\})$ in \S7 yields Schanuel-type algebraic independence of $\pi$ and $\log \alpha_j$ for multiplicatively independent $\alpha_j \in k^\times$.

\begin{corollary}[{Proof of Theorem 3(2)--(3)}]\label{cor:5-4}
For every even $m$ between $2$ and $\kappa-2$, the finite standard value $L_{\mathrm{std}}(F,m)$, also with any even primitive Dirichlet twist, belongs to $\mathcal P$ if and only if $3m > w$ (equivalently $3m \ge w$, since $m$ is even and $w = 2\kappa - 3$ is odd). In that case
\[
\deg_{\mathrm{Wan}} L_{\mathrm{std}}(F,m)=1+w+3m=2\kappa-2+3m
\]
with the same formula for each stated twist. Every untwisted negative critical value, both squared norms $I,N$, and $c^\pm(W)$ are outside $\mathcal P$. All these numbers belong to $\mathcal P[1/\pi]$.

\end{corollary}
\begin{proof}
In the quadric coordinates the exponents of $t$ are $3m-w$ for the positive critical values, $2(1-m)-w$ for the negative ones, $-2w$ and $-2w-3$ for the norms, and $-w$ for the standard periods. Apply (5.1) using (4.1), (4.3) and (4.4). For an effective critical value its weighted degree is $3m-w+2w$.
\end{proof}

In particular $q$ has degree $1+2w$. Each of the norms and each critical value above is a nonzero algebraic multiple of $t^b q$ for some integer $b$. No root of order $h>1$ of any of them belongs to $\operatorname{Frac}(\mathcal P)$. By (5.1) such a root would belong to $k(t,q)$, where the valuation at $q=0$ of its $h$-th power would have to be divisible by $h$, whereas $t^b q$ has valuation one.

The full-level weight-twenty eigenline of Kurokawa's $\Upsilon_{20}$ is the unique non-Saito--Kurokawa line and has a rational Fourier normalization~\cite{Sko}. There are no holomorphic Yoshida lifts at full level~\cite[\S4.3.4]{Pet}. A nontrivial quadratic twist introduces ramification at a finite place, and the four indices $0,18,19,37$ are not in arithmetic progression, excluding a symmetric cube. Thus the example is genuine and $w=37$. The values at $2,4,6,8,10,12$ are outside $\mathcal P$. At $14,16,18$ the exact volume degrees are $80,86,92$, respectively. The transition is invisible in ratios alone, since all the positive critical values differ by algebraic multiples of powers of $\pi$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \definecolor{effgreen}{RGB}{22,128,64}
  \definecolor{nonred}{RGB}{188,42,42}
  \definecolor{softred}{RGB}{246,214,214}
  \definecolor{softgreen}{RGB}{204,236,212}

  \begin{axis}[
    set layers,
    axis on top,
    width=0.93\textwidth,
    height=5.90cm,
    title style={font=\footnotesize\bfseries, yshift=-2pt},
    title={Kurokawa's $\Upsilon_{20}$ ($\kappa = 20, w = 37$): Tate exponent $b(s)$ in $L_{\mathrm{std}}(\Upsilon_{20}, s) \sim t^{b(s)} q$ across all critical integers},
    xlabel={Critical integer $s$ of $L_{\mathrm{std}}(\Upsilon_{20}, s)$ (negative odd $j \in [-17,-1]$; positive even $m \in [2,18]$)},
    ylabel style={align=center},
    ylabel={Tate exponent $b(s)$\\(effective $\iff b(s) \ge 0$)},
    xmin=-19, xmax=20.2,
    ymin=-76, ymax=31,
    xtick={-17,-13,-9,-5,-1,2,6,10,12,14,16,18},
    ytick={-75,-50,-25,0,25},
    grid=both,
    grid style={black!10, thin},
    axis lines=left,
    legend cell align=left,
    legend style={at={(0.02,0.96)}, anchor=north west, font=\fontsize{6.0}{6.8}\selectfont, fill=white, fill opacity=0.94, draw=black!35, inner sep=2.6pt},
  ]
    \begin{pgfonlayer}{axis background}
      \addplot[fill=softgreen, draw=none, forget plot] coordinates {(-18.8,0) (19.3,0) (19.3,28.5) (-18.8,28.5)} -- cycle;
      \addplot[fill=softred, draw=none, forget plot] coordinates {(-18.8,-75.5) (19.3,-75.5) (19.3,0) (-18.8,0)} -- cycle;
      \addplot[pattern=north east lines, pattern color=nonred!35, draw=none, forget plot] coordinates {(-18.8,-75.5) (19.3,-75.5) (19.3,0) (-18.8,0)} -- cycle;
    \end{pgfonlayer}

    \addplot[black, thick, dashed, domain=-18.8:19.3] {0};
    \addlegendentry{Effectiveness threshold $b(s) = 0$ (Theorem~3 / Corollary~5.4)}

    \addplot[only marks, mark=x, mark size=2.6pt, thick, nonred] coordinates {
      (-17,-71) (-15,-67) (-13,-63) (-11,-59) (-9,-55) (-7,-51) (-5,-47) (-3,-43) (-1,-39)
    };
    \addlegendentry{Negative odd $j$ ($b = 2j - 37 < 0$): outside $\mathcal{P}$}

    \addplot[only marks, mark=triangle*, mark size=1.55pt, mark options={rotate=180}, nonred] coordinates {
      (2,-31) (4,-25) (6,-19) (8,-13) (10,-7) (12,-1)
    };
    \addlegendentry{Lower positive even $m \le 12$ ($b = 3m - 37 < 0$): outside $\mathcal{P}$}

    \addplot[only marks, mark=*, mark size=2.6pt, effgreen] coordinates {
      (14,5) (16,11) (18,17)
    };
    \addlegendentry{Effective $m = 14, 16, 18$ ($b = 5, 11, 17$): $\deg_{\mathrm{Wan}} = 80, 86, 92$}

    \addplot[nonred!70, thin, domain=-17:-1, forget plot] {2*x - 37};
    \addplot[black!55, thin, domain=2:18, forget plot] {3*x - 37};

    \draw[effgreen!65!black, thin] (axis cs:14,6.4) -- (axis cs:14,9.3);
    \node[anchor=south, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=effgreen!55!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.1pt] at (axis cs:14,9.5) {Wan $80$};
    \draw[effgreen!65!black, thin] (axis cs:16,12.4) -- (axis cs:16,16.2);
    \node[anchor=south, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=effgreen!55!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.1pt] at (axis cs:16,16.4) {Wan $86$};
    \draw[effgreen!65!black, thin] (axis cs:18,18.4) -- (axis cs:18,21.0);
    \node[anchor=south, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=effgreen!55!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.1pt] at (axis cs:18,21.2) {Wan $92$};
    \node[anchor=north west, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=nonred!60!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.2pt] at (axis cs:11.6,-5.8) {$m = 12$: $b = -1$ ($\notin \mathcal{P}$)};
    \node[anchor=west, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=nonred!60!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.6pt] at (axis cs:-17.5,-30) {Also $\notin \mathcal{P}$: $c^\pm(W)$ ($b = -37$), $I$ ($b = -74$), $N$ ($b = -77$)};
  \end{axis}
\end{tikzpicture}
\caption{Exact Tate-exponent profile $L_{\mathrm{std}}(\Upsilon_{20}, s) \sim t^{b(s)} q$ for Kurokawa's eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa = 20, w = 37$, Corollary~5.4). By Theorem~5.3, an entry $t^b q$ lies in the effective period ring $\mathcal{P}$ if and only if $b \ge 0$, in which case $\deg_{\mathrm{Wan}}(t^b q) = 1 + 2w + b = 75 + b$. The sign flip occurs cleanly between $m = 12$ ($b = -1$, outside $\mathcal{P}$) and $m = 14$ ($b = +5$, exact Wan degree $80$).}
\label{fig:upsilon20}
\end{figure}

\FloatBarrier
\section{Hilbert Modular Forms, Yoshida's Period Conjecture, and All-Degree Asai Motives}\label{sec:hilbert}

Throughout this section, let $F \subset k$ be a totally real number field of degree $d = [F : \mathbb{Q}] \ge 2$ with Galois closure $\widetilde{F} \subset k$ and real embeddings $\Sigma_F := \operatorname{Hom}(F, \mathbb{R}) = \operatorname{Hom}(F, k)$. Let $f$ be a primitive (new) cuspidal Hilbert modular eigenform over $F$ of level $\mathfrak{n} \subset \mathcal{O}_F$, central Hecke character $\omega_f$, and cohomological weight $\mathbf{k} = (k_\tau)_{\tau \in \Sigma_F}$ satisfying $k_\tau \ge 2$ for all $\tau \in \Sigma_F$ and $k_\tau \equiv k_{\tau'} \pmod{2}$ for all $\tau, \tau' \in \Sigma_F$. Put
\[
k_0 := \max_{\tau \in \Sigma_F} k_\tau, \qquad w := k_0 - 1 \ge 1, \qquad W_{\mathrm{As}} := \sum_{\tau \in \Sigma_F} (k_\tau - 1).
\]
Let $F_f \subset k$ be the Hecke coefficient field of $f$. By the constructions of Carayol~\cite{Car86}, Taylor~\cite{Tay89}, and Blasius--Rogawski~\cite{BR93}, there is a strictly compatible system of continuous irreducible $\ell$-adic Galois representations
\[
\rho_{f,\iota,\ell} : G_F \longrightarrow \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell) \qquad (\iota \in \operatorname{Hom}(F_f, \overline{\mathbb{Q}}_\ell),\; \ell \text{ prime})
\]
unramified outside $\ell \mathfrak{n}$ with determinant $\det(\rho_{f,\iota,\ell}) = \chi_{\mathrm{cyc},\ell}^{-w} \cdot \omega_{f,\iota}$ (in our covariant Hodge--Tate convention where $\chi_{\mathrm{cyc},\ell}$ has index $-1$ and $\omega_{f,\iota}$ is a finite-order character of $G_F$). By Blasius~\cite[Theorem 1]{Bla06} (and Carayol~\cite{Car86} in the discrete-series / odd-degree cases), for every finite place $\mathfrak{p} \nmid \ell \mathfrak{n}$, every eigenvalue of $\rho_{f,\iota,\ell}(\mathrm{Frob}_{\mathfrak{p}})$ has complex absolute value $(N\mathfrak{p})^{w/2}$ under every embedding $\overline{\mathbb{Q}}_\ell \hookrightarrow \mathbb{C}$. Moreover, by Barnet-Lamb--Gee--Geraghty--Taylor~\cite[Theorem 2.1.1(3)]{BLGGT14} (supplementing Saito~\cite{Sai09} to remove all local assumptions at $\ell$ in arbitrary degree, with the algebraic twist matching our normalization), for every prime $\ell$ (including $\ell \mid N_{F/\mathbb{Q}}(\mathfrak{n})$) and every place $v \mid \ell$ of $F$, the restriction $\rho_{f,\iota,\ell}|_{G_{F_v}}$ is de Rham with Hodge--Tate indices at each embedding $\tau : F_v \hookrightarrow \overline{\mathbb{Q}}_\ell$ (extending $\iota$ to an embedding of $k$ into $\overline{\mathbb{Q}}_\ell$ and writing $k_{\iota,\tau} := k_{\iota^{-1} \circ \tau}$; any two extensions agreeing on $F_f$ give the same labeled weights by equality of Frobenius polynomials and de Rham comparison, which in particular forces parallel weights whenever $F_f = \mathbb{Q}$ by transitivity of $G_{\mathbb{Q}}$ on $\Sigma_F$) given by
\[
\mathrm{HT}_\tau(\rho_{f,\iota,\ell}) = \left\{\frac{k_0 - k_{\iota,\tau}}{2},\; \frac{k_0 + k_{\iota,\tau} - 2}{2}\right\}.
\]
Because $k_{\iota,\tau} \ge 2$, these two indices are strictly distinct and satisfy $\frac{k_0 - k_{\iota,\tau}}{2} < \frac{w}{2} < \frac{k_0 + k_{\iota,\tau} - 2}{2}$ for every $\tau$.

We say that $f$ is non-CM if there is no nontrivial quadratic character $\eta$ of $G_F$ such that $\rho_{f,\iota,\ell} \cong \rho_{f,\iota,\ell} \otimes \eta$ (a property independent of $\iota$ and $\ell$ by Chebotarev density).

\subsection{All-Prime Lie-Irreducibility and Multi-Form Goursat Independence}

Unlike the genus-two Siegel case in \S3, the connected $\ell$-adic monodromy of non-CM Hilbert modular forms requires no dyadic modularity theorem: Serre's algebraicity theorem together with totally-real infinity-type rigidity and Blasius's Ramanujan bound settles every prime $\ell \ge 2$ and every (possibly non-parallel) cohomological weight uniformly.

\begin{proposition}[{All-prime Lie-irreducibility for non-parallel weights}]\label{pro:6-1}
Let $f$ be a non-CM cohomological Hilbert cuspidal newform over a totally real field $F$. Then for every prime $\ell \ge 2$, every embedding $\iota : F_f \hookrightarrow \overline{\mathbb{Q}}_\ell$, and every finite extension $K / F$, the restriction $\rho_{f,\iota,\ell}|_{G_K}$ is irreducible. Consequently, the connected Zariski closure $G_\ell^\circ(\rho_{f,\iota,\ell}) \subset \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$ equals $\mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$.

\end{proposition}
\begin{proof}
Write $\rho := \rho_{f,\iota,\ell}$. We first verify that $\rho$ is irreducible over $G_F$. If $\rho$ were reducible over $G_F$, its semisimplification would split as $\rho^{ss} \cong \tilde{\chi}_1 \oplus \tilde{\chi}_2$ for continuous characters $\tilde{\chi}_1, \tilde{\chi}_2 : G_F \to \overline{\mathbb{Q}}_\ell^\times$ unramified outside finitely many primes and de Rham (hence Hodge--Tate) at every $v \mid \ell$. By Serre's algebraicity theorem~\cite[Ch. III]{Ser68} and Henniart~\cite{Hen82} (valid at every prime $\ell \ge 2$, including $\ell = 2$), $\tilde{\chi}_1$ is locally algebraic and arises from an algebraic Hecke character of $F$. Because $F$ is totally real, Dirichlet's unit theorem forces the infinity-type $(m_\tau)_{\tau \in \Sigma_F} \in \mathbb{Z}^{\Sigma_F}$ of any algebraic Hecke character of $F$ to be constant: $\prod_{\tau \in \Sigma_F} \tau(u)^{m_\tau}$ must be a root of unity for all $u \in \mathcal{O}_F^\times$, which forces $m_\tau = m$ for a single integer $m \in \mathbb{Z}$ independent of $\tau$. Consequently $|\tilde{\chi}_1(\mathrm{Frob}_{\mathfrak{p}})| = (N\mathfrak{p})^m$ at all unramified primes $\mathfrak{p}$. On the other hand, comparing Hodge--Tate indices at any $\tau$ forces $m \in \bigl\{\frac{k_0 - k_{\iota,\tau}}{2}, \frac{k_0 + k_{\iota,\tau} - 2}{2}\bigr\}$, so $m \neq w/2$, contradicting Ramanujan purity $|\tilde{\chi}_1(\mathrm{Frob}_{\mathfrak{p}})| = (N\mathfrak{p})^{w/2}$~\cite[Theorem 1]{Bla06}. Thus $\rho$ is irreducible over $G_F$.

Now let $K / F$ be a finite Galois extension, and suppose for contradiction that $\rho|_{G_K}$ is reducible. By Clifford's theorem, $\rho|_{G_K}$ is semisimple and $G_F$ acts transitively on its isotypic components; writing $\rho|_{G_K} \cong \chi_1 \oplus \chi_2$, the strict distinctness of the Hodge--Tate indices of $\rho|_{G_K}$ at every embedding above $v \mid \ell$ forces $\chi_1 \neq \chi_2$. Hence the two isotypic components are $1$-dimensional, so the stabilizer $G_L := \operatorname{Stab}_{G_F}(\chi_1)$ has index $2$ in $G_F$. By Frobenius reciprocity, $\rho \cong \operatorname{Ind}_{G_L}^{G_F} \psi$ for a character $\psi$ of $G_L$, whence $\rho \cong \rho \otimes \eta_{L/F}$ for the nontrivial quadratic character $\eta_{L/F}$ of $G_F / G_L$, contradicting that $f$ is non-CM.

Therefore $G_\ell^\circ(\rho)$ is a connected algebraic subgroup of $\mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$ acting irreducibly on $\overline{\mathbb{Q}}_\ell^2$. Its derived subgroup is necessarily $\mathrm{SL}_2$, and $\det(\rho)|_{G_K} = \chi_{\mathrm{cyc},\ell}^{-w} \cdot \omega_{f,\iota}|_{G_K}$ has Zariski-dense image $\mathbb{G}_m$ since $w \ge 1$. Hence $G_\ell^\circ(\rho) = \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$.
\end{proof}

Next, let $f_1, \dots, f_s$ be non-CM cohomological Hilbert cuspidal newforms over totally real number fields $F_1, \dots, F_s$ ($d_i = [F_i : \mathbb{Q}] \ge 2$), with weights $\mathbf{k}_i$ and motivic weights $w_i = k_{i,0} - 1 \ge 1$. Fix a finite Galois number field $L \subset k$ containing the Galois closures $\widetilde{F}_1, \dots, \widetilde{F}_s$. Consider the finite index set
\[
\mathcal{I} := \bigsqcup_{i=1}^s \bigl(\Sigma_{F_i} \times \operatorname{Hom}(F_{f_i}, k)\bigr).
\]
Fix an embedding $k \hookrightarrow \overline{\mathbb{Q}}_\ell$. For each $\alpha = (i, \tau, \iota) \in \mathcal{I}$, pick $\tilde{\tau} \in G_{\mathbb{Q}}$ extending $\tau : F_i \hookrightarrow k$ and define the conjugated representation $\rho_{\alpha,\ell} : G_L \to \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$ by $\rho_{\alpha,\ell}(g) := \rho_{f_i,\iota,\ell}(\tilde{\tau}^{-1} g \tilde{\tau})$ (independent of the choice of $\tilde{\tau}$ up to isomorphism). Define an equivalence relation $\sim$ on $\mathcal{I}$ by
\[
\alpha \sim \beta \iff \text{there exist a finite extension } K / L \text{ and a character } \chi : G_K \to \overline{\mathbb{Q}}_\ell^\times \text{ with } \rho_{\alpha,\ell}|_{G_K} \cong \rho_{\beta,\ell}|_{G_K} \otimes \chi.
\]

\begin{lemma}[{Descent of twist equivalence and $\ell$-independence}]\label{lem:6-2}
If $\alpha \sim \beta$ at some prime $\ell$, then $w_\alpha = w_\beta$ and there exists a unique finite-order continuous character $\tilde{\chi} : G_L \to \overline{\mathbb{Q}}_\ell^\times$ such that $\rho_{\alpha,\ell} \cong \rho_{\beta,\ell} \otimes \tilde{\chi}$ on all of $G_L$. In particular, the equivalence relation $\sim$ on $\mathcal{I}$ is independent of $\ell$.

\end{lemma}
\begin{proof}
Assume $\rho_{\alpha,\ell}|_{G_K} \cong \rho_{\beta,\ell}|_{G_K} \otimes \chi$ on a finite Galois extension $K / L$. Then the projective representations $\mathbb{P}\rho_{\alpha,\ell}, \mathbb{P}\rho_{\beta,\ell} : G_L \to \mathrm{PGL}_2(\overline{\mathbb{Q}}_\ell)$ satisfy $P \cdot \mathbb{P}\rho_{\alpha,\ell}(h) \cdot P^{-1} = \mathbb{P}\rho_{\beta,\ell}(h)$ for all $h \in G_K$ and some $P \in \mathrm{PGL}_2(\overline{\mathbb{Q}}_\ell)$. By Proposition 6.1, $\mathbb{P}\rho_{\alpha,\ell}(G_K)$ is Zariski-dense in $\mathrm{PGL}_2$, so Schur's lemma makes $P$ unique. For any $g \in G_L$, conjugating the identity on $G_K$ by $g$ yields $\mathbb{P}\rho_{\beta,\ell}(g)^{-1} P \mathbb{P}\rho_{\alpha,\ell}(g) = P$, so $P$ intertwines $\mathbb{P}\rho_{\alpha,\ell}$ and $\mathbb{P}\rho_{\beta,\ell}$ on all of $G_L$. Lifting $P^{-1}$ to a matrix $A \in \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)$ yields a $1$-dimensional $G_L$-stable line $\overline{\mathbb{Q}}_\ell \cdot A \subset \operatorname{Hom}(\rho_{\beta,\ell}, \rho_{\alpha,\ell}) \cong \rho_{\beta,\ell}^\vee \otimes \rho_{\alpha,\ell}$ on which $G_L$ acts by $\rho_{\alpha,\ell}(g) A \rho_{\beta,\ell}(g)^{-1} = \tilde{\chi}(g) A$ for a unique continuous character $\tilde{\chi} : G_L \to \overline{\mathbb{Q}}_\ell^\times$. Because $\overline{\mathbb{Q}}_\ell \cdot A$ is a $G_L$-subrepresentation of the de Rham representation $\rho_{\beta,\ell}^\vee \otimes \rho_{\alpha,\ell}$, $\tilde{\chi}$ is de Rham at all places above $\ell$ with integral Hodge--Tate indices. Varying the embedding of $L$ over all places above $\ell$, the maximum labeled Hodge--Tate gap equals $k_0 - 1 = w$ on both $\rho_{\alpha,\ell}$ and $\rho_{\beta,\ell}$, forcing $w_\alpha = w_\beta$. Comparing determinants shows $\tilde{\chi}^2$ has finite order, hence $\tilde{\chi}$ itself has finite order. Comparing Frobenius traces at unramified places of $L$ shows that the relation $\alpha \sim \beta$ depends only on the compatible systems and is independent of $\ell$. (Moreover, when $\alpha = (i, \tau, \iota_1)$ and $\beta = (i, \tau, \iota_2)$ share the same $(i, \tau)$, repeating the exact same projective-uniqueness argument on $G_{\tau(F_i)}$ descends $\tilde{\chi}$ directly to a finite-order character of $G_{\tau(F_i)}$, preparing for strong multiplicity one in counting inner twists.)
\end{proof}

Let $R_{\mathrm{Hilb}} := |\mathcal{I} / \sim|$ denote the number of twist-equivalence classes, and select representatives $\alpha_1, \dots, \alpha_{R_{\mathrm{Hilb}}} \in \mathcal{I}$ of weights $w(\alpha_j)$.

\begin{theorem}[{All-prime multi-form Hilbert monodromy; Proof of Theorem 4(1)}]\label{the:6-3}
For every prime $\ell \ge 2$, the connected Zariski closure of the image of $G_L$ under
\[
\chi_{\mathrm{cyc},\ell}^{-1} \times \prod_{j=1}^{R_{\mathrm{Hilb}}} \rho_{\alpha_j, \ell} : G_L \longrightarrow \mathbb{G}_m(\overline{\mathbb{Q}}_\ell) \times \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{GL}_2(\overline{\mathbb{Q}}_\ell)
\]
is the connected reductive group
\[
H_{\mathrm{Hilb}} := \left\{(s, g_1, \dots, g_{R_{\mathrm{Hilb}}}) \in \mathbb{G}_m \times \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{GL}_2 : \det(g_j) = s^{w(\alpha_j)} \text{ for all } 1 \le j \le R_{\mathrm{Hilb}}\right\},
\]
whose derived subgroup is $\prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$ and whose dimension is $1 + 3 R_{\mathrm{Hilb}}$.

\end{theorem}
\begin{proof}
Let $G \subseteq \mathbb{G}_m \times \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{GL}_2$ be the connected Zariski closure. After passing to a finite extension of $L$ killing the finite-order characters $\omega_{f_i, \iota}$, every element of $G$ satisfies $\det(g_j) = s^{w(\alpha_j)}$, so $G \subseteq H_{\mathrm{Hilb}}$. Consider the projection $\overline{G} \subseteq \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{PGL}_2$. By Proposition 6.1, $\overline{G}$ projects surjectively onto each factor $\mathrm{PGL}_2$. Since $\mathrm{PGL}_2$ is simple adjoint with $\operatorname{Aut}(\mathrm{PGL}_2) = \mathrm{PGL}_2$, Ribet's Goursat lemma for products of simple groups~(\cite[Lemma 5.2.2]{Rib76}; \cite{Rib85}) shows that $\overline{G} = \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{PGL}_2$ unless two distinct projections $p_a, p_b : \overline{G} \to \mathrm{PGL}_2$ ($a \neq b$) are conjugate by an element of $\mathrm{PGL}_2(\overline{\mathbb{Q}}_\ell)$. Passing to the finite extension $K / L$ with $\rho(G_K) \subseteq G$, such conjugacy yields $\mathbb{P}\rho_{\alpha_a, \ell}|_{G_K} \cong \mathbb{P}\rho_{\alpha_b, \ell}|_{G_K}$, hence $\rho_{\alpha_a, \ell}|_{G_K} \cong \rho_{\alpha_b, \ell}|_{G_K} \otimes \chi$ for a character $\chi$, contradicting $\alpha_a \not\sim \alpha_b$. Thus $\overline{G} = \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{PGL}_2$. Because $\prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$ is simply connected, $G^{\mathrm{der}} = \prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$. Finally, $\chi_{\mathrm{cyc},\ell}^{-1}(G_K)$ is Zariski-dense in $\mathbb{G}_m$, so $G \to \mathbb{G}_m$ is surjective and hence $G = H_{\mathrm{Hilb}}$ of dimension $1 + 3 R_{\mathrm{Hilb}}$.
\end{proof}

\subsection{Exact Mumford--Tate and Grothendieck's Period Conjecture for $M_F(f)$}

We now realize the rational isotypic envelopes $M_{\mathbb{Q}}(f_i, \tau)$ as compatibly presented systems in the sense of~\cite[\S8.1]{OAI-M} (and pure Nori motives in $\mathcal{M}(K_0)$) whenever each form admits a Jacquet--Langlands transfer to a Shimura curve.

\begin{hypothesis}[SC]
For each $1 \le i \le s$, either $d_i = [F_i : \mathbb{Q}]$ is odd, or the local representation of $f_i$ is discrete series at some finite place $\mathfrak{p}_i$ of $F_i$.
\end{hypothesis}

Under Hypothesis~(SC), Appendix~\ref{app:saito} constructs two compatible rational Shimura-curve realizations in $\mathcal{C}_{K_0} \cap \mathcal{M}(K_0)$ over a common finite Galois number field $K_0 \subset k$ containing $\widetilde{F}_1, \dots, \widetilde{F}_s$ and all auxiliary CM points (sharing identical $\ell$-adic realizations by~\cite[Lemma 1]{Sai09}): Saito's general restriction-of-coefficients realization $M_{\mathbb{Q}}^{\mathrm{Saito}}(f_i, \tau)$ for arbitrary weight parity, and the direct even-weight $\operatorname{End}^0(S_u) \otimes \mathbb{Q}(-b)$ realization $M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau)$ equipped with explicit $k$-linear algebraic intertwiners identifying all auxiliary and multiplicity copies above each fixed $(\tau, \iota)$-block. Below we set $M_{\mathbb{Q}}(f_i, \tau) := M_{\mathbb{Q}}^{\mathrm{Saito}}(f_i, \tau)$ in Theorem~\ref{the:6-4}(1) (for arbitrary weight parity) and $M_{\mathbb{Q}}(f_i, \tau) := M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau)$ uniformly throughout the even-weight setting of Theorem~\ref{the:6-4}(2) and Corollary~\ref{cor:6-5}.

Set
\[
M_{\mathrm{Hilb}} := \bigoplus_{i=1}^s \bigoplus_{\tau \in \Sigma_{F_i}} M_{\mathbb{Q}}(f_i, \tau) \;\in\; \mathcal{C}_{K_0} \cap \mathcal{M}(K_0).
\]
For each $f_i$, an embedding $\gamma : F_{f_i} \hookrightarrow k$ for which there exists a finite-order Hecke character $\chi_\gamma$ of $F_i$ with $f_i^\gamma \cong f_i \otimes \chi_\gamma$ (which by Lemma 6.2 descends to $G_{\tau(F_i)}$ before applying strong multiplicity one) satisfies $\omega_{f_i}^\gamma = \omega_{f_i} \chi_\gamma^2$, so by the central-character square-root argument of \S3.3 every value of $\chi_\gamma$ lies in $\mathbb{Q}(\omega_{f_i}) \subset F_{f_i}$ and $\gamma \in \operatorname{Aut}(F_{f_i})$. Thus the inner twists form a finite subgroup $\Gamma_{f_i} \le \operatorname{Aut}(F_{f_i})$ with fixed field $E_{f_i} := F_{f_i}^{\Gamma_{f_i}}$ and twist-class count $[E_{f_i} : \mathbb{Q}]$ even when $F_{f_i} / \mathbb{Q}$ is non-normal.

We say that the collection $\{f_1, \dots, f_s\}$ has \emph{no cross-embedding or cross-form twist equivalences} if $(i, \tau, \iota) \sim (j, \tau', \iota')$ in $\mathcal{I}$ implies $(i, \tau) = (j, \tau')$; for a single form $f$ ($s = 1$), we call this having \emph{no conjugate twists} (excluding $(1, \tau, \iota) \sim (1, \tau', \iota')$ for $\tau \neq \tau'$ across all coefficient embeddings $\iota, \iota'$). We state exact period equality in Theorem 6.4(2) cleanly in the self-dual, inner-twist-free case (covering all rational non-CM Hilbert newforms without conjugate twists and with trivial central character).

\begin{theorem}[{All-prime Mumford--Tate and Grothendieck's Period Conjecture for Hilbert modular motives; Proof of Theorem 4(2)}]\label{the:6-4}
Let $f_1, \dots, f_s$ be non-CM cohomological Hilbert cuspidal newforms satisfying Hypothesis (SC), and let $M_{\mathrm{Hilb}} = \bigoplus_{i=1}^s \bigoplus_{\tau \in \Sigma_{F_i}} M_{\mathbb{Q}}(f_i, \tau)$.
\begin{enumerate}
\item \textnormal{(General lower bound):} At every prime $\ell \ge 2$, $\dim G_\ell^\circ(M_{\mathrm{Hilb}}) = 1 + 3 R_{\mathrm{Hilb}}$, and
\[
\operatorname{trdeg}_k k\bigl(P_{M_{\mathrm{Hilb}}}\bigr) \;\ge\; 1 + 3 R_{\mathrm{Hilb}}.
\]
\item \textnormal{(Exact Mumford--Tate and Grothendieck Period Conjecture):} Assume in addition that each $f_i$ has trivial central character ($\omega_{f_i} = 1$, hence $f_i$ is self-dual and weights $k_{i,\tau}$ are even) and trivial inner-twist group ($\Gamma_{f_i} = \{1\}$, automatic whenever $F_{f_i} = \mathbb{Q}$), and that $\{f_i\}$ has no cross-embedding or cross-form twist equivalences (so $R_{\mathrm{Hilb}} = \sum_{i=1}^s d_i [F_{f_i} : \mathbb{Q}]$). Then for every prime $\ell \ge 2$,
\[
\begin{aligned}
G_\ell^\circ(M_{\mathrm{Hilb}}) &\;=\; \operatorname{MT}(M_{\mathrm{Hilb}})_{\mathbb{Q}_\ell}, \\
\operatorname{trdeg}_k k\bigl(P_{M_{\mathrm{Hilb}}}\bigr) &\;=\; \dim G_{\mathrm{mot},k}(M_{\mathrm{Hilb}}) \;=\; \dim \operatorname{MT}(M_{\mathrm{Hilb}}) \;=\; 1 + 3 \sum_{i=1}^s d_i [F_{f_i} : \mathbb{Q}],
\end{aligned}
\]
  where $G_{\mathrm{mot},k}(M_{\mathrm{Hilb}})$ denotes the Nori motivic Galois group over $k$.

\end{enumerate}
\end{theorem}
\begin{proof}
For part (1), by Theorem 6.3 we have $\dim G_\ell^\circ(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1)) = 1 + 3 R_{\mathrm{Hilb}}$ at every prime $\ell \ge 2$. Because $\det(\rho_{\alpha_1,\ell}) = \chi_{\mathrm{cyc},\ell}^{-w_1} \omega_1$ ($w_1 \ge 1$), the projection $G_\ell^\circ(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1)) \to G_\ell^\circ(M_{\mathrm{Hilb}})$ has finite central kernel contained in $\mu_{w_1}$, so $\dim G_\ell^\circ(M_{\mathrm{Hilb}}) = 1 + 3 R_{\mathrm{Hilb}}$ for every prime $\ell \ge 2$. Applying~\cite[Theorem 7.3]{OAI-M} directly to the underlying rational presentation $M_{\mathrm{Hilb}} \in \mathcal{C}_{K_0}$ immediately yields $\operatorname{trdeg}_k k(P_{M_{\mathrm{Hilb}}}) \ge \dim G_2^\circ(M_{\mathrm{Hilb}}) = 1 + 3 R_{\mathrm{Hilb}}$ (requiring no de Rham determinant relation in the non-self-dual case).

For part (2), work with the rational system $U := M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1) \in \mathcal{C}_{K_0}$ (using the direct even-weight realization $M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau)$ of Appendix~\ref{app:saito}) and exhibit an algebraic subgroup $G_{\mathrm{alg}} \subseteq \mathrm{GL}(U_B)_k$ cut out by explicit motivic correspondences in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$ whose identity component has dimension $1 + 3 \sum_{i=1}^s d_i [F_{f_i} : \mathbb{Q}] = 1 + 3 R_{\mathrm{Hilb}}$. For each fixed pair $(i, \tau)$:
\begin{itemize}
\item Extending coefficients to $k$, the quaternionic matrix units, PEL polarization negative-transpose maps on $\operatorname{End}^0$, and finite-level Hecke matrix units constructed above supply explicit $k$-linear motivic isomorphisms in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$ identifying all auxiliary and multiplicity copies above each fixed $(\tau, \iota)$-block $V(f_i, \tau, \iota)$, restricting $G_{\mathrm{alg}}$ on $M_{\mathbb{Q}}(f_i, \tau) \otimes_{\mathbb{Q}} k$ to $\prod_{\iota \in \operatorname{Hom}(F_{f_i}, k)} \mathrm{GL}_2$ (acting diagonally on repeated copies).
\item Because $\omega_{f_i} = 1$, $f_i$ is self-dual ($f_i^\vee = f_i$), and the trace pairings on $\operatorname{End}^0(S_u)$ together with the Poincar\'e cup product on $H^1(M_{K_{i,\tau}}, \dots)$ and the $\mathbb{Q}(-b)$ twist yield a nondegenerate rational pairing on the self-dual isotype into $\mathbb{Q}(-1 - 2b) = \mathbb{Q}(-w_i)$. Extending coefficients to $k$ and transporting a nonzero paired line via $k$-linear Hecke matrix units (as in Proposition 2.3(2)) yields a nonzero compatible bilinear pairing $V(f_i, \tau, \iota) \times V(f_i, \tau, \iota) \to k(-w_i)$ in $\mathcal{C}_{K_0} \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$, which is automatically alternating and nondegenerate by uniqueness of the $\mathrm{SL}_2$-invariant bilinear form on $\rho_{f_i,\iota,\ell}^\tau$ (Proposition 6.1). This forces the determinant of every $(i, \tau, \iota)$-block to equal $s^{w_i}$ for the single Tate multiplier $s \in \mathbb{G}_m$.

\end{itemize}
These algebraic correspondences (cup products, finite \'etale push-pull Hecke operators, compatible images, and Tate twists) cut out an algebraic subgroup $G_{\mathrm{alg}} \subseteq \mathrm{GL}(U_B)_k$ with $G_{\mathrm{alg}}^\circ \cong H_{\mathrm{Hilb}}$ of dimension $1 + 3 R_{\mathrm{Hilb}}$, preserve Hodge tensors, and induce genuine morphisms in both $\mathcal{C}_{K_0} \otimes_{\mathbb{Q}} k$ and Nori's category $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$~\cite{HMS17}, yielding $\operatorname{MT}(U)_k \subseteq G_{\mathrm{mot},k}(U)^\circ \times_{\mathbb{Q}} k \subseteq G_{\mathrm{alg}}^\circ$. Because every correspondence defining $G_{\mathrm{alg}}$ is $G_{K_0}$-equivariant in every $\ell$-adic realization, fixing an embedding $k \hookrightarrow \overline{\mathbb{Q}}_\ell$ gives $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} \subseteq (G_{\mathrm{alg}}^\circ)_{\overline{\mathbb{Q}}_\ell}$ inside $\mathrm{GL}(U_B)_{\overline{\mathbb{Q}}_\ell}$, and equal dimension $1 + 3 R_{\mathrm{Hilb}}$ (Theorem 6.3) forces exact subgroup equality $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} = (G_{\mathrm{alg}}^\circ)_{\overline{\mathbb{Q}}_\ell}$ for every prime $\ell \ge 2$ (in particular $G_{\mathrm{alg}}^\circ$ descends to the connected reductive rational dyadic group $\mathbf{G}_2(U) \subset \mathrm{GL}(U_B)$ satisfying $\operatorname{MT}(U) \subseteq \mathbf{G}_2(U)$ and $\mathbf{G}_2(U)_{\mathbb{Q}_\ell} = G_\ell^\circ(U)$ for every $\ell \ge 2$). By Proposition 2.4(3) (applied to the rational system $U$ which explicitly includes $\mathbb{Q}(-1)$, with every simple ideal $\mathfrak{sl}_2$ seeing a noncentral Hodge cocharacter since the two Hodge--Tate indices at every $\tau$ are distinct, and the Tate quotient $\mathbb{G}_m$ nontrivial since $w_i \ge 1$), normality forces $\operatorname{MT}(U) = \mathbf{G}_2(U)$, whence $G_\ell^\circ(M_{\mathrm{Hilb}}) = \operatorname{MT}(M_{\mathrm{Hilb}})_{\mathbb{Q}_\ell}$ for every prime $\ell \ge 2$ (forgetting $\mathbb{Q}(-1)$ has finite central kernel). Finally, the Nori period-torsor upper bound gives
\[
\dim G_{\mathrm{alg}}^\circ \;=\; \dim G_2^\circ(U) \;\le\; \operatorname{trdeg}_k k(P_U) \;\le\; \dim G_{\mathrm{mot},k}(U) \;\le\; \dim G_{\mathrm{alg}}^\circ,
\]
and forgetting $\mathbb{Q}(-1)$ preserves transcendence degree (since $t^{w_1} \in k(P_{M_{\mathrm{Hilb}}})$ via the algebraic determinant pairing in this self-dual case) and group dimension, establishing every equality in (2).
\end{proof}

\begin{corollary}[{Fundamental period independence for Hilbert motives under Hypothesis (SC)}]\label{cor:6-5}
Let $f$ be a rational ($F_f = \mathbb{Q}$) non-CM cohomological Hilbert cuspidal newform with trivial central character over a totally real field $F$ of degree $d \ge 2$ satisfying Hypothesis (SC), and assume $f$ has no conjugate twists. For each $\tau \in \Sigma_F$, equipping $H^1_B(M_{K_\tau}(\mathbb{C}), \mathcal{F}^{(\mathbf{k})})$ with the real Betti involution $F_\infty$ coming from the canonical real model of the Shimura curve $M_{K_\tau}$ and its coefficient system over $\tau(F) \subset \mathbb{R}$ (prior to transporting the copy to the auxiliary non-real CM base field $K_0$), define the periods $c^\pm(M(f, \tau))$ explicitly via a $k$-rational $F_\infty$-eigenbasis on a single $2$-dimensional $f$-block $V(f, \tau)$ of $H^1_B(M_{K_\tau}(\mathbb{C}), \mathcal{F}^{(\mathbf{k})})$ (independent of the choice of copy up to $k^\times$; note that $M_{\mathbb{Q}}(f, \tau)$ itself is constructed over $K_0$, while the real model of the curve coefficient system supplies $F_\infty$). Then the period field of $M_{\mathrm{Hilb}} = \bigoplus_{\tau \in \Sigma_F} M_{\mathbb{Q}}(f, \tau)$ has exact transcendence degree $1 + 3d$ over $k$, and the $2d + 1$ fundamental periods
\[
\pi,\quad c^+\bigl(M(f, \tau)\bigr),\quad c^-\bigl(M(f, \tau)\bigr) \qquad (\tau \in \Sigma_F)
\]
are algebraically independent over $k$.

\end{corollary}
\begin{proof}
By Theorem 6.4(2), $G_2^\circ(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1)) \cong \{(s, (g_\tau)_\tau) \in \mathbb{G}_m \times \prod_{\tau \in \Sigma_F} \mathrm{GL}_2 : \det(g_\tau) = s^w\}$ of dimension $1 + 3d$. For each $\tau \in \Sigma_F$, on the canonical real model of $M_{K_\tau}$ over $\tau(F) \subset \mathbb{R}$, the real Betti involution $F_\infty$ commutes with the Hecke operators (which are defined over $\tau(F)$) and acts on the $2$-dimensional pure weight-$w$ Hodge structure $V(f, \tau) = H^{w,0} \oplus H^{0,w}$ (with $w = \kappa - 1 \ge 1$ odd) by exchanging the $1$-dimensional subspaces $H^{w,0}$ and $H^{0,w}$; hence $F_\infty$ has trace $0$ and eigenvalues $+1$ and $-1$ (one $+1$ line and one $-1$ line, matching $\det(\rho_{f,\ell}^\tau(c)) = (-1)^w = -1$). Transporting a $k$-rational $F_\infty$-eigenbasis to the corresponding copy in $M_{\mathbb{Q}}^{\mathrm{even}}(f, \tau)_B \otimes k$ via the algebraic intertwiners of Appendix~\ref{app:saito} yields a $k$-rational eigenbasis with one line of each sign, and we write the inverse comparison matrix $P_\tau = c_{V(f, \tau)}^{-1} = \begin{pmatrix} a_\tau & b_\tau \\ c_\tau & d_\tau \end{pmatrix}$ in this algebraic eigenbasis and a Hodge-adapted algebraic de Rham basis (with $\det P_\tau \sim t^w$). Under Deligne's convention (cf. \S4.2), the last row of $P_\tau^{-1}$ gives $c^+(M(f, \tau)) \sim t^{-w} c_\tau$ and $c^-(M(f, \tau)) \sim t^{-w} a_\tau$, where $v_\tau := (a_\tau, c_\tau)^\top \in \mathbb{C}^2 \setminus \{0\}$ is the top holomorphic column of $P_\tau$. Under $H_{\mathrm{Hilb}}(\mathbb{C})$, the orbit of $(t, (v_\tau)_{\tau \in \Sigma_F})$ is $\mathbb{C}^\times \times (\mathbb{C}^2 \setminus \{0\})^d$ of dimension $2d + 1$ (valid in any such algebraic eigenbasis). Since multiplying by $t^{-w}$ preserves algebraic independence over $k(\pi)$,~\cite[Theorem 7.3]{OAI-M} (applied to the rational system $M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1)$) proves the claim.
\end{proof}

\subsection{All-Degree Asai Motives, Exact Real-Quadratic Equality, Signed Shimura Periods, Hilbert $L$-Value Effectiveness, and All-Degree Dyadic Mumford--Tate}

When $d = [F : \mathbb{Q}]$ is even and $f$ has no discrete-series finite place (for instance, level $1$ over a real quadratic field), no Shimura curve realization of $M_F(f)$ is available. Nevertheless, the Asai motive $\operatorname{As}_{\mathbb{Q}}(f)$ always exists geometrically in the interior cohomology $H^d_!(Y_F(M), \mathcal{L}_{\mathbf{k}})$ of the Hilbert modular Kuga--Sato variety for every degree $d \ge 2$ and every level $\mathfrak{n}$.

Appendix~\ref{app:pel} carries out the explicit PEL full-determinant descent from $Y_F^*(M)$ to $Y_F(M)$ via canonical Galois-equivariant grouped-wedge weight projectors (with central level units $x \equiv 1 \pmod{M}$ satisfying $N_{F/\mathbb{Q}}(x) = +1$ for $M \ge 3$), cutting out the genuine rational Asai motive $\operatorname{As}_{\mathbb{Q}}(f) \in \mathcal{C}_{\mathbb{Q}} \cap \mathcal{M}(\mathbb{Q})$ of pure weight $W_{\mathrm{As}} = \sum_{\tau} (k_\tau - 1)$ and $\mathbb{Q}$-dimension $2^d [F_f : \mathbb{Q}]$, whose $\ell$-adic restriction to $G_{\widetilde{F}}$ decomposes as in~\eqref{eq:asai-decomp} with Hodge--Tate indices equal to the $2^d$ subset sums $\sum_{\tau \in S} (k_{\iota,\tau} - 1)$ ($S \subseteq \Sigma_F$) on each $\iota$-block. Let $r_{\operatorname{As}}(f) := |(\Sigma_F \times \operatorname{Hom}(F_f, k)) / \sim|$ denote the number of twist-equivalence classes for $f$ (so $r_{\operatorname{As}}(f) = d$ for a rational non-CM form without conjugate twists, and $r_{\operatorname{As}}(f) = d [E_f : \mathbb{Q}]$ whenever $f$ has no conjugate twists).

\begin{theorem}[{All-degree Asai monodromy and exact real-quadratic period conjecture; Proof of Theorem 4(3), part I}]\label{the:6-6}
Let $f$ be a non-CM cohomological Hilbert cuspidal newform over a totally real field $F$ of arbitrary degree $d \ge 2$ and arbitrary level $\mathfrak{n}$ (including level $1$).
\begin{enumerate}
\item \textnormal{(All degrees $d \ge 2$):} For every prime $\ell \ge 2$,
\[
\dim G_\ell^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; 1 + 3 r_{\operatorname{As}}(f), \qquad
   \operatorname{trdeg}_k k\bigl(P_{\operatorname{As}_{\mathbb{Q}}(f)}\bigr) \;\ge\; 1 + 3 r_{\operatorname{As}}(f).
\]
\item \textnormal{(Exact Mumford--Tate and Grothendieck Period Conjecture for real quadratic fields, $d = 2$):} Suppose $d = 2$ and $f$ has no conjugate twists (so $r_{\operatorname{As}}(f) = 2 [E_f : \mathbb{Q}]$; note this excludes not only base changes from $\mathbb{Q}$ but also character twists of base changes). Then for every prime $\ell \ge 2$,
\[
\begin{aligned}
G_\ell^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) &\;=\; \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr)_{\mathbb{Q}_\ell}, \\
\operatorname{trdeg}_k k\bigl(P_{\operatorname{As}_{\mathbb{Q}}(f)}\bigr) &\;=\; \dim G_{\mathrm{mot},k}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; \dim \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; 1 + 6 [E_f : \mathbb{Q}].
\end{aligned}
\]
  In particular, for every rational ($F_f = \mathbb{Q}$) non-CM Hilbert cuspidal newform $f$ without conjugate twists over a real quadratic field $F$ (arbitrary level, including level $1$), $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) = 7$.

\end{enumerate}
\end{theorem}
\begin{proof}
For part (1), by Theorem 6.3 the connected Zariski closure of $G_{\widetilde{F}}$ on the auxiliary rank-$2$ system is the central fiber product $H_{\mathrm{Hilb}} = \{(s, g_1, \dots, g_{r_{\operatorname{As}}(f)}) \in \mathbb{G}_m \times \prod_{j=1}^{r_{\operatorname{As}}(f)} \mathrm{GL}_2 : \det(g_j) = s^{w(\alpha_j)}\}$ of dimension $1 + 3 r_{\operatorname{As}}(f)$ (with $s$ the inverse cyclotomic coordinate $\chi_{\mathrm{cyc},\ell}^{-1}$ and $w(\alpha_j) = w = k_0 - 1$), and by~\eqref{eq:asai-decomp} the group $G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f))$ is its image under the representation
\[
\Phi : H_{\mathrm{Hilb}} \longrightarrow \prod_{\iota \in \operatorname{Hom}(F_f, \overline{\mathbb{Q}}_\ell)} \mathrm{GL}\Bigl(\bigotimes_{\tau \in \Sigma_F} V_{\tau,\iota}\Bigr), \qquad
\Phi_\iota(s, g_1, \dots, g_{r_{\operatorname{As}}(f)}) \;:=\; s^{-\sum_{\tau \in \Sigma_F} r_\tau} \bigotimes_{\tau \in \Sigma_F} g_{j(\tau,\iota)},
\]
where $j(\tau,\iota)$ is the twist-class index of $(1, \tau, \iota)$ and $r_\tau = (k_0 - k_\tau)/2$ (so $\sum_\tau r_\tau$ is independent of $\iota$). Each simple factor $\mathrm{SL}_2^{(j)}$ acts on at least one $\iota$-summand via a positive tensor power $\mathrm{Std}_2^{\otimes m_j}$ ($m_j \ge 1$), whose Lie algebra representation is faithful (since $\operatorname{Sym}^{m_j}(\mathrm{Std}_2)$ is a nontrivial irreducible constituent). On the center $\mathbb{G}_m$, since $\det(g_{j(\tau,\iota)}) = s^w$ and $dw - 2\sum_\tau r_\tau = \sum_\tau (k_\tau - 1) = W_{\mathrm{As}}$, the determinant of $\Phi_\iota$ on the $2^d$-dimensional $\iota$-summand is
\[
\det\bigl(\Phi_\iota(s, g_1, \dots, g_{r_{\operatorname{As}}(f)})\bigr) \;=\; s^{-2^d \sum_\tau r_\tau} \cdot s^{2^{d-1} d w} \;=\; s^{2^{d-1} W_{\mathrm{As}}} \;=\; \chi_{\mathrm{cyc},\ell}^{-2^{d-1} W_{\mathrm{As}}},
\]
which is nontrivial because $W_{\mathrm{As}} \ge d \ge 2$. Hence $\ker(\Phi)$ is finite (central), giving $\dim G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \dim H_{\mathrm{Hilb}} = 1 + 3 r_{\operatorname{As}}(f)$. Applying~\cite[Theorem 7.3]{OAI-M} yields $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) \ge 1 + 3 r_{\operatorname{As}}(f)$. The exact same Lie-injectivity argument proves the multi-form Asai monodromy assertion in Theorem 4(1) for $\bigoplus_{i=1}^s \operatorname{As}_{\mathbb{Q}}(f_i)$: each of the $R_{\mathrm{Hilb}}$ twist classes $\alpha_j$ in Theorem 6.3 occurs in at least one $(i, \iota)$-block with positive tensor multiplicity $m_j \ge 1$, so the derived subgroup of $G_\ell^\circ(\bigoplus_{i=1}^s \operatorname{As}_{\mathbb{Q}}(f_i))$ is a finite-kernel central image of $\prod_{j=1}^{R_{\mathrm{Hilb}}} \mathrm{SL}_2$, the determinant on each block is a positive power of the inverse cyclotomic character $\chi_{\mathrm{cyc},\ell}^{-1}$ on the connected group, and $\dim G_\ell^\circ(\bigoplus_{i=1}^s \operatorname{As}_{\mathbb{Q}}(f_i)) = 1 + 3 R_{\mathrm{Hilb}}$ at every prime $\ell \ge 2$.

For part (2), let $d = 2$ and assume $f$ has no conjugate twists, so each $4$-dimensional $\iota$-block $V_\iota$ of $\operatorname{As}_{\mathbb{Q}}(f)$ is the external tensor product $V_{1,\iota} \boxtimes V_{2,\iota}$ of two non-twist-equivalent rank-$2$ representations. Enlarge the neat level $M$ so that it is divisible by $\mathfrak{n}$ and by the conductors of $\omega_f$ and of all inner-twist characters $\chi_\gamma$ ($\gamma \in \Gamma_f$), and pass to a finite abelian base field $L / \mathbb{Q}$ inside $k$ over which all geometric connected components of the full-determinant Hilbert modular surface $Y_F(M)$ are defined. On $Y_F(M)_L$, Poincar\'e duality on $H^2_!(Y_F(M)_L, \mathcal{L}_{k_1, k_2})$ combined with the fiberwise symplectic polarizations on the PEL covers and normalized trace on descent pairs the $f$-isotypic component with the dual $f^\vee$-isotypic component; its parity sign is $(-1)^2 \cdot (-1)^{k_1 - 2} (-1)^{k_2 - 2} = (-1)^{k_1 + k_2} = +1$ since $k_1 \equiv k_2 \pmod{2}$. Forming the $k$-linear combination of rational component projectors $\tau_{\omega_f} := \sum_a \omega_f(a)\,\mathrm{pr}_{C_a}$ on $\pi_0(Y_F(M)_L)$ in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(L) \otimes_{\mathbb{Q}} k$ (separating base field $L$ from coefficient field $k$, exactly as in Proposition 2.3) together with $k$-linear Hecke matrix units transports the dual isotype back to $f$ and yields a nonzero compatible bilinear pairing $B_\iota : V_\iota \otimes V_\iota \to k(-W_{\mathrm{As}})$ on each $4$-dimensional $\iota$-block. Because $V_{1,\iota} \boxtimes V_{2,\iota}$ is irreducible under $\mathrm{SL}_2 \times \mathrm{SL}_2$ and admits a unique invariant bilinear form up to scalars (the tensor product of the two skew forms, which is nondegenerate and symmetric), arithmetic density forces $B_\iota$ to be a nondegenerate algebraic orthogonal pairing on $V_\iota$. Thus the algebraic group on each $V_\iota$ lies in the orthogonal similitude group $\mathrm{GO}(V_\iota, B_\iota) \cong \mathrm{GO}_4$ with similitude multiplier equal to the common Tate power $s^{W_{\mathrm{As}}}$, so its identity component lies in $\mathrm{GSO}(V_\iota, B_\iota) = \mathrm{GO}_4^\circ \cong \mathbb{G}_m \cdot (\mathrm{SL}_2 \times \mathrm{SL}_2)/\mu_2$ (of dimension $1 + 6 = 7$). Moreover, each inner twist $\gamma \in \Gamma_f$ is realized in $\mathcal{C}_L \otimes_{\mathbb{Q}} k$ and $\mathcal{M}(L) \otimes_{\mathbb{Q}} k$ by the $k$-linear component-character endomorphism $\tau_{\chi_\gamma} = \sum_a \chi_\gamma(a)\,\mathrm{pr}_{C_a}$ on $\pi_0(Y_F(M)_L)$ together with $k$-linear Hecke matrix units, identifying all blocks $V_\iota$ within each $\Gamma_f$-orbit on $\operatorname{Hom}(F_f, k)$. Picking one representative orthogonal block $(V_a, B_a)$ ($1 \le a \le [E_f : \mathbb{Q}]$) per inner-twist orbit, the algebraic correspondences cut out a subgroup $G_{\mathrm{alg}} \subseteq \mathrm{GL}(U_B)_k$ (for $U := \operatorname{As}_{\mathbb{Q}}(f) \oplus \mathbb{Q}(-1)$) whose identity component $G_{\mathrm{alg}}^\circ$ lies in $\{(s, (g_a)_{a=1}^{[E_f:\mathbb{Q}]}) \in \mathbb{G}_m \times \prod_{a=1}^{[E_f:\mathbb{Q}]} \mathrm{GSO}(V_a, B_a) : \operatorname{sim}_{B_a}(g_a) = s^{W_{\mathrm{As}}}\}$, which is connected with derived subgroup $\prod_{a=1}^{[E_f:\mathbb{Q}]} \mathrm{SO}_4$ and exact dimension $1 + 6[E_f : \mathbb{Q}] = 1 + 3 r_{\operatorname{As}}(f) = \dim G_\ell^\circ(U)$ ($\forall\, \ell \ge 2$). Because every correspondence defining $G_{\mathrm{alg}}$ is $G_L$-equivariant in every $\ell$-adic realization, fixing an embedding $k \hookrightarrow \overline{\mathbb{Q}}_\ell$ yields $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} \subseteq (G_{\mathrm{alg}}^\circ)_{\overline{\mathbb{Q}}_\ell}$, and equal dimension forces exact subgroup equality $G_\ell^\circ(U)_{\overline{\mathbb{Q}}_\ell} = (G_{\mathrm{alg}}^\circ)_{\overline{\mathbb{Q}}_\ell}$ for every $\ell \ge 2$ (so $G_{\mathrm{alg}}^\circ$ descends to the connected reductive rational dyadic group $\mathbf{G}_2(U) \subset \mathrm{GL}(U_B)$ with $\operatorname{MT}(U) \subseteq \mathbf{G}_2(U)$). By Proposition 2.4(3) applied to $U = \operatorname{As}_{\mathbb{Q}}(f) \oplus \mathbb{Q}(-1)$ (note that the Hodge cocharacter sees both simple $\mathfrak{sl}_2$-ideals of $\mathfrak{so}_4$ nontrivially---otherwise every Hodge--Tate index of $V_{1,\iota} \boxtimes V_{2,\iota}$ would occur with even multiplicity, contradicting the unique extremal indices $0$ and $W_{\mathrm{As}}$---and the Tate quotient $\mathbb{G}_m$ is nontrivial since $W_{\mathrm{As}} \ge 2$) together with the Nori period-torsor upper bound (forgetting $\mathbb{Q}(-1)$ has finite central kernel), we conclude $G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_\ell}$ for all $\ell \ge 2$ and $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) = \dim G_{\mathrm{mot},k}(\operatorname{As}_{\mathbb{Q}}(f)) = \dim \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f)) = 1 + 6 [E_f : \mathbb{Q}]$.
\end{proof}

Even for arbitrary even degree $d \ge 4$ and level $1$ (with no Hypothesis (SC)), projective Borel-orbit closure combines with Yoshida's factorization theorem~\cite[Main Theorem]{Yos95} (announced in~\cite[Main Theorem (1)]{Yos94b}) and the Eichler--Shimura period bridge of Barrera Salazar--Williams~\cite[Proposition 3.7, Theorems 4.6 and 5.7]{BSW17} to resolve Shimura's signed periods, affine-basis critical Hilbert $L$-values, Hilbert critical $L$-value effectiveness, and exact Wan volume degrees across all degrees $d \ge 2$ uniformly.

\begin{theorem}[{All-degree signed Shimura period equality, affine-basis critical Hilbert $L$-values, and exact Wan volume degrees; Proof of Theorem 4(3), part II}]\label{the:6-7}
Let $f$ be a non-CM cohomological Hilbert cuspidal newform over a totally real field $F$ of arbitrary degree $d \ge 2$ and arbitrary level $\mathfrak{n}$ (including even $d$ at level $1$), with cohomological weight $\mathbf{k} = (k_\tau \ge 2)$ (parallel or non-parallel) and coefficient field $F_f$. Fix a coefficient embedding $\iota : F_f \hookrightarrow k$ such that the $d$ real-embedding conjugates $\{(1, \tau, \iota)\}_{\tau \in \Sigma_F}$ lie in pairwise distinct twist classes (automatic when $f$ has no conjugate twists). Let $V_\iota$ be the $2^d$-dimensional $\iota$-block of the rational Asai motive $\operatorname{As}_{\mathbb{Q}}(f)$, let $\omega_{f,\iota}^{\mathrm{alg}} \in F^{W_{\mathrm{As}}} V_{\iota,\mathrm{dR}}$ be a nonzero $k$-rational algebraic holomorphic top form, and let $\{\alpha_\varepsilon\}_{\varepsilon \in \{\pm 1\}^{\Sigma_F}}$ denote its coordinates in a $k$-rational Betti basis of $V_{\iota,B}$ adapted to the partial complex conjugations on the newvector line of $H^d_!(Y_F(M), \mathcal{L}_{\mathbf{k}})$.
\begin{enumerate}
\item \textnormal{(All-degree Borel-orbit lower bound for arbitrary weights $k_\tau \ge 2$ and arbitrary $F_f$):}
\[
\operatorname{trdeg}_k k\bigl(\pi,\; \{\alpha_\varepsilon\}_{\varepsilon \in \{\pm 1\}^{\Sigma_F}}\bigr) \;\ge\; d + 2.
\]
\item \textnormal{(Exact Wan volume degree of linear holomorphic Asai periods in all weights):} For every nonzero $k$-rational Betti functional $\lambda \in V_{\iota,B}^\vee$ such that $\alpha := \lambda(c_{\operatorname{As}}^{-1} \omega_{f,\iota}^{\mathrm{alg}}) \neq 0$, $\alpha$ is an effective Kontsevich--Zagier period with exact Wan semialgebraic volume degree
\[
\deg_{\mathrm{Wan}}(\alpha) \;=\; 1 + W_{\mathrm{As}} \;=\; 1 + \sum_{\tau \in \Sigma_F} (k_\tau - 1).
\]
\item \textnormal{(Exact transcendence degree $d + 2$ for $\pi$ and Shimura's signed periods, affine-basis critical $L$-value independence, and effectiveness threshold for rational forms of weight $\ge 3$):} Assume now that $F_f = \mathbb{Q}$, $f$ has no conjugate twists, and $k_\tau \ge 3$ for all $\tau$ (which automatically forces parallel even weight $k_\tau \equiv \kappa \ge 4$ and $\omega_f = 1$, with no Hypothesis (SC) required). Let $L(f \otimes \chi, s)$ denote the primitive finite $L$-function in motivic normalization (corresponding to $s_{\mathrm{unit}} = s - (\kappa - 1)/2$ in unitary normalization), and let $\{u(\varepsilon, f)\}_{\varepsilon \in \{\pm 1\}^{\Sigma_F}}$ denote Shimura's $2^d$ signed periods~\cite{Shi78,Shi88}. Let $\delta \in \{\pm 1\}^{\Sigma_F}$ denote the fixed sign-conversion tuple relating Shimura's signature label $\varepsilon(\chi, m) = ((-1)^m \chi_\tau(-1))_\tau$ to the Betti partial-involution eigenlabel on $V_{\iota,B}$ (explicitly $\delta = (-1, \dots, -1)$ for the $j = m - 1$ shift of~\cite{BSW17} under the standard partial-involution sign convention). Then:
\begin{itemize}
\item $\alpha_{\delta \varepsilon} \sim t^{d(\kappa - 1)} u(\varepsilon, f)$ for every $\varepsilon \in \{\pm 1\}^{\Sigma_F}$, and
\[
\operatorname{trdeg}_k k\bigl(\pi,\; \{u(\varepsilon, f)\}_{\varepsilon \in \{\pm 1\}^{\Sigma_F}}\bigr) \;=\; d + 2.
\]
\item For every choice of $d + 1$ signatures $\varepsilon_0, \dots, \varepsilon_d \in \{\pm 1\}^{\Sigma_F}$ forming an $\mathbb{F}_2$-affine basis of $\{\pm 1\}^{\Sigma_F}$ (i.e. $\{\varepsilon_j \varepsilon_0^{-1}\}_{j=1}^d$ is an $\mathbb{F}_2$-basis), the $d + 2$ numbers $\pi, u(\varepsilon_0, f), \dots, u(\varepsilon_d, f)$ are algebraically independent over $k$. In particular, for any finite-order Hecke characters $\chi_0, \dots, \chi_d$ of $F$ and critical integers $m_0, \dots, m_d \in \{1, \dots, \kappa - 1\}$ with $L(f \otimes \chi_j, m_j) \neq 0$ whose sign tuples $\varepsilon(\chi_j, m_j) := ((-1)^{m_j} \chi_{j,\tau}(-1))_{\tau \in \Sigma_F}$ equal $\varepsilon_j$ (for instance, taking $m_j = \kappa - 1$, where nonvanishing is automatic for every $\chi_j$), the $d + 2$ numbers consisting of $\pi$ and the $d + 1$ primitive twisted $L$-values $L(f \otimes \chi_0, m_0), \dots, L(f \otimes \chi_d, m_d)$ are algebraically independent over $k$.
\item For every finite-order Hecke character $\chi$ of $F$ and every critical integer $m \in \{1, \dots, \kappa - 1\}$ with $L(f \otimes \chi, m) \neq 0$:
\[
L(f \otimes \chi, m) \;\sim\; t^{d(m - \kappa + 1)} \alpha_{\delta \varepsilon(\chi, m)}.
\]
  Hence every nonzero $L(f \otimes \chi, m)$ with $1 \le m \le \kappa - 2$ lies outside $\mathcal{P}$, whereas $L(f \otimes \chi, \kappa - 1) \in \mathcal{P}$ (automatically nonzero) has exact Wan semialgebraic volume degree $\deg_{\mathrm{Wan}}(L(f \otimes \chi, \kappa - 1)) = 1 + d(\kappa - 1)$.

\end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
Apply~\cite[Theorem 7.3]{OAI-M} to the underlying rational ambient system $U := \operatorname{As}_{\mathbb{Q}}(f) \oplus \mathbb{Q}(-1)$ and project to the $k$-coefficient block $V := V_{\iota,B} \otimes_k \mathbb{C} \cong \bigotimes_{\tau \in \Sigma_F} \mathbb{C}^2$ (where by Theorem 6.3 and the distinctness of twist classes among $\{(1, \tau, \iota)\}_\tau$, the projection $G$ of $G_2^\circ(U)$ onto $\mathrm{GL}(V) \times \mathbb{G}_m$ has derived subgroup $G^{\mathrm{der}} = (\prod_{\tau \in \Sigma_F} \mathrm{SL}_2) / Z_0$ acting irreducibly on $V$ and trivially on $\mathbb{Q}(-1)$, while surjecting onto $\mathbb{G}_m$ on $\mathbb{Q}(-1)$). Let $v := c_{\operatorname{As}}^{-1}(\omega_{f,\iota}^{\mathrm{alg}}) \in V \setminus \{0\}$ be the top holomorphic column.

For part (1), consider the projective orbit $G^{\mathrm{der}}(\mathbb{C}) \cdot [v] \subseteq \mathbb{P}(V)$. Since $V$ is an irreducible representation of the connected semisimple group $G^{\mathrm{der}}(\mathbb{C})$, its projective orbit closure $\overline{G^{\mathrm{der}}(\mathbb{C}) \cdot [v]}$ contains a unique closed $G^{\mathrm{der}}(\mathbb{C})$-orbit, namely the Borel highest-weight orbit---the Segre variety $(\mathbb{P}^1)^d \subset \mathbb{P}(V)$ of projective dimension $d$.
\begin{itemize}
\item If $G^{\mathrm{der}}(\mathbb{C}) \cdot [v]$ is closed, then $v$ is a nonzero pure tensor $v_1 \otimes \cdots \otimes v_d$ ($v_\tau \in \mathbb{C}^2 \setminus \{0\}$). Because $\mathrm{SL}_2(\mathbb{C})$ acts transitively on $\mathbb{C}^2 \setminus \{0\}$, the affine orbit $G^{\mathrm{der}}(\mathbb{C}) \cdot v$ is the entire punctured Segre cone, which has affine dimension $d + 1$.
\item If $G^{\mathrm{der}}(\mathbb{C}) \cdot [v]$ is not closed, its boundary contains $(\mathbb{P}^1)^d$ of dimension $d$, whence $\dim(G^{\mathrm{der}}(\mathbb{C}) \cdot [v]) \ge d + 1$, and therefore $\dim(G^{\mathrm{der}}(\mathbb{C}) \cdot v) \ge d + 1$.

\end{itemize}
In both cases, $\dim(G^{\mathrm{der}}(\mathbb{C}) \cdot v) \ge d + 1$. Since $G(\mathbb{C})$ maps surjectively onto $\mathbb{C}^\times$ on the Tate coordinate $t = 2\pi i$ with fiber containing $G^{\mathrm{der}}(\mathbb{C}) \cdot v$, the joint orbit $G(\mathbb{C}) \cdot (t, v)$ has dimension at least $1 + (d + 1) = d + 2$. By~\cite[Theorem 7.3]{OAI-M}, $\operatorname{trdeg}_k k(\pi, \{\alpha_\varepsilon\}_\varepsilon) \ge d + 2$.

For part (2), let $\alpha = \lambda(v) \neq 0$, and suppose $\alpha$ has Wan degree at most $m$. By Lemma 5.2 (translation test) applied to the surjective projection from the joint connected dyadic group $J$ onto $G_{\mathrm{As}} := G_2^\circ(\operatorname{As}_{\mathbb{Q}}(f))$, the pullback of the regular function $g \mapsto \lambda(g v) \in \mathbb{C}[G_{\mathrm{As}}]$ to $\mathbb{C}[J]$ generates under right translation a nonzero quotient of the irreducible $G_{\mathrm{As}}$-representation $V$ (with no decomposability assumption required), whose simultaneous Hodge--Tate / Sen indices have exact extremes $0$ and $W_{\mathrm{As}}$. Lemma 5.2 forces $W_{\mathrm{As}} \le m - 1$, i.e., $\deg_{\mathrm{Wan}}(\alpha) \ge 1 + W_{\mathrm{As}}$.

Conversely, pull the class to the finite PEL covers above. The normalized trace splits pullback, so periods downstairs are algebraic linear combinations of periods on those covers. On each chart the polarization identifies the determinant factors with Tate lines that cancel the compensating twist. Thus the normalized system occurs in the cohomology of the smaller fiber power with one relative first cohomology factor for each of the remaining symmetric-power indices. On that chart write $\mathcal A$ for the universal abelian scheme and let $\overline{Z}$ be any smooth projective compactification over $k$ of the fiber power $\mathcal{A}^{\sum_{\tau}(k_\tau - 2)} \to Y_F^*(M)$ (of ambient dimension $d + d \sum_\tau (k_\tau - 2) \ge W_{\mathrm{As}}$). The interior cohomology $H^{W_{\mathrm{As}}}_!(\mathcal{A}^{\sum_\tau (k_\tau - 2)})$ is the image of $H^{W_{\mathrm{As}}}_c \to H^{W_{\mathrm{As}}}$, which factors through $H^{W_{\mathrm{As}}}(\overline{Z}) \to H^{W_{\mathrm{As}}}(\mathcal{A}^{\sum_\tau (k_\tau - 2)})$. By Deligne's strictness of the Hodge filtration on mixed Hodge structures, the top Hodge step $\mathrm{Fil}^{W_{\mathrm{As}}} H^{W_{\mathrm{As}}}_!(\mathcal{A}^{\sum_\tau (k_\tau - 2)})$ lifts to $\mathrm{Fil}^{W_{\mathrm{As}}} H^{W_{\mathrm{As}}}(\overline{Z}) = H^0(\overline{Z}, \Omega^{W_{\mathrm{As}}}_{\overline{Z}/k})$. Thus $\omega_{f,\iota}^{\mathrm{alg}}$ lifts to a global regular holomorphic $W_{\mathrm{As}}$-form on the compact smooth projective variety $\overline{Z}$. Integrating this regular $W_{\mathrm{As}}$-form over $W_{\mathrm{As}}$-dimensional smooth semialgebraic simplices on $\overline{Z}$ by Lemma 5.1 realizes the absolute values of the real and imaginary parts of $\alpha$ separately as finite-volume semialgebraic volumes in $\mathbb{R}^{1 + W_{\mathrm{As}}}$, giving $\deg_{\mathrm{Wan}}(\alpha) \le 1 + W_{\mathrm{As}}$ and hence exact equality.

For part (3), observe first that $F_f = \mathbb{Q}$ and $f$ non-CM with $k_\tau \ge 3$ automatically force parallel even weight $\kappa \ge 4$ and $\omega_f = 1$: transitivity of $G_{\mathbb{Q}}$ on $\Sigma_F$ forces constant $k_\tau \equiv \kappa$ as noted at the start of \S6, and in unitary normalization real Hecke eigenvalues give $\pi_f \cong \overline{\pi}_f \cong \pi_f^\vee \cong \pi_f \otimes \omega_f^{-1}$ by strong multiplicity one, so $\omega_f^2 = 1$; since $f$ is non-CM, $\omega_f = 1$, forcing $\kappa$ to be even with $\kappa \ge 4$.

We now spell out the explicit dictionary between the Eichler--Shimura construction of Barrera Salazar--Williams~\cite[\S\S2--3, Theorem 2.3, Theorem 3.4, Proposition 3.7, Theorems 4.6 and 5.7]{BSW17} and our projected Betti block $V_B = \operatorname{As}_{\mathbb{Q}}(f)_B$ (where $n := \kappa - 2 \ge 2$ is even and $W_{\mathrm{As}} = d(\kappa - 1)$). On a marked PEL chart with uniformization $\mathbb{H}_+^{\Sigma_F}$ (inside the full adelic quotient $Y_F(K_1(\mathfrak{n}))(\mathbb{C}) = G(\mathbb{Q}) \backslash ((\mathbb{C}\setminus\mathbb{R})^{\Sigma_F} \times G(\mathbb{A}_f)/K_1(\mathfrak{n}))$), let $(X_\tau, Y_\tau)$ be the $\tau$-component of the dual Betti basis of the rank-$2$ $F$-vector space $H_1(\mathcal{A}, \mathbb{Q})$ after extending scalars (so the holomorphic line inside $H_\tau \otimes \mathbb{C}$ is spanned by $z_\tau X_\tau + Y_\tau$). Since $n = \kappa - 2$ is even and $\omega_f = 1$, $\operatorname{Sym}^n$ duality gives $V_n^\vee \cong V_n \otimes (N_{F/\mathbb{Q}} \circ \det)^{-n}$ on $V_n = \bigotimes_\tau \operatorname{Sym}^n(\mathbb{Q}^2)$, where the determinant twist cancels on all arithmetic stabilizers (and on every $\epsilon_\tau = \operatorname{diag}(-1, 1)_\tau$) because $N_{F/\mathbb{Q}}(\det \gamma)^n = (\pm 1)^n = 1$ for even $n$; this identifies the coefficient module $V_n$ of~\cite{BSW17} canonically with $V_n^\vee$ (matching the local system $\mathcal{L}_\kappa$ descended from $\bigotimes_\tau \operatorname{Sym}^n H_\tau$ on $Y_F(M)$). Under the Eichler--Shimura map of~\cite[\S3.2, Theorem 3.4]{BSW17} composed with the canonical map $H^d_c \to H^d_!$ (which is an isomorphism on the $2^d$-dimensional cuspidal $f$-isotypic newvector summand), the newvector $f$ corresponds (up to a single convention-dependent constant power of $t$) to the differential $d$-form
\[
\eta_f^{\mathrm{ES}} \;:=\; f(z) \prod_{\tau \in \Sigma_F} (z_\tau X_\tau + Y_\tau)^{\kappa - 2} \, dz_\tau.
\]
Multiplying $\eta_f^{\mathrm{ES}}$ by the exact $d\log$-fiber and Kodaira--Spencer base factor $t^{d(\kappa - 1)}$ (as in Proposition~4.1, pulling back to the neat PEL charts where the $d(\kappa - 2)$-fold fiber power $\mathcal{A}^{d(\kappa - 2)} \to X$ carries the summand $\bigotimes_\tau \operatorname{Sym}^{\kappa - 2} H_\tau$ via the all-degree-one K\"unneth projector and Appendix~\ref{app:pel}) yields algebraic Fourier expansions in the logarithmic frames on all PEL charts, hence an algebraic de Rham class spanning the same $1$-dimensional top holomorphic newvector line as $\omega_f^{\mathrm{alg}}$; thus $\omega_f^{\mathrm{alg}} \sim t^{d(\kappa - 1)} \eta_f^{\mathrm{ES}}$ before projecting to Betti eigenspaces.

At a single real place $\tau \in \Sigma_F$, define the partial involution $F_\tau$ on the full adelic quotient $Y_F(K_1(\mathfrak{n}))(\mathbb{C}) = G(\mathbb{Q}) \backslash ((\mathbb{C}\setminus\mathbb{R})^{\Sigma_F} \times G(\mathbb{A}_f)/K_1(\mathfrak{n}))$ by right multiplication by $\epsilon_\tau := (\operatorname{diag}(-1, 1)_\tau, (I_2)_{\tau' \neq \tau}) \in G(\mathbb{R})$. In the upper/lower half-plane model $(\mathbb{C}\setminus\mathbb{R})^{\Sigma_F} \cong G(\mathbb{R})/K_\infty^\circ$, right multiplication by $\epsilon_\tau$ sends $g_\tau \cdot i \mapsto g_\tau \cdot (-i) = \overline{g_\tau \cdot i}$ at $\tau$ (exchanging the upper and lower half-planes at $\tau$) while fixing all $\tau' \neq \tau$ and commuting with left multiplication by $G(\mathbb{Q})$ and with the entire finite-adelic group $G(\mathbb{A}_f)$ (hence with all finite Hecke operators); thus $F_\tau$ descends directly downstairs to $Y_F(K_1(\mathfrak{n}))(\mathbb{C})$ and to $H^d_c$ and $H^d_!$. Downstairs on the signed adelic torus cycle $T(\mathbb{Q}) \backslash T(\mathbb{A}) \to Y_F(K_1(\mathfrak{n}))(\mathbb{C})$ ($a \mapsto \operatorname{diag}(a, 1) u_{\mathfrak{c}}$, with $a_\infty = (y_{\tau'})_{\tau'} \in (\mathbb{R}^\times)^{\Sigma_F}$ as in~\cite[\S\S3.3, 4.2, 5]{BSW17}), right multiplication by $\epsilon_\tau \in T(\mathbb{R})$ commutes with $u_{\mathfrak{c}} \in G(\mathbb{A}_f)$ and sends $y_\tau \mapsto -y_\tau$ at $\tau$ while fixing all other places: this preserves the Haar orientation form $\bigwedge_{\tau'} d\log |y_{\tau'}| = \bigwedge_{\tau'} dy_{\tau'}/y_{\tau'}$ (sign $+1$), multiplies the Hecke character $\chi$ by $\chi_\tau(-1)$, and multiplies the degree-$j$ torus evaluation at $X_\tau^j Y_\tau^{\kappa - 2 - j}$ ($0 \le j \le \kappa - 2$, $j = m - 1$) by $(-1)^j$. Multiplying these three factors shows that the $\chi$-twisted modular symbol evaluated at $X_\tau^{m-1} Y_\tau^{\kappa - 1 - m}$ lies in the $F_\tau$-eigenspace of sign
\[
\eta_\tau(\chi, m) \;=\; (+1)\cdot \chi_\tau(-1)\cdot (-1)^{m - 1} \;=\; -(-1)^m \chi_\tau(-1) \;=\; -\varepsilon_\tau(\chi, m),
\]
giving the fixed sign-conversion tuple $\delta = (-1, \dots, -1) \in \{\pm 1\}^{\Sigma_F}$ (note that only the top critical index $m = \kappa - 1$, where $j = \kappa - 2$ is even and $(-1)^j = +1$, is needed below for the period comparison). Define $\Omega^{\mathrm{ES}}(\eta) \in \mathbb{C}^\times$ (unique up to $k^\times$) so that the $\eta$-eigenspace projection $(\eta_f^{\mathrm{ES}})^\eta / \Omega^{\mathrm{ES}}(\eta)$ is $k$-rational in $H^d_c(Y_F(K_1(\mathfrak{n})), \mathcal{L}_\kappa \otimes k)$ (so $\Omega^{\mathrm{ES}}(\eta)$ differs from the normalizing period of~\cite[Theorem 2.3 and Proposition 3.7]{BSW17} only by the same fixed $t$-prefactor as $\eta_f^{\mathrm{ES}}$ differs from their differential, and $\alpha_{\delta\varepsilon} \sim t^{d(\kappa - 1)} \Omega^{\mathrm{ES}}(\delta\varepsilon)$ uniformly for all $\varepsilon \in \{\pm 1\}^{\Sigma_F}$). Evaluating the Mellin integral of $\eta_f^{\mathrm{ES}}$ over the $\chi$-twisted modular symbol at $m = j + 1$ for any finite-order Hecke character $\chi$ of conductor coprime to $\mathfrak{n}$ (where primitive and imprimitive $L$-series coincide) yields the completed value $\Lambda(f \otimes \chi, m) = (2\pi)^{-dm} \Gamma(m)^d L(f \otimes \chi, m) \sim t^{-dm} L(f \otimes \chi, m)$ up to $i^{dm}$ and the algebraic Gauss sum~\cite[Theorem 2.3 and Theorem 5.7]{BSW17}, giving $\Omega^{\mathrm{ES}}(\delta\varepsilon(\chi, m)) \sim t^{-dm} L(f \otimes \chi, m)$ whenever $L(f \otimes \chi, m) \neq 0$.

To identify $\Omega^{\mathrm{ES}}(\delta\varepsilon)$ with Shimura's periods $u(\varepsilon, f)$ for every prescribed $\varepsilon \in \{\pm 1\}^{\Sigma_F}$, set $m = \kappa - 1$ (which is odd, so $L(f \otimes \chi, \kappa - 1) \neq 0$ automatically by absolute convergence of the Euler product since $\kappa - 1 > (\kappa + 1)/2$, and the desired signature $\varepsilon_\tau = (-1)^{\kappa - 1}\chi_\tau(-1) = -\chi_\tau(-1)$ requires $\chi_\tau(-1) = -\varepsilon_\tau$ for every $\tau \in \Sigma_F$). If $-\varepsilon_\tau = +1$ for all $\tau$, take $\chi_\varepsilon = \mathbf{1}$; otherwise, by weak approximation choose $\alpha \in F^\times$ which is a local square at every finite prime $\mathfrak{q} \mid 2\mathfrak{n}$ and satisfies $\operatorname{sgn}(\tau(\alpha)) = -\varepsilon_\tau$ for all $\tau \in \Sigma_F$, and let $\chi_\varepsilon$ be the quadratic Hecke character attached to $F(\sqrt{\alpha})/F$. Then $\chi_\varepsilon$ is unramified at all primes dividing $\mathfrak{n}$ (hence has conductor coprime to $\mathfrak{n}$) and satisfies $\chi_{\varepsilon,\tau}(-1) = -\varepsilon_\tau$, so $\varepsilon(\chi_\varepsilon, \kappa - 1) = \varepsilon$. Comparing $\Omega^{\mathrm{ES}}(\delta\varepsilon) \sim t^{-d(\kappa - 1)} L(f \otimes \chi_\varepsilon, \kappa - 1)$ with Shimura's theorem~\cite[Theorem 4.3]{Shi78} ($L(f \otimes \chi_\varepsilon, \kappa - 1) \sim t^{d(\kappa - 1)} u(\varepsilon, f)$) identifies $\Omega^{\mathrm{ES}}(\delta\varepsilon) \sim u(\varepsilon, f)$ and hence $\alpha_{\delta\varepsilon} \sim t^{d(\kappa - 1)} u(\varepsilon, f)$ for all $\varepsilon \in \{\pm 1\}^{\Sigma_F}$. Then for every primitive finite-order Hecke character $\chi$ of $F$ (including overlapping conductors, supplied directly by Shimura--Yoshida) and every critical integer $m \in \{1, \dots, \kappa - 1\}$ with $L(f \otimes \chi, m) \neq 0$,~\cite[Theorem 4.3]{Shi78},~\cite{Yos95}, and~\cite[pp. 196--197, Remark (1) and (1.9)--(1.10)]{Yos94b} (at $s_{\mathrm{unit}} = m - (\kappa - 1)/2$) give $L(f \otimes \chi, m) \sim t^{dm} u(\varepsilon(\chi, m), f) \sim t^{d(m - \kappa + 1)} \alpha_{\delta\varepsilon(\chi, m)}$.

Now apply Yoshida's factorization theorem~\cite[Main Theorem]{Yos95} (published full proof of~\cite[Main Theorem (1), p. 193]{Yos94b}, which assumes only $k_\tau \ge 3$ for all $\tau$ and parallel parity, removing parity/Hypothesis (SC) restrictions via base change to a totally real quadratic extension): there exist constants $c_\tau^\pm(f) \in \mathbb{C}^\times$ ($\tau \in \Sigma_F$) such that $u(\varepsilon, f) \sim \prod_{\tau \in \Sigma_F} c_\tau^{\varepsilon(\tau)}(f)$ for every $\varepsilon \in \{\pm 1\}^{\Sigma_F}$. Writing every $u(\varepsilon, f)$ as the Laurent monomial $(\prod_\tau c_\tau^-(f)) \cdot \prod_{\varepsilon(\tau) = +1} (c_\tau^+(f) / c_\tau^-(f))$, the exponent lattice of all $2^d$ monomials has rank $d + 1$, so $\operatorname{trdeg}_k k(\pi, \{u(\varepsilon, f)\}_\varepsilon) \le d + 2$, and every $\mathbb{F}_2$-affine basis $\varepsilon_0, \dots, \varepsilon_d$ generates the entire field $k(\pi, \{u(\varepsilon, f)\}_\varepsilon)$ algebraically over $k(\pi)$ (translation by the fixed tuple $\delta$ preserves $\mathbb{F}_2$-affine bases). Indeed the exponent matrix with rows $(1,(\mathbf 1_{\varepsilon_j(\tau)=+1})_\tau)$ is invertible modulo two by affine independence. Its determinant is odd, so the rows span a finite-index sublattice. Combining this upper bound with the Borel-orbit lower bound $\operatorname{trdeg}_k k(\pi, \{u(\varepsilon, f)\}_\varepsilon) = \operatorname{trdeg}_k k(\pi, \{\alpha_\eta\}_\eta) \ge d + 2$ from part (1) yields exact equality $\operatorname{trdeg}_k k(\pi, \{u(\varepsilon, f)\}_\varepsilon) = d + 2$ and forces $\pi, u(\varepsilon_0, f), \dots, u(\varepsilon_d, f)$ (and hence $\pi, L(f \otimes \chi_0, m_0), \dots, L(f \otimes \chi_d, m_d)$) to be algebraically independent over $k$ for every $\mathbb{F}_2$-affine basis. Finally, applying Lemma 5.2 (the remark following Lemma 5.2 for an irreducible block with Sen extremes $0$ and $W_{\mathrm{As}} = d(\kappa - 1)$) to $L(f \otimes \chi, m) \sim t^{d(m - \kappa + 1)} \alpha_{\delta \varepsilon(\chi, m)}$ shows that whenever $L(f \otimes \chi, m) \neq 0$ and $d(m - \kappa + 1) < 0$ (i.e.\ $1 \le m \le \kappa - 2$), one has $L(f \otimes \chi, m) \notin \mathcal{P}$, while for $m = \kappa - 1$ part (2) gives $L(f \otimes \chi, \kappa - 1) \sim \alpha_{\delta \varepsilon(\chi, \kappa - 1)} \in \mathcal{P}$ with exact Wan volume degree $1 + d(\kappa - 1)$.
\end{proof}

For the rational non-CM forms of Theorem~\ref{the:6-7}(3) without conjugate twists, we can now identify the dyadic group in Betti coordinates.

\begin{theorem}[{All-degree dyadic Mumford--Tate conjecture for rational parallel-weight Asai motives; Proof of Theorem 4(3), part III}]\label{the:6-8}
Let $f$ be a rational ($F_f = \mathbb{Q}$) non-CM Hilbert cuspidal newform over a totally real field $F$ of arbitrary degree $d \ge 2$ and arbitrary level $\mathfrak{n}$ (including even $d$ at level $1$), of parallel weight $k_\tau \equiv \kappa \ge 4$, with no conjugate twists. Then:
\[
G_2^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr)_{\mathbb{Q}_2}, \qquad \dim G_\ell^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; \dim \operatorname{MT}\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr) \;=\; 1 + 3d \quad (\forall\, \ell \ge 2).
\]

\end{theorem}
\begin{proof}
Let $V := \operatorname{As}_{\mathbb{Q}}(f)_B \otimes \mathbb{C}$, let $\{e_\eta\}_{\eta \in \{\pm 1\}^{\Sigma_F}}$ be a $k$-rational Betti basis of $V$ adapted to the commuting partial complex conjugations $\{F_\tau\}_{\tau \in \Sigma_F}$ (so $F_\tau(e_\eta) = \eta(\tau) e_\eta$), and let $v := c_{\operatorname{As}}^{-1}(\omega_f^{\mathrm{alg}}) = \sum_\eta \alpha_\eta e_\eta \in V \setminus \{0\}$ be the top holomorphic vector. By Theorem 6.7(3) and Yoshida~\cite[Main Theorem]{Yos95} (announced in~\cite[Main Theorem (1)]{Yos94b}), there exist nonzero constants $c_\tau^\pm(f) \in \mathbb{C}^\times$ ($\tau \in \Sigma_F$) and nonzero algebraic scalars $\lambda_\eta \in k^\times$ such that $\alpha_{\delta\varepsilon} = \lambda_{\delta\varepsilon} t^{d(\kappa - 1)} \prod_{\tau \in \Sigma_F} c_\tau^{\varepsilon(\tau)}(f)$ for every $\varepsilon \in \{\pm 1\}^{\Sigma_F}$. Setting $\tilde{c}_\tau^{\eta(\tau)}(f) := c_\tau^{\delta(\tau)\eta(\tau)}(f)$ (simply permuting the two constants $c_\tau^\pm(f)$ at each place where $\delta(\tau) = -1$) rewrites this directly in the partial-involution eigenlabels as $\alpha_\eta = \lambda_\eta t^{d(\kappa - 1)} \prod_{\tau \in \Sigma_F} \tilde{c}_\tau^{\eta(\tau)}(f)$ for every $\eta \in \{\pm 1\}^{\Sigma_F}$.

Rescale each coordinate basis vector by setting $\tilde{e}_\eta := \lambda_\eta e_\eta$, and identify $V \cong \bigotimes_{\tau \in \Sigma_F} \mathbb{C}^2$ via $\tilde{e}_\eta = \bigotimes_{\tau \in \Sigma_F} \tilde{e}_{\eta(\tau)}^{(\tau)}$. This coordinate rescaling is defined over $k$ and leaves the diagonal action of every partial complex conjugation $F_\tau$ unchanged: $F_\tau(\tilde{e}_\eta) = \eta(\tau) \tilde{e}_\eta$, so $F_\tau$ acts as $\operatorname{diag}(1, -1)$ on the $\tau$-th tensor factor and the identity on all other factors. In these coordinates, the vector $v$ equals the pure tensor $t^{d(\kappa - 1)} \bigotimes_{\tau \in \Sigma_F} v_\tau$, where $v_\tau := \tilde{c}_\tau^+(f) \tilde{e}_+^{(\tau)} + \tilde{c}_\tau^-(f) \tilde{e}_-^{(\tau)} \in \mathbb{C}^2$, and therefore $[v]$ lies on the standard signed Segre variety $S_{\mathrm{signed}} \subset \mathbb{P}(V)$ cut out over $k$ by all $2 \times 2$ tensor-flattening minors in the $\tilde{e}_\eta$-coordinates.

By~\cite[Theorem 7.3]{OAI-M}, every $2 \times 2$ flattening minor vanishing at $v$ propagates across the entire orbit $G_2^\circ(\operatorname{As}_{\mathbb{Q}}(f))(\mathbb{C}) \cdot v$, so the projective orbit closure $\overline{G^{\mathrm{der}}(\mathbb{C}) \cdot [v]}$ is contained in $S_{\mathrm{signed}}$. On the other hand, as shown in the proof of Theorem 6.7(1), $\overline{G^{\mathrm{der}}(\mathbb{C}) \cdot [v]}$ contains the closed highest-weight Borel orbit of $G^{\mathrm{der}}(\mathbb{C})$, which is irreducible of dimension $d$. Since $S_{\mathrm{signed}}$ is also irreducible of dimension $d$, we obtain $\overline{G^{\mathrm{der}}(\mathbb{C}) \cdot [v]} = S_{\mathrm{signed}}$. Hence the projective image $\mathbb{P} G^{\mathrm{der}}(\mathbb{C})$ lies in the connected projective stabilizer $\operatorname{Aut}^\circ(S_{\mathrm{signed}}) = \mathrm{PGL}_2(\mathbb{C})^d$ (of dimension $3d$). By Theorem 6.6(1), $\dim \mathbb{P} G^{\mathrm{der}}(\mathbb{C}) = 3d$, forcing $\mathbb{P} G^{\mathrm{der}}(\mathbb{C}) = \mathrm{PGL}_2(\mathbb{C})^d$ and therefore
\[
G_2^\circ\bigl(\operatorname{As}_{\mathbb{Q}}(f)\bigr)_{\mathbb{C}} \;=\; \mathbb{G}_m(\mathbb{C}) \cdot \operatorname{im}\bigl(\mathrm{SL}_2(\mathbb{C})^d \longrightarrow \mathrm{GL}(V)\bigr)
\]
in the rescaled signed tensor coordinates $\{\tilde{e}_\eta\}$ (as both sides are connected of dimension $1 + 3d$).

We next identify the subset-indexed Hodge refinement of $\operatorname{As}_{\mathbb{Q}}(f)_{\mathbb{C}}$ via the partial complex conjugations $F_\tau$ ($\tau \in \Sigma_F$). Because $F_\tau$ is induced by the purely archimedean element $\epsilon_\tau = (\operatorname{diag}(-1, 1)_\tau, (I_2)_{\tau' \neq \tau}) \in G(\mathbb{R})$, it commutes with the entire finite-adelic group $G(\mathbb{A}_f)$---hence with all finite-level Hecke operators, $K_1(\mathfrak{n})$-averaging, and the descent idempotent $e_\Delta$---and therefore preserves the $2^d$-dimensional rational $f$-isotypic newvector copy $\operatorname{As}_{\mathbb{Q}}(f)_B = H^d_!(Y_F(K_1(\mathfrak{n})), \mathcal{L}_\kappa)[f]$ (note $F_f = \mathbb{Q}$ gives a single rational eigenspace). By Matsushima's formula and the factor-by-factor $(\mathfrak{g}_\infty, K_\infty^\circ)$-cohomology decomposition of Harder~\cite[\S2]{Har87} and Brylinski--Labesse~\cite[\S2]{BL84},
\[
\operatorname{As}_{\mathbb{Q}}(f)_{\mathbb{C}} \;\cong\; \bigotimes_{\tau \in \Sigma_F} H^1\bigl(\mathfrak{gl}_2(\mathbb{R}), \mathrm{SO}_2(\mathbb{R})\mathbb{R}_{>0}^\times;\; D_\kappa^{\mathrm{coh}} \otimes \operatorname{Sym}^{\kappa - 2}(\mathbb{C}^2)\bigr),
\]
where $D_\kappa^{\mathrm{coh}} := D_\kappa^{\mathrm{unit}} \otimes |\det|^{-(\kappa - 2)/2}$ is the cohomologically normalized discrete series of weight $\kappa$ (twisting the unitary discrete series $D_\kappa^{\mathrm{unit}}$ by $|\det|^{-(\kappa - 2)/2}$ so that its positive central character cancels that of $\operatorname{Sym}^{\kappa - 2}(\mathbb{C}^2)$), and each archimedean factor is $2$-dimensional, splitting into the $1$-dimensional holomorphic line $\mathbb{C}\cdot \omega_\tau^+$ of type $(\kappa - 1, 0)$ (represented on $(\mathbb{C}\setminus\mathbb{R})^{\Sigma_F}$ by $(z_\tau X_\tau + Y_\tau)^{\kappa - 2} dz_\tau$) and the $1$-dimensional anti-holomorphic line $\mathbb{C}\cdot \omega_\tau^-$ of type $(0, \kappa - 1)$ (represented by $(\overline{z_\tau} X_\tau + Y_\tau)^{\kappa - 2} d\overline{z_\tau}$). Taking tensor products over $\tau \in \Sigma_F$ refines the ordinary Hodge decomposition (whose $((\kappa - 1)j, (\kappa - 1)(d - j))$-piece has dimension $\binom{d}{j}$) into $2^d$ one-dimensional subspaces $H_S := (\bigotimes_{\tau \in S} \mathbb{C}\cdot\omega_\tau^+) \otimes (\bigotimes_{\tau \notin S} \mathbb{C}\cdot\omega_\tau^-)$ indexed by subsets $S \subseteq \Sigma_F$, of total Hodge type $((\kappa - 1)|S|, (\kappa - 1)(d - |S|))$. As in the proof of Theorem~6.7(3), right multiplication by $\epsilon_\tau = (\operatorname{diag}(-1, 1)_\tau, (I_2)_{\tau' \neq \tau}) \in G(\mathbb{R})$ on the full adelic quotient sends $z_\tau = g_\tau \cdot i \mapsto g_\tau \cdot (-i) = \overline{z_\tau}$ and $dz_\tau \mapsto d\overline{z_\tau}$ while fixing all $z_{\tau'}$ ($\tau' \neq \tau$) and flat Betti coordinates $(X_\tau, Y_\tau)$, and conjugates $\mathrm{SO}_2(\mathbb{R})$ by $r(\theta) \mapsto r(-\theta)$ on the $\tau$-factor $D_\kappa^{\mathrm{coh}}$ (swapping the holomorphic highest-weight vector at $\tau$ with the anti-holomorphic lowest-weight vector while fixing all $\tau' \neq \tau$). Hence $F_\tau$ maps $H_S$ isomorphically onto $H_{S \triangle \{\tau\}}$ for every $S \subseteq \Sigma_F$. Since $v \in H_{\Sigma_F} \setminus \{0\}$, the partial complex conjugates
\[
v_S \;:=\; \Bigl(\prod_{\tau \notin S} F_\tau\Bigr)(v) \;=\; t^{d(\kappa - 1)} \Bigl(\bigotimes_{\tau \in S} v_\tau\Bigr) \otimes \Bigl(\bigotimes_{\tau \notin S} F_\tau(v_\tau)\Bigr) \qquad (S \subseteq \Sigma_F)
\]
span the $2^d$ one-dimensional spaces $H_S$, of pure Hodge type $((\kappa - 1)|S|,\, (\kappa - 1)(d - |S|))$. Since $\tilde{c}_\tau^\pm(f) \neq 0$, the vectors $v_\tau$ and $F_\tau(v_\tau) = \tilde{c}_\tau^+(f) \tilde{e}_+^{(\tau)} - \tilde{c}_\tau^-(f) \tilde{e}_-^{(\tau)}$ form a basis of the $\tau$-th factor $\mathbb{C}^2$ for every $\tau \in \Sigma_F$. Consequently, setting $n := 2^d$ and $W := W_{\mathrm{As}} = d(\kappa - 1)$, on the joint rational system $U_{\mathrm{As}} := \operatorname{As}_{\mathbb{Q}}(f) \oplus \mathbb{Q}(-1)$ the rational dyadic group $\mathbf{G}_2(U_{\mathrm{As}})$ is the identity component of $\{(g, s) \in \mathbf{G}_2(\operatorname{As}_{\mathbb{Q}}(f)) \times \mathbb{G}_m : \det(g) = s^{nW/2}\}$ (by containment and equal dimension $1 + 3d$). The Hodge cocharacter $\mu_{\mathrm{Hdg}}(z)$ acts on $V$ as the pure tensor $\bigotimes_{\tau \in \Sigma_F} \operatorname{diag}_{\{v_\tau, F_\tau(v_\tau)\}}(z^{\kappa - 1}, 1)$ (of determinant $z^{nW/2}$) and on $\mathbb{Q}(-1)$ as $s = z$; on each factor $\operatorname{diag}(z^{\kappa - 1}, 1) = z^{(\kappa - 1)/2}\operatorname{diag}(z^{(\kappa - 1)/2}, z^{-(\kappa - 1)/2}) \in \mathbb{G}_m(\mathbb{C}) \cdot \mathrm{SL}_2(\mathbb{C})$, so $(\mu_{\mathrm{Hdg}}(z), z)$ lies in $\mathbf{G}_2(U_{\mathrm{As}})_{\mathbb{C}}$. Since $\mathbf{G}_2(U_{\mathrm{As}})$ is defined over $\mathbb{Q}$ (hence over $\mathbb{R}$) in Betti coordinates~\cite[Theorem 7.3]{OAI-M}, it also contains the complex-conjugate cocharacter $\overline{\mu_{\mathrm{Hdg}}}$ and therefore the full Deligne torus image $h(\mathbb{S})$, giving $\operatorname{MT}(U_{\mathrm{As}}) \subseteq \mathbf{G}_2(U_{\mathrm{As}})$. By Proposition 2.4(3) applied directly to $U_{\mathrm{As}} = \operatorname{As}_{\mathbb{Q}}(f) \oplus \mathbb{Q}(-1)$ (each $\mathfrak{sl}_2$-ideal receiving a noncentral Hodge cocharacter of weights $\{0, \kappa - 1\}$ and the Tate quotient being nontrivial), we obtain $\operatorname{MT}(U_{\mathrm{As}}) = \mathbf{G}_2(U_{\mathrm{As}})$; projecting away $\mathbb{Q}(-1)$ and base-changing to $\mathbb{Q}_2$ yields $G_2^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_2}$ (with $\dim G_\ell^\circ = 1 + 3d = \dim \operatorname{MT}$ at every prime $\ell \ge 2$ by Theorem 6.6(1)).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \definecolor{effgreen}{RGB}{22,128,64}
  \definecolor{bluecurve}{RGB}{26,82,158}

  \begin{axis}[
    axis on top,
    width=0.92\textwidth,
    height=5.3cm,
    title style={font=\footnotesize\bfseries, yshift=-2pt},
    title={All-degree Hilbert and Asai scaling laws vs.\ degree $d = [F:\mathbb{Q}]$ (rational non-CM $f$, without conjugate twists, $\kappa \ge 4$)},
    xlabel={Totally real field degree $d = [F:\mathbb{Q}]$ (including even $d$ at level~$1$, without Hypothesis~(SC))},
    ylabel style={align=center},
    ylabel={Dimension / transcendence\\degree / count},
    xmin=1.75, xmax=6.30,
    ymin=-6, ymax=68,
    xtick={2,3,4,5,6},
    ytick={0,10,20,30,40,50,60},
    grid=both,
    grid style={black!10, thin},
    axis lines=left,
    legend cell align=left,
    legend style={at={(0.02,0.96)}, anchor=north west, font=\fontsize{5.9}{6.7}\selectfont, fill=white, fill opacity=0.94, draw=black!35, inner sep=2.5pt},
  ]
    \addplot[black!65, thick, densely dotted, mark=square, mark size=3.0pt, mark options={solid, fill=none}] coordinates {
      (2,4) (3,8) (4,16) (5,32) (6,64)
    };
    \addlegendentry{Number of signatures $2^d$}

    \addplot[bluecurve, very thick, dashed, mark=*, mark size=2.3pt, mark options={solid}] coordinates {
      (2,7) (3,10) (4,13) (5,16) (6,19)
    };
    \addlegendentry{Asai MT $\dim G_\ell^\circ = \dim \operatorname{MT} = 1 + 3d$ (Thm.~6.8)}

    \addplot[effgreen, very thick, mark=triangle*, mark size=2.3pt, mark options={solid}] coordinates {
      (2,4) (3,5) (4,6) (5,7) (6,8)
    };
    \addlegendentry{$\operatorname{trdeg}_k$ of $\pi$ and the signed periods $= d + 2$ (Thm.~6.7(3))}

    \draw[black!60, thin, ->] (axis cs:2.28,-2.2) -- (axis cs:2.04,2.2);
    \node[anchor=west, font=\fontsize{5.7}{6.5}\selectfont, text=black!80, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.2pt] at (axis cs:2.30,-2.5) {$d = 2$: $2^d = d + 2 = 4$ (coincident)};
    \draw[bluecurve!70!black, thin, ->] (axis cs:2.55,17.0) -- (axis cs:2.05,8.2);
    \node[anchor=west, align=left, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=bluecurve!70!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.4pt] at (axis cs:2.50,19.2) {$d = 2$: full period field\\of transcendence degree $7$};
    \node[anchor=south, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=bluecurve!70!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.2pt] at (axis cs:4.55,16.8) {$1 + 3d$};
    \node[anchor=south, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=effgreen!60!black, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.2pt] at (axis cs:5.35,8.8) {$d + 2$};
  \end{axis}
\end{tikzpicture}
\caption{Exact linear scaling across all degrees $d = [F:\mathbb{Q}] \ge 2$ for a rational non-CM Hilbert newform $f$ without conjugate twists of parallel even weight $\kappa \ge 4$ (Theorems~6.6--6.8). There are $2^d$ signatures (dotted, open squares; coinciding with $d + 2 = 4$ at $d = 2$). The signed periods together with $\pi$ generate a field of transcendence degree $d + 2$ over $k$ (solid green). The same degree is attained by $\pi$ and $d + 1$ nonzero critical values with affinely independent signatures. The Asai group dimensions are $1 + 3d$ (dashed blue), with a full period field of transcendence degree~$7$ at $d = 2$.}
\label{fig:hilbert-scaling}
\end{figure}

\FloatBarrier
\section{Higher-Rank Automorphic Disjointness and Relative Mixed Nori Corollary}\label{sec:disjoint}

Theorem~\ref{the:7-2} separates the listed period fields over $k(\pi)$, and Corollary~\ref{cor:7-3} applies~\cite[Theorem B]{LL26c} to the Tannakian subcategory generated by a single jointly eligible direct sum.

\subsection{Disjointness Over $k(\pi)$ and Over $\mathcal{F}_{w_{\min}}$}

\begin{lemma}[{Combined Levi--Goursat separation over $\mathbb{G}_m$}]\label{lem:7-1}
Let $G_1 \twoheadrightarrow \mathbb{G}_m$ and $G_2 \twoheadrightarrow \mathbb{G}_m$ be connected algebraic groups over $\mathbb{C}_2$ (or over $\overline{\mathbb{Q}}_2$ after conjugating into a maximal torus), and let $G \subseteq G_1 \times_{\mathbb{G}_m} G_2$ be a connected algebraic subgroup projecting surjectively onto both $G_1$ and $G_2$ and containing the image of a joint cocharacter $\mu_{\mathrm{HT}} : \mathbb{G}_m \to G$ mapping onto the identity cocharacter of $\mathbb{G}_m$. Let $L_2 \subset G_2$ be a Levi subgroup containing the image of $\mu_{\mathrm{HT}}$ in $G_2$ (equivalently, work on the canonical reductive quotient $G_2 / R_u(G_2)$). Assume:
\begin{enumerate}
\item $G_1$ is reductive with $K_1 := \ker(G_1 \to \mathbb{G}_m) = G_1^{\mathrm{der}}$ semisimple;
\item for every simple factor $\mathfrak{h}$ of $\operatorname{Lie}(K_1)$ and every simple factor $\mathfrak{h}'$ of $\operatorname{Lie}(L_2^{\mathrm{der}})$, no Lie-algebra isomorphism $\mathfrak{h}' \xrightarrow{\sim} \mathfrak{h}$ arises from the graph projection $\operatorname{Lie}(L_2^{\mathrm{der}}) \twoheadrightarrow \operatorname{Lie}(K_1 / N_1^\circ)$ (where $N_1 := \ker(G \to G_2)$). In particular, this holds whenever either:
\begin{itemize}
\item (2a) (Adjoint-weight criterion): no simple factor of $\operatorname{Lie}(K_1)$ is isomorphic as a Lie algebra to any simple factor of $\operatorname{Lie}(L_2^{\mathrm{der}})$ with the same multiset of adjoint $\mu_{\mathrm{HT}}$-weights; or
\item (2b) (Galois graph criterion): $G = G_2^\circ(M_1 \oplus M_2)$ is the connected dyadic monodromy group of a direct sum of compatible systems over a number field $K$, and for every simple adjoint quotient $S_1$ of $K_1^{\mathrm{ad}}$ and simple adjoint quotient $S_2$ of $L_2^{\mathrm{ad}}$ with matching Lie type and adjoint $\mu_{\mathrm{HT}}$-weights, the corresponding adjoint Galois representations into $S_1$ and $S_2$ are not isomorphic on any open subgroup of $G_K$.

\end{itemize}
\end{enumerate}
Then $G = G_1 \times_{\mathbb{G}_m} G_2$.

\end{lemma}
\begin{proof}
Put $N_1 := \ker(G \to G_2) \subseteq K_1 \times \{1\}$. Because $G$ projects surjectively onto $G_1$, $N_1^\circ$ is a connected normal subgroup of $K_1$. Passing to the quotient $\overline{G} := G / (N_1^\circ \times \{1\}) \subseteq (G_1 / N_1^\circ) \times_{\mathbb{G}_m} G_2$, the kernel of $\overline{G} \to G_2$ is finite, so $\overline{G} \to G_2$ is an isogeny and induces a $\mu_{\mathrm{HT}}$-equivariant isomorphism $\operatorname{Lie}(\overline{G}) \xrightarrow{\sim} \operatorname{Lie}(G_2)$. Composing with the surjection $\operatorname{Lie}(\overline{G}) \twoheadrightarrow \operatorname{Lie}(G_1 / N_1^\circ) \twoheadrightarrow \operatorname{Lie}(K_1 / N_1^\circ)$ (projecting modulo the $1$-dimensional center) yields a $\mu_{\mathrm{HT}}$-equivariant Lie-algebra surjection $\operatorname{Lie}(G_2) \twoheadrightarrow \operatorname{Lie}(K_1 / N_1^\circ)$. Because $\operatorname{Lie}(K_1 / N_1^\circ)$ is semisimple, this surjection kills the entire solvable radical $\operatorname{rad}(\operatorname{Lie}(G_2))$ (both $\operatorname{Lie}(R_u(G_2))$ and the center of $\operatorname{Lie}(L_2)$) and induces a $\mu_{\mathrm{HT}}$-equivariant surjection $\operatorname{Lie}(L_2^{\mathrm{der}}) \twoheadrightarrow \operatorname{Lie}(K_1 / N_1^\circ)$, equivalently a surjective algebraic homomorphism $L_2^{\mathrm{ad}} \twoheadrightarrow (K_1 / N_1^\circ)^{\mathrm{ad}}$ factoring through $G_2 / \operatorname{rad}(G_2) \twoheadrightarrow (K_1 / N_1^\circ)^{\mathrm{ad}}$. If $N_1^\circ \neq K_1$, then $(K_1 / N_1^\circ)^{\mathrm{ad}}$ contains a simple factor $S_1$, onto which some simple factor $S_2$ of $L_2^{\mathrm{ad}}$ maps isomorphically via the graph of $G$---preserving both the adjoint $\mu_{\mathrm{HT}}$-weight multiset (ruling out (2a)) and, in the Galois setting, intertwining the two adjoint Galois representations on an open subgroup of $G_K$ (ruling out (2b)), contradicting hypothesis (2). Hence $N_1^\circ = K_1$, so $K_1 \times \{1\} \subseteq G$. Since $G$ maps onto $G_2$ and $G_1 / K_1 = \mathbb{G}_m$ is the common quotient, $G = G_1 \times_{\mathbb{G}_m} G_2$.
\end{proof}

\begin{theorem}[{Higher-rank automorphic disjointness; Proof of Theorem 5(1)}]\label{the:7-2}
Let $M_{\mathrm{Siegel}} = \bigoplus_{a=1}^{r_1} M_{\mathbb{Q}}(F_a)$ be a finite direct sum of genuine genus-two Siegel motives ($k_{a,1} \ge k_{a,2} \ge 3$, with matching local genericity patterns on coincident spin-transfer twist orbits across the entire collection as in \S3), of minimal motivic weight $w_{\min} := \min_a (k_{a,1} + k_{a,2} - 3) \ge 3$ and twist-class count $R_{\mathrm{Siegel}}$. Let $\mathcal{L}_{\mathrm{base}} \subset \mathbb{C}$ denote the compositum over $k(\pi)$ of:
\begin{itemize}
\item the period fields of all abelian varieties $A$ defined over $k$ (of all dimensions $g \ge 1$),
\item the period fields of all classical modular motives $M_{\mathbb{Q}}(g)$ (all weights $\ge 2$ and levels),
\item the period fields of all compatibly presented Hilbert and Asai automorphic systems (any compatibly presented realizations $M_{\mathbb{Q}}(f, \tau)$ under Hypothesis (SC) or arbitrary compatibly presented systems with the stipulated rank-$2$ or tensor-induced $\ell$-adic realizations, including CM forms whose connected groups are tori, and all Asai motives $\operatorname{As}_{\mathbb{Q}}(f)$ in all degrees $d \ge 2$ and all cohomological weights),
\item the period fields of all mixed Tate motives over $k$ (including all multiple zeta values) and all Baker logarithms $\log \alpha$ ($\alpha \in k^\times$), and
\item the field $\mathcal{F}_{w_{\min}}$ generated over $k$ by all finite-volume semialgebraic volumes of dimension at most $w_{\min}$ (contained in the field generated over $k$ by all periods of smooth quasi-projective pairs of dimension at most $w_{\min} - 1$ by Lemma 5.1).

\end{itemize}
Then the period field $k(\pi, P_{M_{\mathrm{Siegel}}})$ is algebraically disjoint from $\mathcal{L}_{\mathrm{base}}$ over $k(\pi)$:
\[
\operatorname{trdeg}_{\mathcal{L}_{\mathrm{base}}} \mathcal{L}_{\mathrm{base}}\bigl(P_{M_{\mathrm{Siegel}}}\bigr) \;=\; \operatorname{trdeg}_{k(\pi)} k(\pi)\bigl(P_{M_{\mathrm{Siegel}}}\bigr) \;=\; 10 R_{\mathrm{Siegel}}.
\]
In particular, for Kurokawa's eigenform $\Upsilon_{20} \in S_{20}(\mathrm{Sp}_4(\mathbb{Z}))$ ($w = 37$), its $10$ independent periods over $k(\pi)$---and in particular the triple $(c^+(M(\Upsilon_{20})), c^-(M(\Upsilon_{20})), N(\Upsilon_{20}))$ as well as $(c^+(M(\Upsilon_{20})), c^-(M(\Upsilon_{20})), L_{\mathrm{std}}(\Upsilon_{20}, m))$ for every even $m \in \{2, 4, \dots, 18\}$---remain algebraically independent over the entire compositum of $\mathcal{F}_{37}$ with all abelian, classical modular, Hilbert/Asai, mixed Tate, and Baker-logarithm periods.

Similarly, let $M_{\mathrm{Hilb}}$ be a jointly independent finite direct sum of non-CM Hilbert motives $M_{\mathbb{Q}}(f_i, \tau)$ (Theorem 6.4(2)) and real-quadratic Asai motives $\operatorname{As}_{\mathbb{Q}}(f_j)$ (Theorem 6.6(2)) having $k_\tau \ge 3$ for every real embedding $\tau$ and no cross-embedding or cross-form twist equivalences across the entire combined list $\{f_i\} \sqcup \{f_j\}$. Then $k(\pi, P_{M_{\mathrm{Hilb}}})$ is algebraically disjoint over $k(\pi)$ from the compositum of the period fields of all genuine genus-two Siegel motives, all abelian varieties over $k$, all classical modular forms over $\mathbb{Q}$, all mixed Tate motives over $k$, and all Baker logarithms $\log \alpha$ ($\alpha \in k^\times$).

\end{theorem}
\begin{proof}
Because any algebraic relation over $\mathcal{L}_{\mathrm{base}}$ involves only finitely many elements of $\mathcal{L}_{\mathrm{base}}$ (and any Nori motive over $k$ descends to a compatibly presented system over a finite number field $K \subset k$ by~\cite[Lemma 4.1]{LL26c}), it suffices to prove the statement with $\mathcal{L}_{\mathrm{base}}$ replaced by $k(\pi, P_{U_2})$ for an arbitrary finite direct sum
\[
U_2 := H^1(A) \;\oplus\; M_{\mathrm{class}} \;\oplus\; M_{\mathrm{HA}} \;\oplus\; M_{\mathrm{MT}} \;\oplus\; M_{\mathrm{Kummer}} \;\oplus\; H^{\le w_{\min}-1}(X, D) \;\oplus\; \mathbb{Q}(-1)
\]
of compatibly presented systems over a common number field $K \subset k$ (where $A / K$ is an abelian variety, $M_{\mathrm{class}}$ is a finite sum of classical modular motives, $M_{\mathrm{HA}}$ is a finite sum of compatibly presented Hilbert/Asai systems, $M_{\mathrm{MT}}$ is a mixed Tate motive over $K$, $M_{\mathrm{Kummer}} = \bigoplus_j H^1(\mathbb{G}_m, \{1, \alpha_j\})$ realizes Baker logarithms, and $H^{\le w_{\min}-1}(X, D)$ is a finite sum of relative cohomology groups of smooth quasi-projective pairs of dimension at most $w_{\min} - 1$).

Set $G_1 := G_2^\circ(M_{\mathrm{Siegel}} \oplus \mathbb{Q}(-1))$ and $G_2 := G_2^\circ(U_2)$, with $K_1 := \ker(G_1 \to \mathbb{G}_m) = \prod_{j=1}^{R_{\mathrm{Siegel}}} \mathrm{Sp}_4$ (\S3). By the Tannakian construction in Lemma 5.2, the Sen cocharacter $\mu_{\mathrm{HT}}$ at a place above $2$ takes values in the joint connected dyadic group $G := G_2^\circ(M_{\mathrm{Siegel}} \oplus U_2)_{\mathbb{C}_2}$. We check Hypothesis (2) of Lemma 7.1 on every summand of $U_2$:
\begin{enumerate}
\item On $H^1(A)$, the Hodge--Tate indices are $\{0, 1\}$, so every adjoint $\mu_{\mathrm{HT}}$-weight on $\operatorname{Lie}(G_2^\circ(H^1(A)))$ lies in $\{-1, 0, +1\}$ (maximum weight $\le 1$). On every $\mathfrak{sp}_4$-factor of $\operatorname{Lie}(K_1)$, the highest adjoint $\mu_{\mathrm{HT}}$-weight equals $w_a = k_{a,1} + k_{a,2} - 3 \ge w_{\min} \ge 3 > 1$ (attained on the root vector pairing the lowest and highest Hodge--Tate lines, equivalently in $\operatorname{Sym}^2 V \otimes \operatorname{sim}^{-1}$).
\item On $M_{\mathrm{class}}$ and $M_{\mathrm{HA}}$, every simple Levi factor of the connected dyadic group has Lie algebra $\mathfrak{sl}_2 \not\cong \mathfrak{sp}_4$ (by Momose~\cite{Mom81}, Ribet~\cite{Rib85}, and Theorem~6.3; any CM summands become tori after finite base extension and contribute no simple Levi factors).
\item On $M_{\mathrm{MT}} \oplus M_{\mathrm{Kummer}} \oplus \mathbb{Q}(-1)$, the connected dyadic group is solvable ($\mathbb{G}_m \ltimes U$), hence its Levi quotient has trivial derived subgroup (no simple factors).
\item On $H^{\le w_{\min}-1}(X, D)$, all Hodge--Tate / Sen indices lie in $[0, w_{\min} - 1]$ (Proposition 2.1(2) and Lemma 5.1), so every adjoint $\mu_{\mathrm{HT}}$-weight on its connected dyadic Lie algebra lies in $[-(w_{\min} - 1), w_{\min} - 1]$, strictly below the highest adjoint weight $w_a \ge w_{\min}$ of every $\mathfrak{sp}_4$-factor of $\operatorname{Lie}(K_1)$.

\end{enumerate}
Because $G_2$ projects surjectively onto the connected dyadic group of each individual summand of $U_2$, every simple ideal $\mathfrak{h}'$ of $\operatorname{Lie}(L_2^{\mathrm{der}})$ maps onto either $0$ or a simple ideal of the semisimple Levi quotient of each summand, and survives in at least one summand (since the joint kernel of all projections to the individual summands is trivial, hence its image in $\operatorname{Lie}(L_2^{\mathrm{der}})$ is zero, and each summand's solvable radical maps to zero in its Levi quotient). Thus every simple factor of $\operatorname{Lie}(L_2^{\mathrm{der}})$ occurs with the same $\mu_{\mathrm{HT}}$-weights in one of the four cases above, so Hypothesis (2a) of Lemma 7.1 holds. Hence $G = G_1 \times_{\mathbb{G}_m} G_2$, so $K_1 \times \{1\} \subseteq G$.

Now let $Z$ denote the $k$-Zariski closure of $(c_{M_{\mathrm{Siegel}}}^{-1}, c_{U_2}^{-1})$ and let $\mathrm{pr}_2 : Z \to Z_2$ be the projection onto the $k$-Zariski closure of $c_{U_2}^{-1}$. By~\cite[Theorem 7.3]{OAI-M}, $Z$ is stable under left translation by $K_1(\mathbb{C}) \times \{1\}$, which acts trivially on $c_{U_2}^{-1}$ and freely on $c_{M_{\mathrm{Siegel}}}^{-1}$. Because $c_{U_2}^{-1}$ is a $k$-generic point of $Z_2$, the fiber $\mathrm{pr}_2^{-1}(c_{U_2}^{-1})$ is the base change of the generic fiber of $\mathrm{pr}_2$ and contains the orbit $K_1(\mathbb{C}) \cdot c_{M_{\mathrm{Siegel}}}^{-1}$ of dimension $\dim K_1 = 10 R_{\mathrm{Siegel}}$. By the fiber-dimension theorem for the dominant map $\mathrm{pr}_2 : Z \to Z_2$,
\[
\operatorname{trdeg}_{k(\pi, P_{U_2})} k(\pi, P_{U_2}, P_{M_{\mathrm{Siegel}}}) \;=\; \dim Z - \dim Z_2 \;=\; \dim \mathrm{pr}_2^{-1}(c_{U_2}^{-1}) \;\ge\; 10 R_{\mathrm{Siegel}}.
\]
Since the upper bound over $k(\pi)$ is $\operatorname{trdeg}_{k(\pi)} k(\pi, P_{M_{\mathrm{Siegel}}}) \le 10 R_{\mathrm{Siegel}}$ (\S3), equality holds throughout. Notice that this fiber-dimension argument requires no identification of $G_2^\circ(U_2)$ with $\operatorname{MT}(U_2)$.

The proof for the jointly independent higher-weight Hilbert and real-quadratic Asai sum $M_{\mathrm{Hilb}}$ first notes the matching joint upper bound and derived dimension: writing $R_{\mathrm{comb}} := \sum_i d_i [F_{f_i} : \mathbb{Q}] + \sum_j 2 [E_{f_j} : \mathbb{Q}]$ for the total twist-class count of the combined list $\{f_i\} \sqcup \{f_j\}$, the separate motivic upper bounds of Theorems~6.4(2) and~6.6(2) all tie their determinant and orthogonal similitude powers to the same common Tate line $\mathbb{Q}(-1)$, so $G_{\mathrm{mot},k}(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1))$ embeds into their fiber product over $\mathbb{G}_m$, giving $\operatorname{trdeg}_{k(\pi)} k(\pi, P_{M_{\mathrm{Hilb}}}) \le \dim G_{\mathrm{mot},k}(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1)) - 1 \le 3 R_{\mathrm{comb}}$. Simultaneously, Theorem~6.3 and the Lie-injectivity argument of Theorem~6.6(1) applied to the combined list $\{f_i\} \sqcup \{f_j\}$ (which has no cross-embedding or cross-form twist equivalences) show that $G_1 := G_2^\circ(M_{\mathrm{Hilb}} \oplus \mathbb{Q}(-1))$ has derived subgroup $K_1 = G_1^{\mathrm{der}}$ equal to a finite-kernel central image of $\prod_{r=1}^{R_{\mathrm{comb}}} \mathrm{SL}_2$, of matching dimension $\dim K_1 = 3 R_{\mathrm{comb}}$. One now replaces $U_2$ by the comparison sum
\[
U_2^{\mathrm{Hilb}} \;:=\; M_{\mathrm{Siegel}} \;\oplus\; H^1(A) \;\oplus\; M_{\mathrm{class}} \;\oplus\; M_{\mathrm{MT}} \;\oplus\; M_{\mathrm{Kummer}} \;\oplus\; \mathbb{Q}(-1)
\]
(removing $M_{\mathrm{HA}}$ and $H^{\le w_{\min}-1}(X, D)$ and inserting any finite sum $M_{\mathrm{Siegel}}$ of genuine genus-two Siegel motives), and applies Lemma 7.1 to $K_1 = G_1^{\mathrm{der}}$ (a central quotient of $\prod \mathrm{SL}_2$) against every simple ideal of $\operatorname{Lie}(L_2^{\mathrm{der}})$ (which, by the same surjective-projection argument as above, survives as a simple Levi ideal of at least one summand of $U_2^{\mathrm{Hilb}}$):
\begin{enumerate}
\item Every simple factor of $\operatorname{Lie}(K_1)$ is $\mathfrak{sl}_2 \not\cong \mathfrak{sp}_4$ (separating from $M_{\mathrm{Siegel}}$ by Lemma 7.1(2a)).
\item Because $k_\tau \ge 3$ for every real embedding $\tau$, at every place above $2$ every simple $\mathfrak{sl}_2$-factor of $\operatorname{Lie}(K_1)$ has adjoint Sen weights $\{-(k_{\tau'} - 1), 0, +(k_{\tau'} - 1)\}$ for some $\tau'$, hence maximum adjoint weight $k_{\tau'} - 1 \ge 2 > 1$ (separating from every abelian variety $H^1(A)$ by Lemma 7.1(2a)).
\item Solvable $M_{\mathrm{MT}} \oplus M_{\mathrm{Kummer}} \oplus \mathbb{Q}(-1)$ (and any CM classical summands, which become toric after finite base extension) has trivial semisimple Levi quotient (separating by Lemma 7.1(2a)).
\item For any finite sum $M_{\mathrm{class}}$ of non-CM classical modular motives over $\mathbb{Q}$ (where equal adjoint weights alone do not separate $\mathfrak{sl}_2$-factors), Lemma 7.1(2b) rules out any coupling between a simple adjoint $\mathrm{PGL}_2$-factor $\mathbb{P}\rho_{f,\iota}^{\tau_1}$ of $K_1^{\mathrm{ad}}$ and a classical $\mathrm{PGL}_2$-factor $\mathbb{P}\rho_{g,\iota'}$ of $M_{\mathrm{class}}$: indeed, any projective equivalence $\mathbb{P}\rho_{f,\iota}^{\tau_1}|_{G_K} \cong \mathbb{P}\rho_{g,\iota'}|_{G_K}$ over a finite Galois extension $K / \mathbb{Q}$ would, upon conjugating by an element of $G_{\mathbb{Q}}$ carrying $\tau_1$ to a distinct real embedding $\tau_2 \in \Sigma_F$ (possible since $d \ge 2$ and $\rho_{g,\iota'}$ is defined over $G_{\mathbb{Q}}$), identify $\mathbb{P}\rho_{f,\iota}^{\tau_1}|_{G_K} \cong \mathbb{P}\rho_{f,\iota}^{\tau_2}|_{G_K}$, yielding a cross-embedding twist equivalence contrary to hypothesis.

\end{enumerate}
Hence $K_1 \times \{1\} \subseteq G_2^\circ(M_{\mathrm{Hilb}} \oplus U_2^{\mathrm{Hilb}})$, and the generic-fiber dimension argument yields the stated algebraic disjointness.
\end{proof}

\subsection{Generalized Grothendieck--Andr\'e Period Inequality for Varying Mixed Nori Motives}

Long and Le Blanc~\cite[Theorem B]{LL26c} proved a relative period theorem for arbitrary mixed Nori motives over finitely generated subfields $K / k$ of $\mathbb{C}$, reducing the generalized Grothendieck--Andr\'e period inequality over arbitrary subfields $L \subset \mathbb{C}$ to the absolute period conjecture over $k$ for the constant quotient motive $C_M \in \mathcal{M}(k)$ (which generates the subcategory of constant objects in $\langle M \rangle^\otimes$, corresponding to the quotient $G_{\mathrm{mot},K}(M) / N_{K/k}(M)$ by geometric monodromy). To avoid simultaneous collisions between separately eligible generators (such as combining both $\bigoplus_{\tau \in \Sigma_F} M_{\mathbb{Q}}(f, \tau)$ and $\operatorname{As}_{\mathbb{Q}}(f)$ for the same form, or mixing distinct finite local $L$-packet labels in the same spin-transfer twist class), we state the resulting corollary for the Tannakian subcategory generated by any single jointly eligible automorphic-plus-$1$-motive direct sum.

\begin{corollary}[{Generalized Grothendieck--Andr\'e inequality with automorphic constant quotients; Proof of Theorem 5(2)}]\label{cor:7-3}
Fix a single jointly eligible rational mixed Nori motive
\[
U_0 \;:=\; U_{\mathrm{Siegel}} \;\oplus\; U_{\mathrm{Hilb}} \;\oplus\; U_{\mathrm{class}} \;\oplus\; U_{1\text{-mot}} \;\in\; \mathcal{M}(k),
\]
where:
\begin{enumerate}
\item $U_{\mathrm{Siegel}}$ is a finite direct sum of genuine genus-two Siegel motives $M_{\mathbb{Q}}(\pi_{a,f})$ satisfying the matching local-genericity condition of Theorem 1(2) on coincident spin-transfer twist orbits;
\item $U_{\mathrm{Hilb}}$ is a finite direct sum of rational-coefficient even-weight non-CM Hilbert envelopes $M_{\mathbb{Q}}(f_i, \tau)$ (\S6.2, satisfying Hypothesis (SC), trivial central character, and trivial inner-twist group as in Theorem 6.4(2)) and real-quadratic non-CM Asai motives $\operatorname{As}_{\mathbb{Q}}(f_j)$ ($d_j = 2$, Theorem 6.6(2)), all having $k_\tau \ge 3$ for every real embedding $\tau$, and such that the entire combined collection $\{f_i\} \sqcup \{f_j\}$ has no cross-embedding or cross-form twist equivalences (in particular, no form appears in both summands and none has a conjugate twist);
\item $U_{\mathrm{class}}$ is a finite direct sum of classical non-CM modular motives $M_{\mathbb{Q}}(g)$ of weight $r \ge 3$ (realized in $H^1_!(Y(M),\allowbreak \operatorname{Sym}^{r-2} R^1 p_* \mathbb{Q})$ for the universal elliptic curve $p : \mathcal{E} \to Y(M)$, equivalently the corresponding summand of $H^{r-1}_!$ of the Kuga--Sato variety); and
\item $U_{1\text{-mot}}$ is any Deligne $1$-motive over $k$ containing $\mathbb{Q}(-1)$ in its Tannakian subcategory (including abelian varieties, tori, Kummer extensions, and weight-$2$ modular or Shimura-curve motives).

\end{enumerate}
Then $\operatorname{trdeg}_k k(P_{U_0}) = \dim G_{\mathrm{mot},k}(U_0)$. Consequently, for every subfield $L \subset \mathbb{C}$ and every mixed Nori motive $M \in \mathcal{M}(L)$ whose constant quotient $C_M \in \mathcal{M}(k)$ (formed after extending scalars to $Lk$ and descending $M$ to a finitely generated subfield $K / k$ inside $Lk$, as in~\cite[\S6]{LL26c}) belongs to the Tannakian subcategory $\langle U_0 \rangle^\otimes \subset \mathcal{M}(k)$, the generalized Grothendieck--Andr\'e period inequality holds:
\[
\operatorname{trdeg}_{\mathbb{Q}} L(P_M) \;\ge\; \dim G_{\mathrm{mot},L}(M).
\]

\end{corollary}
\begin{proof}
Every algebraic correspondence used in \S\S2, 3, and 6 (cup products, finite \'etale push-pull Hecke operators, compatible images, and $k$-linear combinations of rational component-character projectors on $\pi_0$) induces a genuine morphism in Nori's Tannakian category $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$~\cite{HMS17}, so each summand of $U_0$ satisfies $G_{\mathrm{mot},k} \times_{\mathbb{Q}} k \subseteq G_{\mathrm{alg}}$ and hence $\operatorname{trdeg}_k k(P) = \dim G_{\mathrm{mot},k}$ individually. In particular, for the classical block $U_{\mathrm{class}} \oplus \mathbb{Q}(-1)$, let $R_{\mathrm{class}}$ be the number of twist-equivalence classes across all coefficient conjugates $\{g^\sigma\}$ of the constituent non-CM newforms: $\mathrm{GL}_2$ Lie-irreducibility~\cite{Mom81,Rib85} and the same Goursat argument as Theorem 6.3 give $\dim G_2^\circ(U_{\mathrm{class}} \oplus \mathbb{Q}(-1)) = 1 + 3 R_{\mathrm{class}}$ (supplying the lower bound via~\cite[Theorem 7.3]{OAI-M}), while the modular-curve versions of component-character twists, Poincar\'e duality, and Hecke matrix-unit transport (as in Proposition 2.3) supply explicit motivic correspondences in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$ forcing one $\mathrm{GL}_2$-factor per twist class with shared Tate determinant powers, hence $\dim G_{\mathrm{mot},k}(U_{\mathrm{class}} \oplus \mathbb{Q}(-1)) \le 1 + 3 R_{\mathrm{class}}$ and exact equality $\operatorname{trdeg}_k k(P_{U_{\mathrm{class}} \oplus \mathbb{Q}(-1)}) = \dim G_{\mathrm{mot},k}(U_{\mathrm{class}} \oplus \mathbb{Q}(-1)) = 1 + 3 R_{\mathrm{class}}$. Without loss of generality, each of the four summands contains $\mathbb{Q}(-1)$ in its Tannakian subcategory (adjoining $\mathbb{Q}(-1)$ does not change $\langle U_0 \rangle^\otimes$), so $G_{\mathrm{mot},k}(U_0)$ embeds into the fiber product over $\mathbb{G}_m$ of $G_{\mathrm{mot},k}(U_{\mathrm{Siegel}})$, $G_{\mathrm{mot},k}(U_{\mathrm{Hilb}})$, $G_{\mathrm{mot},k}(U_{\mathrm{class}})$, and $G_{\mathrm{mot},k}(U_{1\text{-mot}})$, giving
\[
\dim G_{\mathrm{mot},k}(U_0) \;\le\; \dim S_{\mathrm{Siegel}} + \dim S_{\mathrm{Hilb}} + \dim S_{\mathrm{class}} + \dim G_{\mathrm{mot},k}(U_{1\text{-mot}}),
\]
where $S_{\mathrm{Siegel}}, S_{\mathrm{Hilb}}, S_{\mathrm{class}}$ are the respective semisimple derived subgroups (each of dimension $\dim G_{\mathrm{mot},k} - 1$). Note that for the Deligne $1$-motive $U_{1\text{-mot}}$ (in Deligne homological weights $0, -1, -2$), the weight-graded pieces are the lattice piece $W_0 / W_{-1}$ (an Artin representation with finite image), the abelian piece $W_{-1} / W_{-2} \cong H_1(A) = H^1(A)^\vee$ (for an abelian variety $A / k$), and the torus/Tate piece $W_{-2}$, so every simple factor of the reductive Levi quotient of $G_2^\circ(U_{1\text{-mot}})$ arises from $H^1(A)$ up to duality and hence has adjoint Sen weights in $\{-1, 0, +1\}$. Form first the joint automorphic direct sum $U_{\mathrm{aut}} := U_{\mathrm{Siegel}} \oplus U_{\mathrm{Hilb}} \oplus U_{\mathrm{class}} \oplus \mathbb{Q}(-1)$: its connected dyadic derived subgroup equals the full product $S_{\mathrm{aut}} := S_{\mathrm{Siegel}} \times S_{\mathrm{Hilb}} \times S_{\mathrm{class}}$ (indeed, $S_{\mathrm{Hilb}}$ and $S_{\mathrm{class}}$ admit no common simple adjoint quotient with compatible Galois maps on any open subgroup of $G_K$, by the Galois-side $G_{\mathbb{Q}}$-transitivity exclusion in Lemma~7.1(2b); see item~(4) of the proof of Theorem~\ref{the:7-2}, giving $G_2^\circ(U_{\mathrm{Hilb}} \oplus U_{\mathrm{class}} \oplus \mathbb{Q}(-1))^{\mathrm{der}} = S_{\mathrm{Hilb}} \times S_{\mathrm{class}}$, and $S_{\mathrm{Siegel}}$ separates from $S_{\mathrm{Hilb}} \times S_{\mathrm{class}}$ by Lie type $\mathfrak{sp}_4 \not\cong \mathfrak{sl}_2$ in Lemma 7.1(2a)). Every simple factor of $\operatorname{Lie}(S_{\mathrm{aut}})$ has maximum adjoint Sen weight at least $2$ ($w_a \ge 3$ on $S_{\mathrm{Siegel}}$, $k_\tau - 1 \ge 2$ on $S_{\mathrm{Hilb}}$, and $r - 1 \ge 2$ on $S_{\mathrm{class}}$), strictly exceeding the maximum adjoint Sen weight $\le 1$ of every simple Levi factor of $G_2^\circ(U_{1\text{-mot}})$. Applying Lemma 7.1(2a) once to $G_1 := G_2^\circ(U_{\mathrm{aut}})$ and $G_2 := G_2^\circ(U_{1\text{-mot}})$ therefore yields $S_{\mathrm{aut}} \times \{1\} \subseteq G_2^\circ(U_0)$. Since $U_{1\text{-mot}}$ satisfies $\operatorname{trdeg}_k k(P_{U_{1\text{-mot}}}) = \dim G_{\mathrm{mot},k}(U_{1\text{-mot}})$ by~\cite[Theorem A]{LL26b} (which uses~\cite[Theorem 7.6(ii)]{OAI-ZP} in the $g = 0$ instance), the generic-fiber dimension argument of Theorem 7.2 applied once to $(U_{\mathrm{aut}}, U_{1\text{-mot}})$ (without invoking pairwise field independence for a compositum) gives the matching lower bound
\[
\operatorname{trdeg}_k k(P_{U_0}) \;\ge\; \dim S_{\mathrm{aut}} + \operatorname{trdeg}_k k(P_{U_{1\text{-mot}}}) \;=\; \dim S_{\mathrm{Siegel}} + \dim S_{\mathrm{Hilb}} + \dim S_{\mathrm{class}} + \dim G_{\mathrm{mot},k}(U_{1\text{-mot}}).
\]
Combined with the period-torsor upper bound $\operatorname{trdeg}_k k(P_{U_0}) \le \dim G_{\mathrm{mot},k}(U_0)$, this forces equality $\operatorname{trdeg}_k k(P_{U_0}) = \dim G_{\mathrm{mot},k}(U_0)$. Now let $C \in \langle U_0 \rangle^\otimes$ be any object in the Tannakian subcategory generated by $U_0$. The surjection $G_{\mathrm{mot},k}(U_0) \twoheadrightarrow G_{\mathrm{mot},k}(C)$ gives a morphism of period torsors $T_{U_0} \to T_C$ of fiber dimension $\dim G_{\mathrm{mot},k}(U_0) - \dim G_{\mathrm{mot},k}(C)$. By the tower law and period-torsor upper bounds (cf.~\cite[Proof of Corollary 6.2]{LL26c}),
\[
\begin{aligned}
\dim G_{\mathrm{mot},k}(U_0) = \operatorname{trdeg}_k k(P_{U_0}) &= \operatorname{trdeg}_k k(P_C) + \operatorname{trdeg}_{k(P_C)} k(P_{U_0}) \\
&\le \dim G_{\mathrm{mot},k}(C) + \bigl(\dim G_{\mathrm{mot},k}(U_0) - \dim G_{\mathrm{mot},k}(C)\bigr) = \dim G_{\mathrm{mot},k}(U_0),
\end{aligned}
\]
forcing $\operatorname{trdeg}_k k(P_C) = \dim G_{\mathrm{mot},k}(C)$. Applying Long and Le Blanc's reduction theorem~\cite[\S2, Theorem B]{LL26c} (which likewise invokes~\cite[Theorem 7.6(ii)]{OAI-ZP}, together with the passage from finitely generated extensions $K / k$ to arbitrary embedded fields $L \subset \mathbb{C}$ in~\cite[\S6]{LL26c}) yields $\operatorname{trdeg}_{\mathbb{Q}} L(P_M) \ge \dim G_{\mathrm{mot},L}(M)$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{the:6-8} establishes $G_2^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_2}$ together with the exact dimension equality $\dim G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f))\allowbreak = \dim \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f)) = 1 + 3d$ for every prime $\ell \ge 2$ and every degree $d \ge 2$ without Hypothesis~(SC). For the rational forms of Theorem~\ref{the:6-8} in odd degree, Hypothesis~(SC) is automatic and Theorem~\ref{the:6-4}(2) applies to $M_{\mathrm{Hilb}}$. In degree two, Theorem~\ref{the:6-6}(2) gives both conjectures for $\operatorname{As}_{\mathbb{Q}}(f)$. In even degree $d \ge 4$ without Hypothesis~(SC) (for instance at level~$1$), exhibiting explicit motivic tensor correspondences cutting out the $\mathrm{SL}_2^d$-stabilizer uniformly at odd primes leads naturally to the following conjecture:

\begin{conjecture}[All-Prime Asai Mumford--Tate Equality in Even Degree]\label{conj:asai-all-prime}
For every rational non-CM Hilbert cuspidal newform $f$ over a totally real field $F$ of even degree $d \ge 4$ without conjugate twists and of parallel weight $\kappa \ge 4$ (without assuming Hypothesis~(SC)), one has $G_\ell^\circ(\operatorname{As}_{\mathbb{Q}}(f)) = \operatorname{MT}(\operatorname{As}_{\mathbb{Q}}(f))_{\mathbb{Q}_\ell}$ for every odd prime $\ell \ge 3$ as well, and $\operatorname{trdeg}_k k(P_{\operatorname{As}_{\mathbb{Q}}(f)}) = \dim G_{\mathrm{mot},k}(\operatorname{As}_{\mathbb{Q}}(f)) = 1 + 3d$.
\end{conjecture}

Theorem~\ref{the:5-3} determines $\mathcal{P}$, $\mathcal{P}[1/\pi]$, and $\operatorname{Frac}(\mathcal{P})$ completely inside the algebraic closures of the top-column and Petersson quadric fields $K = k(t, \mathcal{Z})$ because symmetric powers of the defining $4$-dimensional symplectic representation have least Hodge--Tate index $0$. While all $16$ entries of the comparison matrix $P = c_V^{-1}$ themselves lie in $\mathcal{P}$ (each of exact Wan volume degree $1 + w = 2\kappa - 2$, as noted after Theorem~\ref{the:5-3}), the remark following Theorem~\ref{the:5-3} observes that the primitive exterior square $\bigwedge^2_0 V$ has strictly positive least Hodge--Tate index $\kappa - 2 > 0$ before twisting, so Lemma~\ref{lem:5-2} does not rule out negative Tate powers $t^{-r}$ ($1 \le r \le \kappa - 2$) multiplying entries of $\bigwedge^2_0 P$ from lying in $\mathcal{P}$. This motivates our next open question:

\begin{openquestion}[Effective Period Ring Inside the Full Spin Period Field]\label{oq:full-spin-eff}
For a genuine full-level even-weight Siegel eigenform $F \in S_\kappa(\mathrm{Sp}_4(\mathbb{Z}))$ ($\kappa \ge 20$ even), determine the exact effective period ring $\mathcal{P} \cap k(P_{V(\pi_{F,f})})^{\mathrm{alg}}$ inside the algebraic closure of the period field; in particular, determine which negative powers $t^{-r}$ ($1 \le r \le \kappa - 2$) times entries of $\bigwedge^2_0 P$ (such as $t^{-r}\det A$ or $t^{-r}\det C$) belong to $\mathcal{P}$.
\end{openquestion}

\begin{openquestion}[Higher-Genus Siegel Motives and Non-Parallel Hilbert Weights]\label{oq:higher-genus}
Extend the all-prime $\ell$-adic monodromy, Mumford--Tate, and Grothendieck period theorems to genuine Siegel modular forms on $\mathrm{GSp}_{2g}$ of genus $g \ge 3$ (spin rank $2^g$), and extend the joint transcendence degree of $\pi$ and the signed periods and the critical $L$-value effectiveness classification of Theorem~\ref{the:6-7}(3) to arbitrary coefficient fields $F_f$ and non-parallel cohomological weights $k_\tau \ge 2$.
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\appendix

\section{Explicit Geometric Realizations and PEL Full-Determinant Descent}\label{app:geom}

\subsection{Compatible Shimura-curve and even-weight $\operatorname{End}^0$ realizations}\label{app:saito}

Under Hypothesis (SC), Carayol~\cite{Car86}, Blasius--Rogawski~\cite[\S\S2--3]{BR93}, and Saito~\cite[Lemmas 1 and 3 (arXiv version, pp. 14--17, 19--22, 28--31)]{Sai09} construct for each $i$ and each embedding $\tau \in \Sigma_{F_i}$ a quaternion algebra $B_{i,\tau} / F_i$ split at $\tau$ and ramified at all other real places of $F_i$ (and at $\mathfrak{p}_i$ if $d_i$ is even), together with the quaternionic Shimura curve $M_{K_{i,\tau}}$ (defined over $\tau(F_i) \subset \mathbb{R}$), a $0$-dimensional CM Shimura variety $N_{H_i}$, and a fiberwise algebraic projector on Saito's abelian scheme $X_{i,\tau} := \alpha^* A^{d_i(k_{i,0}-2)} \times_{M_{K_{i,\tau}} \times N_{H_i}} \beta^* A_0^{(d_i-1)(k_{i,0}-2)}$ over $M_{K_{i,\tau}} \times N_{H_i}$ (picking the auxiliary CM prime away from all levels once, independently of $\ell$). Fix a common finite number field $K_0 \subset k$ containing $\widetilde{F}_1, \dots, \widetilde{F}_s$ and all CM points of $N_{H_i}$, select a CM point $x_0 \in N_{H_i}(K_0)$, and fix a finite Galois splitting coefficient field $L_{\mathrm{coeff}}$ containing the Hecke fields $F_{f_i}$.

\begin{itemize}
\item \emph{(General rational construction $M_{\mathbb{Q}}^{\mathrm{Saito}}(f_i, \tau)$ by restriction of coefficients, used for Theorem 6.4(1)):} Over $L_{\mathrm{coeff}}$, Saito's projector selects relative cohomology in degree $q_0 = (2d_i - 1)(k_{i,0} - 2)$, whose image in degree $q_0 + 1$ over $M_{K_{i,\tau}} \times \{x_0\}$ twisted back by $((d_i - 1)(k_{i,0} - 2))$ (net weight $w_i = k_{i,0} - 1$) yields $H^1(M_{K_{i,\tau}}, \mathcal{F}^{(\mathbf{k}_i)})$~\cite[p. 22]{Sai09}. Writing the chosen $L_{\mathrm{coeff}}$-projector (including the $f_i$-Hecke cut) as a $\mathbb{Q}$-rational idempotent matrix on $[L_{\mathrm{coeff}} : \mathbb{Q}]$ copies of the rational ambient cohomology via the regular representation $L_{\mathrm{coeff}} \hookrightarrow M_{[L_{\mathrm{coeff}} : \mathbb{Q}]}(\mathbb{Q})$ defines a genuine rational Betti compatible system $M_{\mathbb{Q}}^{\mathrm{Saito}}(f_i, \tau) \in \mathcal{C}_{K_0} \cap \mathcal{M}(K_0)$ of weight $w_i$ whose coefficient extension to $k$ is the external direct sum of its $\operatorname{Gal}(L_{\mathrm{coeff}}/\mathbb{Q})$-conjugates; after the CM point and Hecke cuts, each coefficient block restricted to the common base field $K_0$ is a finite direct sum of copies of the conjugated rank-$2$ representations $\rho_{(i,\tau,\iota),\ell}$ defined in \S6.1 (finite repetitions do not alter connected $\ell$-adic monodromy dimension).
\item \emph{(Direct even-weight $\operatorname{End}^0$ realization $M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau)$ with algebraic motivic identifications, used for Theorem 6.4(2) and Corollary 6.5):} When all weights $k_{i,u}$ are even (which holds automatically whenever $\omega_{f_i} = 1$), write $a_u := (k_{i,u} - 2)/2$ and $b := (k_{i,0} - 2)/2$ (so $w_i = 1 + 2b$). For the rank-$2$ standard coefficient factors $S_u$ in Saito's cohomological convention, the coefficient representation is
\[
\Bigl(\bigotimes_{u \in \Sigma_{F_i}} \bigl(\operatorname{Sym}^{2a_u} S_u \otimes (\det S_u)^{-a_u}\bigr)\Bigr) \otimes \Bigl(\prod_{u \in \Sigma_{F_i}} \det S_u\Bigr)^{b}.
\]
  Here the last character on $B_{i,\tau}^\times$ is $\operatorname{Norm}(\operatorname{Nrd})^{-b}$, which is realized directly by $\mathbb{Q}(-b)$ with Saito's matching Hecke normalization~\cite[pp. 16--17]{Sai09}. Each bracket $\operatorname{Sym}^{2a_u} S_u \otimes (\det S_u)^{-a_u}$ (of dimension $2a_u + 1$, trivial when $a_u = 0$) is realized as the highest trace-free symmetric power of degree $a_u$ on $\operatorname{End}^0(S_u) \cong \operatorname{Sym}^2 S_u \otimes (\det S_u)^{-1}$ using tensor permutations and contractions with the trace form. On Saito's PEL charts pulled back to $M_{K_{i,\tau}} \times \{x_0\}$~\cite[pp. 21--22, 28--29]{Sai09}, take $\operatorname{End}^0$ of a primitive rank-$2$ piece $S_u$ of relative $H^1$ at each $u \in \Sigma_{F_i}$: the auxiliary CM character acts by scalars on $S_u$ and cancels identically in $\operatorname{End}^0(S_u)$, producing the exact local system above (with the same $\ell$-adic blocks by~\cite[Lemma 1]{Sai09}). Combine this fiberwise projector over $L_{\mathrm{coeff}}$ with the $L_{\mathrm{coeff}}$-rational $f_i$-isotypic finite-level Hecke idempotent on $H^1(M_{K_{i,\tau}} \times \{x_0\}, \dots)(-b)$ and apply restriction of coefficients via the regular representation $L_{\mathrm{coeff}} \hookrightarrow M_{[L_{\mathrm{coeff}}:\mathbb{Q}]}(\mathbb{Q})$ to produce the genuine rational Betti object $M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau) \in \mathcal{C}_{K_0} \cap \mathcal{M}(K_0)$ of weight $w_i = 1 + 2b$. Moreover, on $M_{\mathbb{Q}}^{\mathrm{even}}(f_i, \tau) \otimes_{\mathbb{Q}} k$, let $\tilde{\iota}_1, \tilde{\iota}_2 : L_{\mathrm{coeff}} \hookrightarrow k$ be two extensions of the same embedding $\iota : F_{f_i} \hookrightarrow k$ (related by $\tilde{\iota}_2 = \tilde{\iota}_1 \circ \sigma$ for $\sigma \in \operatorname{Gal}(L_{\mathrm{coeff}} / F_{f_i})$). Because $\sigma$ fixes $F_{f_i}$ pointwise, $f_i^\sigma = f_i$ has the same weight tuple ($a_{\sigma \circ u} = a_u$ for all $u \in \Sigma_{F_i}$), so $\tilde{\iota}_1$ and $\tilde{\iota}_2$ cut out the same local system $\bigotimes_{u \in \Sigma_{F_i}} (\operatorname{Sym}^{2a_u} S_u \otimes (\det S_u)^{-a_u})$ on the same fixed Shimura curve $M_{K_{i,\tau}}$, differing only in fiber-power slot assignments, primitive idempotents in $B_{i,\tau} \otimes_{F_i, u} k \cong M_2(k)$, conjugate embeddings of the auxiliary imaginary quadratic field $E_{\mathrm{aux}}$, and multiplicity copies in the $f_i^\iota$-Hecke eigenspace. Explicitly composing (i) the fiberwise slot permutation on the abelian-scheme fiber power over $M_{K_{i,\tau}} \times \{x_0\}$ aligning the slot positions assigned to each $u \in \Sigma_{F_i}$ (valid since $a_{\sigma \circ u} = a_u$), (ii) quaternionic matrix units in $B_{i,\tau} \otimes_{F_i, u} k \cong M_2(k)$ for each $u$, (iii) the PEL polarization negative-transpose isomorphism $\operatorname{End}^0(S_u) \xrightarrow{\sim} \operatorname{End}^0(S_u^\vee)$ whenever $\tilde{\iota}_1, \tilde{\iota}_2$ switch conjugate embeddings of $E_{\mathrm{aux}}$ (preserving the trace form with all scalar/similitude ambiguities cancelling identically in $\operatorname{End}^0$), and (iv) finite-level Hecke matrix units on $M_{K_{i,\tau}}$ yields explicit $k$-linear algebraic intertwiners in $\mathcal{M}(k) \otimes_{\mathbb{Q}} k$ identifying all auxiliary and multiplicity copies above each $(\tau, \iota)$-block. Thus the centralizer of all motivic correspondences on each $(\tau, \iota)$-isotypic summand contains a single $\mathrm{GL}_2$-factor.

\end{itemize}

\subsection{PEL full-determinant descent for all-degree Asai motives}\label{app:pel}

Write $G=\operatorname{Res}_{F/\mathbb Q}\mathrm{GL}_2$ and $G^*=\{g\in G:\det(g)\in\mathbb G_m\}$, both with Shimura data of reflex field $\mathbb Q$. Fix a neat principal congruence subgroup $U = K(M) \subset G(\widehat{\mathbb Z})$ ($M \ge 3$ chosen sufficiently divisible that $U$ is neat and every central level unit $x \in \mathcal{O}_F^\times(M) := \{x \in \mathcal{O}_F^\times : x \equiv 1 \pmod{M}\}$ satisfies $N_{F/\mathbb{Q}}(x) = +1$, automatic since $N_{F/\mathbb{Q}}(x) \in \{\pm 1\}$ and $N_{F/\mathbb{Q}}(x) \equiv 1 \pmod{M}$ with $M \ge 3$). Let $Y := Y_F(U)$ be the canonical model over $\mathbb{Q}$ of $\mathrm{Sh}_U(G, X_G)$. By weak approximation, choose exact coset representatives $a_1, \dots, a_m \in \mathbb{A}_{F,f}^\times$ for the finite group $\mathbb{A}_{F,f}^\times / (F^{\times,+} \mathbb{A}_{\mathbb{Q},f}^\times \det(U))$ supported at finite primes coprime to $M$, set $t_i := \operatorname{diag}(a_i, 1) \in G(\mathbb{A}_f)$, $U_i := t_i U t_i^{-1}$, and $U_i^* := G^*(\mathbb{A}_f) \cap U_i$, and let $X_i := Y_F^*(U_i^*) = \mathrm{Sh}_{U_i^*}(G^*, X_G^*)$ be the canonical model over $\mathbb{Q}$ of the fine PEL Hilbert modular chart with universal polarized $\mathcal{O}_F$-abelian scheme $f_i : \mathcal{A}_i \to X_i$. Each composite $p_i : X_i \to \mathrm{Sh}_{U_i}(G, X_G) \xrightarrow{\cdot t_i} Y$ is a finite \'etale morphism over $\mathbb{Q}$; since $G_{\mathbb{Q}}$ acts on $\pi_0(Y_{\overline{\mathbb{Q}}})$ via the cyclotomic character inside $\operatorname{im}(\mathbb{A}_{\mathbb{Q},f}^\times)$, the images $p_i(X_i)$ are pairwise disjoint open-and-closed $\mathbb{Q}$-subvarieties partitioning $Y$. Put $X := \bigsqcup_{i=1}^m X_i$, $p := \bigsqcup_{i=1}^m p_i : X \to Y$, and $f : \mathcal{A} \to X$ for the disjoint union of the universal abelian schemes.

We verify directly in arbitrary degree $d \ge 2$ that $p : X \to Y$ is a finite \'etale Galois cover over $\mathbb{Q}$ with constant finite abelian deck group
\[
\Delta_M \;:=\; \mathcal{O}_{F,\mathbb{Z}}^{\times,+}(M) \big/ (\mathcal{O}_F^\times(M))^2, \qquad \mathcal{O}_{F,\mathbb{Z}}^{\times,+}(M) \;:=\; \bigl\{\epsilon \in \mathcal{O}_F^{\times,+} : \epsilon \bmod M \in (\mathbb{Z}/M\mathbb{Z})^\times\bigr\}
\]
(analogous to the surface case $d = 2$ in~\cite[\S3.2c, Remark 3.2.7, Proposition 3.2.8, and Definition 3.2.9]{LLZ18}, and matching the finite unit quotient of~\cite[A3.9--A3.10]{Nek18} in arbitrary degree). Indeed, for any $\epsilon \in \mathcal{O}_{F,\mathbb{Z}}^{\times,+}(M)$ with lift $z_\epsilon \in \widehat{\mathbb{Z}}^\times$ satisfying $z_\epsilon^{-1}\epsilon \equiv 1 \pmod{M\widehat{\mathcal{O}}_F}$, the diagonal element $u_\epsilon := \operatorname{diag}(z_\epsilon^{-1}\epsilon, 1)$ lies in $U_i$ for every $i$ (since $a_i$ is supported away from $M$), and the moduli automorphism $\langle\epsilon\rangle : X_i \xrightarrow{\sim} X_i$ over $\mathbb{Q}$ sending $(A, \iota, \lambda, \eta) \mapsto (A, \iota, \epsilon\lambda, \eta')$ (scaling the $\mathcal{O}_F$-polarization by $\epsilon$ and compensating the $M$-torsion Weil pairing by $z_\epsilon \bmod M$, given on $\mathbb{C}$-points by $[z, h] \mapsto [\epsilon z, \operatorname{diag}(\epsilon, 1) h u_\epsilon^{-1}]$) is independent of $z_\epsilon$ and satisfies $p_i \circ \langle\epsilon\rangle = p_i$. If $\epsilon = x^2$ with $x \in \mathcal{O}_F^\times(M)$, then $\iota(x) : (A, \iota, x^2\lambda, \eta) \xrightarrow{\sim} (A, \iota, \lambda, \eta)$ shows $\langle x^2 \rangle = \mathrm{id}_{X_i}$. Conversely, if $p_i([z_1, h_1]) = p_i([z_2, h_2])$ via $z_2 = \gamma z_1$ and $h_2 = \gamma h_1 u$ ($\gamma \in G(\mathbb{Q})^+$, $u \in U_i$), then $\det(\gamma) \in F^{\times,+} \cap (\mathbb{A}_{\mathbb{Q},f}^\times \det(U)) = \mathbb{Q}_{>0}^\times \cdot \mathcal{O}_{F,\mathbb{Z}}^{\times,+}(M)$, so factoring $\gamma = \gamma^* \operatorname{diag}(\epsilon, 1)$ with $\gamma^* \in G^*(\mathbb{Q})^+$ gives $[z_2, h_2] = \langle\epsilon\rangle[z_1, h_1]$; neatness of $U$ forces any stabilizer of $[z_1, h_1]$ to be central in $G(\mathbb{Q})^+ \cap h_1 U_i h_1^{-1}$, yielding $\epsilon \in (\mathcal{O}_F^\times(M))^2$. Hence $\Delta_M$ acts freely and transitively on the fibers of $p$, with $\deg(p) = |\Delta_M|$ and
\[
X \times_Y X \;=\; \bigsqcup_{\delta \in \Delta_M} \Gamma_\delta, \qquad \Gamma_\delta := \{(x, \delta x) : x \in X\} \cong X,
\]
where $\mathrm{pr}_1|_{\Gamma_\delta} = \mathrm{id}_X$ and $\mathrm{pr}_2|_{\Gamma_\delta} = \delta$.

Let $H := R^1 f_* \mathbb{Q}$ on $X$, and over the Galois closure $\widetilde{F}$ of $F$ inside $k$ write $H_{\widetilde{F}} = \bigoplus_{\tau \in \Sigma_F} H_\tau$ with orthogonal RM idempotents $\pi_\tau \in \mathcal{O}_F \otimes_{\mathbb{Z}} \widetilde{F}$ satisfying $\sigma(\pi_\tau) = \pi_{\sigma \circ \tau}$ for $\sigma \in \operatorname{Gal}(\widetilde{F}/\mathbb{Q})$. Fix a cohomological weight tuple $\mathbf{k} = (k_\tau)_{\tau \in \Sigma_F}$ ($k_\tau \ge 2$ of common parity), set $k_0 := \max_\tau k_\tau$, $m_0 := k_0 - 2 \ge 0$, and $r_\tau := (k_0 - k_\tau)/2$, and form the $d m_0$-fold fiber power $f_{d m_0} : \mathcal{A}^{d m_0} \to X$ with slots partitioned into $m_0$ numbered groups $B_1, \dots, B_{m_0}$ of size $d$ (for $m_0 = 0$, take $\mathcal{A}^0 = X$, $f_0 = \mathrm{id}_X$, and $\mathcal{L}_{\mathbf{k}}^* = \mathbb{Q}$). Inside $H^{\otimes d}$ on each group $B_a$, let $\operatorname{Alt}_d := \frac{1}{d!}\sum_{\omega \in S_d} \operatorname{sgn}(\omega)\,\omega$ and $\Pi_{(1,\dots,1)} := \sum_{\beta : \Sigma_F \xrightarrow{\sim} \{1,\dots,d\}} \bigotimes_{j=1}^d \pi_{\beta^{-1}(j)}$; both are $\mathbb{Q}$-rational and commute, so $P_a := \operatorname{Alt}_d \circ \Pi_{(1,\dots,1)}$ is a $\mathbb{Q}$-rational idempotent with image $W_a := P_a(H_{\widetilde{F}}^{\otimes d}) \cong \bigotimes_{\tau \in \Sigma_F} H_\tau$. For any chosen ordering $\beta_0 : \Sigma_F \xrightarrow{\sim} \{1, \dots, d\}$, define the explicit inclusion and projection through the alternating summand $W_a$ by
\[
\iota_{\beta_0}\Bigl(\bigotimes_{\tau \in \Sigma_F} v_\tau\Bigr) := \operatorname{Alt}_d\Bigl(\bigotimes_{j=1}^d v_{\beta_0^{-1}(j)}\Bigr), \qquad
q_{\beta_0} := d!\Bigl(\bigotimes_{j=1}^d \pi_{\beta_0^{-1}(j)}\Bigr) \circ \operatorname{Alt}_d,
\]
which satisfy $q_{\beta_0} \circ \iota_{\beta_0} = \mathrm{id}_{\bigotimes_\tau H_\tau}$ and $\iota_{\beta_0} \circ q_{\beta_0} = P_a$. Regrouping $\bigotimes_{a=1}^{m_0}(\bigotimes_\tau H_\tau^{(a)}) \xrightarrow{\sim} \bigotimes_\tau (\bigotimes_{a=1}^{m_0} H_\tau^{(a)})$ canonically by $\tau$, define on each $\tau$-factor the Young idempotent $y_{k_\tau} := \operatorname{Sym}_{1,\dots,k_\tau - 2} \otimes \bigotimes_{c=1}^{r_\tau} \operatorname{Alt}_{k_\tau - 2 + 2c - 1,\, k_\tau - 2 + 2c}$ cutting out $\operatorname{Sym}^{k_\tau - 2} H_\tau \otimes (\det H_\tau)^{\otimes r_\tau}$, and transport back via $\iota_{\beta_0}^{\otimes m_0}$ and $q_{\beta_0}^{\otimes m_0}$:
\[
e_{\mathbf{k}} \;:=\; \iota_{\beta_0}^{\otimes m_0} \circ \operatorname{regroup}^{-1} \circ \Bigl(\bigotimes_{\tau \in \Sigma_F} y_{k_\tau}\Bigr) \circ \operatorname{regroup} \circ q_{\beta_0}^{\otimes m_0} \;\in\; \operatorname{End}\bigl(H_{\widetilde{F}}^{\otimes d m_0}\bigr).
\]
Here two distinct permutations must be separated:
\begin{enumerate}
\item \emph{Slot ordering:} Replacing $\beta_0$ by $\pi \circ \beta_0$ ($\pi \in S_d$) multiplies both $\iota_{\beta_0}^{\otimes m_0}$ and $q_{\beta_0}^{\otimes m_0}$ by $\operatorname{sgn}(\pi)^{m_0}$, so the wedge signs cancel ($\operatorname{sgn}(\pi)^{2 m_0} = +1$) and the idempotent $e_{\mathbf{k}}$ is strictly independent of $\beta_0$.
\item \emph{Galois permutation of embeddings in non-parallel weight:} Acting by $\sigma \in \operatorname{Gal}(\widetilde{F}/\mathbb{Q})$ on coefficients sends $\pi_\tau \mapsto \pi_{\sigma \circ \tau}$ and hence moves each factor $y_{k_\tau}$ to the embedding $\sigma \circ \tau$ (for example, for $d = 2$ and $\mathbf{k} = (2, 4)$, the nontrivial automorphism exchanges the $\det$ and $\operatorname{Sym}^2$ factors). By independence of $\beta_0$, we obtain $\sigma(e_{\mathbf{k}}) = e_{\sigma \mathbf{k}}$, where $(\sigma \mathbf{k})_{\sigma \circ \tau} := k_\tau$. Moreover, if $a < b$ have the same parity, $y_a$ antisymmetrizes slots $(a-1, a)$ whereas $y_b$ symmetrizes $\{1, \dots, b-2\} \supseteq \{a-1, a\}$, so $y_a y_b = 0 = y_b y_a$; thus $e_{\mathbf{k}} e_{\mathbf{k}'} = 0$ whenever $\mathbf{k} \neq \mathbf{k}'$.
\end{enumerate}

Let $\varepsilon_{(1,\dots,1)}$ be the fiberwise Lieberman--Deninger--Murre projector of Proposition~2.2 cutting out the all-degree-one K\"unneth summand $H^{\otimes d m_0} = (R^1 f_* \mathbb{Q})^{\otimes d m_0} \subset R^{d m_0} f_{d m_0,*}\mathbb{Q}$ on $X$, define the balanced $\mathbb{Q}$-rational local system $\mathcal{W}_{m_0}^* := \bigl(\prod_{a=1}^{m_0} P_a\bigr)(R^1 f_* \mathbb{Q})^{\otimes d m_0} \subset R^{d m_0} f_{d m_0,*}\mathbb{Q}$, and set $\mathcal{L}_{\mathbf{k}}^* := e_{\mathbf{k}}(R^1 f_* \widetilde{F})^{\otimes d m_0} = e_{\mathbf{k}}(\mathcal{W}_{m_0}^* \otimes_{\mathbb{Q}} \widetilde{F}) \subset R^{d m_0} f_{d m_0,*}\widetilde{F}$ (viewing $\prod_{a=1}^{m_0} P_a$ and $e_{\mathbf{k}}$ as endomorphisms of $H^{d + d m_0}_!(\mathcal{A}^{d m_0})$ via precomposition with $\varepsilon_{(1,\dots,1)}$). On each overlap component $\Gamma_\delta \subset X \times_Y X$ ($\delta = [\epsilon] \in \Delta_M$), because $\langle\epsilon\rangle$ alters only the polarization and not the underlying $\mathcal{O}_F$-abelian scheme, there is a canonical $\mathcal{O}_F$-linear isomorphism $\tilde{\phi}_\epsilon : \mathrm{pr}_2^* \mathcal{A} = \delta^* \mathcal{A} \xrightarrow{\sim} \mathcal{A} = \mathrm{pr}_1^* \mathcal{A}$ over $X$ (equivalently a geometric isomorphism $\Phi_\epsilon : \mathcal{A}^{d m_0} \xrightarrow{\sim} \mathcal{A}^{d m_0}$ over $\mathbb{Q}$ covering $\delta : X \xrightarrow{\sim} X$). Because $\tilde{\phi}_\epsilon$ is $\mathcal{O}_F$-linear, pullback along $\tilde{\phi}_\epsilon^{\times d m_0}$ commutes with $\varepsilon_{(1,\dots,1)}$, all $\mathbb{Q}$-rational projectors $P_a$, and (after extending coefficients to $\widetilde{F}$) all RM and Young projectors $e_{\mathbf{k}}$, inducing an isomorphism $\theta_\delta : \mathrm{pr}_1^* \mathcal{W}_{m_0}^* \xrightarrow{\sim} \mathrm{pr}_2^* \mathcal{W}_{m_0}^*$. Changing the representative $\epsilon$ by $x^2$ ($x \in \mathcal{O}_F^\times(M)$) composes $\tilde{\phi}_\epsilon$ with $\iota(x)$, which acts on each $H_\tau$ by $\tau(x)$ and hence on $\mathcal{W}_{m_0}^* \otimes_{\mathbb{Q}} \widetilde{F} \cong \bigotimes_\tau H_\tau^{\otimes m_0}$ by $\prod_\tau \tau(x)^{m_0} = N_{F/\mathbb{Q}}(x)^{m_0} = (+1)^{m_0} = 1$. Therefore $\theta_\delta$ depends only on $\delta \in \Delta_M$ and satisfies the exact triple-overlap cocycle identity $\mathrm{pr}_{23}^* \theta_{\delta_2} \circ \mathrm{pr}_{12}^* \theta_{\delta_1} = \mathrm{pr}_{13}^* \theta_{\delta_2 \delta_1}$ on $X \times_Y X \times_Y X$ (since $\tilde{\phi}_{\epsilon_1} \circ \delta_1^*(\tilde{\phi}_{\epsilon_2})$ and $\tilde{\phi}_{\epsilon_2 \epsilon_1}$ differ by $\iota(\mathcal{O}_F^\times(M))$). By finite \'etale descent, $(\mathcal{W}_{m_0}^*, \theta)$ descends uniquely to a $\mathbb{Q}$-rational local system $\mathcal{W}_{m_0}$ on $Y$, and restricting via $e_{\mathbf{k}}$ after extending coefficients to $\widetilde{F}$ yields the descended local system $\mathcal{L}_{\mathbf{k}}$ on $Y$ (retaining the determinant factors through descent, since chart polarization trivializations need not respect the full Hecke action). Componentwise on the $\mathbb{Q}$-rational summand $H^d_!(X, \mathcal{W}_{m_0}^*) = \bigl(\prod_{a=1}^{m_0} P_a\bigr)\varepsilon_{(1,\dots,1)} H^{d + d m_0}_!(\mathcal{A}^{d m_0})$, the operator $[\delta]_* := (\mathrm{pr}_2|_{\Gamma_\delta})_* \circ \theta_\delta \circ (\mathrm{pr}_1|_{\Gamma_\delta})^*$ defines a $\mathbb{Q}$-rational group action of $\Delta_M$ commuting with the restriction map $r : H^{d + d m_0}_c(\mathcal{A}^{d m_0}) \to H^{d + d m_0}(\mathcal{A}^{d m_0})$ (since each $\Phi_\epsilon$ is an isomorphism of smooth quasi-projective varieties over $\mathbb{Q}$) and with $e_{\mathbf{k}}$ over $\widetilde{F}$, and
\[
e_\Delta \;:=\; \frac{1}{\deg(p)} (\mathrm{pr}_2)_* \circ \theta \circ (\mathrm{pr}_1)^* \;=\; \frac{1}{|\Delta_M|} \sum_{\delta \in \Delta_M} [\delta]_*
\]
is a $\mathbb{Q}$-rational idempotent ($e_\Delta^2 = e_\Delta$) in $\mathcal{C}_{\mathbb{Q}}$ and $\mathcal{M}(\mathbb{Q})$ whose image $e_\Delta H^d_!(X, \mathcal{W}_{m_0}^*)$ identifies canonically with $H^d_!(Y, \mathcal{W}_{m_0})$ via $p^*$, and after extending coefficients to $\widetilde{F}$ and applying $e_{\mathbf{k}}$ gives $e_\Delta H^d_!(X, \mathcal{L}_{\mathbf{k}}^*) = \operatorname{im}(e_\Delta H^d_c(X, \mathcal{L}_{\mathbf{k}}^*) \to e_\Delta H^d(X, \mathcal{L}_{\mathbf{k}}^*)) \cong H^d_!(Y, \mathcal{L}_{\mathbf{k}})$ in Betti, algebraic de Rham, and $\ell$-adic \'etale realizations (and with the middle-degree intersection cohomology of~\cite[A5.11, A6.16--A6.17]{Nek18} in arbitrary degree $d$).

For any finite-level Hecke correspondence $\pi_1, \pi_2 : Y_{U'} \rightrightarrows Y$ ($g \in G(\mathbb{A}_f)$, $U' := U \cap g U g^{-1}$, with $\pi_1([z, h']) = [z, h']$ and $\pi_2([z, h']) = [z, h' g]$, realizing the cohomological double-coset operator $T_g := (\pi_2)_* \circ \theta_g \circ (\pi_1)^*$ acting as $[U g^{-1} U]$ under right translation), apply the exact same PEL cover construction $p' = \bigsqcup_{j=1}^{m'} p'_j : X' = \bigsqcup_{j=1}^{m'} X'_j \to Y_{U'}$ with chart elements $t'_j = \operatorname{diag}(a'_j, 1)$. Setting $b_{j,1} := t'_j$ and $b_{j,2} := t'_j g$, factor $\det(b_{j,r}) = \gamma_{j,r} z_{j,r} a_{\sigma_r(j)} \det(u_{j,r})$ ($r \in \{1, 2\}$) with $\gamma_{j,r} \in F^{\times,+}$, $z_{j,r} \in \mathbb{A}_{\mathbb{Q},f}^\times$, and $u_{j,r} \in U$ lifting the determinant unit, and put $D_{j,r} := \operatorname{diag}(\gamma_{j,r}, 1) \in G(\mathbb{Q})^+$. Then the chart lifts $\pi_{j,r} : X'_j \to X_{\sigma_r(j)}$ ($r = 1, 2$) given on $\mathbb{C}$-points by $[z, h] \mapsto [D_{j,r}^{-1} z,\, D_{j,r}^{-1} h b_{j,r} u_{j,r}^{-1} t_{\sigma_r(j)}^{-1}]$ have rational adelic finite determinant $\det(h) z_{j,r} \in \mathbb{A}_{\mathbb{Q},f}^\times$, define finite \'etale morphisms of canonical models over $\mathbb{Q}$ satisfying $p_{\sigma_r(j)} \circ \pi_{j,r} = \pi_r \circ p'_j$, and on the pulled-back universal abelian schemes $\mathcal{A}_{j,r} := \pi_{j,r}^* \mathcal{A}_{\sigma_r(j)}$ carry the canonical $\mathcal{O}_F$-linear quasi-isogeny $\psi_{j,g} : \mathcal{A}_{j,2} \dashrightarrow \mathcal{A}_{j,1}$ over $X'_j$ given on the rational homology marking by $D_{j,1}^{-1} D_{j,2}$ (from chart~$2$ to chart~$1$). Choosing $N \in \mathbb{Z}_{>0}$ so that $N\psi_{j,g}$ is an actual isogeny, normalized contravariant pullback $\theta(\psi_{j,g}) := N^{-d m_0} \bigl((N\psi_{j,g})^{\times d m_0}\bigr)^*$ induces the $\mathbb{Q}$-rational isomorphism $\pi_{j,1}^* \mathcal{W}_{m_0}^* \xrightarrow{\sim} \pi_{j,2}^* \mathcal{W}_{m_0}^*$ (and $\pi_{j,1}^* \mathcal{L}_{\mathbf{k}}^* \xrightarrow{\sim} \pi_{j,2}^* \mathcal{L}_{\mathbf{k}}^*$ over $\widetilde{F}$), independent of $N$; any change of lift $(\gamma_{j,r}, z_{j,r}, u_{j,r})$ acts through $G^*(\mathbb{Q})^+$-identifications, deck identifications in $\Delta_M$ (absorbed by $e_\Delta$), and level scalars in $\mathcal{O}_F^\times(M)$ (acting trivially on $\mathcal{W}_{m_0}^*$ by $N_{F/\mathbb{Q}}(x)^{m_0} = 1$). The normalized correspondence
\[
T_g^{\mathrm{PEL}} \;:=\; \sum_{j=1}^{m'} \frac{|\Delta_M|}{\deg(p'_j)} \, e_\Delta \circ (\pi_{j,2})_* \circ \theta(\psi_{j,g}) \circ (\pi_{j,1})^* \circ e_\Delta
\]
commutes with $r$ and $e_{\mathbf{k}}$, defines a morphism in $\mathcal{C}_{\mathbb{Q}}$ and $\mathcal{M}(\mathbb{Q})$ on $H^d_!(X, \mathcal{W}_{m_0}^*)$ (and in $\mathcal{C}_{\widetilde{F}}, \mathcal{M}(\widetilde{F})$ on $H^d_!(X, \mathcal{L}_{\mathbf{k}}^*)$), and under $p^*$ coincides with $T_g$ on $H^d_!(Y, \mathcal{W}_{m_0})$ and $H^d_!(Y, \mathcal{L}_{\mathbf{k}})$: pushing down along $p$ and using $p_* e_\Delta = p_*$, $e_\Delta p^* = p^*$, $p_{\sigma_r(j)} \circ \pi_{j,r} = \pi_r \circ p'_j$, and $(p'_j)_* (p'_j)^* = \deg(p'_j)$ on the open-and-closed image $p'_j(X'_j) \subset Y_{U'}$ yields $p_* T_g^{\mathrm{PEL}} p^* = |\Delta_M| T_g = p_* p^* T_g$, whence $T_g^{\mathrm{PEL}} p^* = p^* T_g$ by injectivity of $p_*$ on $\operatorname{im}(e_\Delta)$.

Finally, let $f$ be a Hilbert cuspidal newform of weight $\mathbf{k}$, level $\mathfrak{n}$, and coefficient field $F_f$, choose a neat normal refinement $U = K(M) \trianglelefteq K_1(\mathfrak{n})$, and let $L_{\mathrm{split}} \subset k$ be a finite Galois extension of $\mathbb{Q}$ containing $\widetilde{F}$ and $F_f$. For each embedding $\iota : F_f \hookrightarrow L_{\mathrm{split}}$, the weight tuple $\mathbf{k}_\iota$ of $f^\iota$ satisfies $\mathbf{k}_{\sigma \circ \iota} = \sigma \mathbf{k}_\iota$ for every $\sigma \in \operatorname{Gal}(L_{\mathrm{split}}/\mathbb{Q})$ (well-defined because $\sigma$ fixing $F_f$ fixes $f$ and hence its labeled weights, as noted at the start of \S6). Let $e_{f^\iota}^{\mathrm{Hecke}}$ be the $L_{\mathrm{split}}$-rational idempotent cutting out the $K_1(\mathfrak{n})$-invariant newvector $f^\iota$-isotypic summand inside $e_\Delta e_{\mathbf{k}_\iota} H^{d + d m_0}_!(\mathcal{A}^{d m_0}) \otimes_{\mathbb{Q}} L_{\mathrm{split}}$ (averaging over $K_1(\mathfrak{n})/K(M)$ and projecting onto the $f^\iota$-Hecke eigensystem, whose finite multiplicity space is $1$-dimensional by newvector multiplicity one, so that $e_{f^\iota}^{\mathrm{Hecke}}$ cuts out a $2^d$-dimensional cohomology summand matching~\eqref{eq:asai-decomp}). Since $e_{\mathbf{k}_\iota} e_{\mathbf{k}_{\iota'}} = 0$ when $\mathbf{k}_\iota \neq \mathbf{k}_{\iota'}$ and distinct Hecke eigensystems are orthogonal when $\mathbf{k}_\iota = \mathbf{k}_{\iota'}$, the terms $e_{f^\iota}^{\mathrm{Hecke}} \circ e_\Delta \circ e_{\mathbf{k}_\iota}$ are pairwise orthogonal idempotents permuted by $\operatorname{Gal}(L_{\mathrm{split}}/\mathbb{Q})$ (using $\sigma(e_{\mathbf{k}_\iota}) = e_{\sigma \mathbf{k}_\iota} = e_{\mathbf{k}_{\sigma \circ \iota}}$, $\sigma(e_\Delta) = e_\Delta$, and $\sigma(e_{f^\iota}^{\mathrm{Hecke}}) = e_{f^{\sigma \circ \iota}}^{\mathrm{Hecke}}$). Therefore their Galois orbit sum
\[
E_f \;:=\; \sum_{\iota \in \operatorname{Hom}(F_f, L_{\mathrm{split}})} e_{f^\iota}^{\mathrm{Hecke}} \circ e_\Delta \circ e_{\mathbf{k}_\iota}
\]
descends to a $\mathbb{Q}$-rational idempotent in $\operatorname{End}_{\mathbb{Q}}(H^{d + d m_0}_!(\mathcal{A}^{d m_0}))$. Applying the common Tate twist $\bigl(\sum_\tau r_\tau\bigr)$ (which depends only on the multiset $\{k_\tau\}$ and is therefore $\iota$-independent) yields the genuine rational Asai motive $\operatorname{As}_{\mathbb{Q}}(f) := \bigl(E_f H^{d + d m_0}_!(\mathcal{A}^{d m_0})\bigr)\bigl(\sum_\tau r_\tau\bigr) \in \mathcal{C}_{\mathbb{Q}} \cap \mathcal{M}(\mathbb{Q})$ of pure weight $W_{\mathrm{As}} = \sum_\tau (k_\tau - 1)$ and $\mathbb{Q}$-dimension $2^d [F_f : \mathbb{Q}]$. By Brylinski--Labesse~\cite{BL84} and Nekov\'a\v{r}~\cite[(5.11.3), (5.13.2), Theorem 5.20(3)]{Nek18} (valid in arbitrary degree $d \ge 2$, in our dual convention), its $\ell$-adic restriction to $G_{\widetilde{F}}$ decomposes as
\begin{equation}\tag{A.1}\label{eq:asai-decomp}
\operatorname{As}_{\mathbb{Q}}(f)_\ell\big|_{G_{\widetilde{F}}} \;\cong\; \bigoplus_{\iota \in \operatorname{Hom}(F_f, \overline{\mathbb{Q}}_\ell)} \Bigl(\bigotimes_{\tau \in \Sigma_F} \rho_{f,\iota,\ell}^\tau\Bigr)\Bigl(\sum_{\tau \in \Sigma_F} \frac{k_0 - k_\tau}{2}\Bigr),
\end{equation}
with Hodge--Tate indices on each $\iota$-block equal to the $2^d$ subset sums $\sum_{\tau \in S} (k_{\iota,\tau} - 1)$ ($S \subseteq \Sigma_F$), with unique minimum $0$ and unique maximum $W_{\mathrm{As}}$.

\begingroup\sloppy
\endgroup

\end{document}